\documentclass[11pt, a4paper, reqno]{amsart}

\usepackage[a4paper, margin=2.5cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{microtype}

\usepackage{amssymb}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage[all,cmtip]{xy}
\usepackage{hyperref}

\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.5\linespacing\@plus.7\linespacing}{.5\linespacing}%
  {\normalfont\bfseries}}
\makeatother

\hypersetup{
    colorlinks=true,
    linkcolor=blue,
    citecolor=blue,
    urlcolor=blue
}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\title[Algebra-Valued Yang-Mills Theory]{Triviality and Obstructions in Algebra-Valued Yang-Mills-Type Theories}

\author{Yuri Ximenes Lecca}
\thanks{Formerly publishing as Yuri Ximenes Martins.}
\address{Lemma Group, Brazil}
\email{ximenesyuri@gmx.ie}

\author{Willian Goulart Gomes Velasco}
\address{UTFPR, Curitiba, Brazil}
\email{willianvelasco@utfpr.edu.br}

\begin{document}

\begin{abstract}
We study algebra-valued Yang--Mills-type theories whose connections take values in an arbitrary finite-dimensional, not necessarily associative or Lie, algebra \(A\) and descend to an associated algebra bundle \(E_A\). Under the Ehresmann intertwining condition the Jacobiator controls the failure of the Bianchi identity and curvature covariance. We establish an admissibility criterion, the Euler--Lagrange and gauge-variation formulas, and several triviality results: internal-trace polynomial functionals vanish off-shell for skew-commutative algebras; balanced polynomials vanish above a dimension bound for solvable algebras; for commutative linear/horizontal theories with parallel trace, the integrated internal-trace polynomial functionals vanish by Stokes' theorem (this statement is specific to polynomial actions; the quadratic curvature action need not vanish); and, for the five proper reductive reductions \(U(2),SU(2),U(3),SU(3),G_2\), Bianchi-compatible reductive theories on the full admissible connection space (excluding restricted sectors such as self-dual or anti-self-dual loci) are trivial off-shell above dimension two. Using \(k\)-proper bundles and Berger holonomy we derive geometric and topological obstructions for nontrivial theories, including Kähler, Calabi--Yau, and \(G_2\) alternatives. A sharpness example shows that the dimension bound for balanced polynomial theories is optimal, and separate sufficient conditions are given for nontriviality of the Euler--Lagrange equations on-shell. These results constrain the possible geometry and topology of the base manifold.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}

\subsection{Review}

Classical Yang--Mills theory is formulated on a principal $G$-bundle $\pi:P\to M$ over an $n$-dimensional semi-Riemannian manifold $(M,g)$, with connection $D\in\mathrm{Conn}(P;\mathfrak g)$, curvature $F_D=dD+\frac12[D\wedge D]$, and action quadratic in the curvature using the Killing form \cite{YangMills, AtiyahYM}. Its geometric formulation and variational calculus are standard \cite{KobayashiNomizu, MichorGauge}. The construction relies on $A=\mathfrak g$ being a Lie algebra and on an external invariant quadratic form. The Jacobi identity makes the Bianchi identity automatic, the adjoint representation identifies infinitesimal gauge transformations with covariant derivatives, and integration by parts yields the Yang--Mills equations.

Here we consider the problem of extending Yang--Mills theories to arbitrary algebras and arbitrary pairings; these are the so-called \emph{algebra-valued Yang--Mills-type theories}.

In the literature, there are several approaches to extending Yang--Mills theory beyond its classical Lie-algebraic setting. In noncommutative geometry, connections, curvature, and characteristic classes are developed for modules over noncommutative algebras \cite{ConnesNoncomm, Madore}. Higher gauge theory and categorified connections replace ordinary bundles and Lie algebras by higher bundles, Lie 2-algebras, or Lie algebroids and groupoids \cite{BaezCrans, BaezHuerta, Mackenzie}. Nonassociative algebras, notably octonions and other alternative algebras, have appeared in generalized gauge and physical models \cite{Okubo}. In the gravitational setting, Cartan and MacDowell--Mansouri formulations realize gravity as a gauge theory with an enlarged connection and soldering form \cite{Wise, WiseMacDowell}. The Einstein--Hilbert--Palatini framework with coefficients in an arbitrary, possibly nonassociative algebra was developed in \cite{MartinsBiezunerEHP}, and a functorial formulation of algebra-valued Yang--Mills-type theories and their extension spaces was given in \cite{MartinsCamposBiezuner}.

These approaches, however, differ from what we develop here. Noncommutative geometry changes the algebra of functions and the underlying geometric category; higher gauge theory introduces categorified bundles or higher algebraic structures; octonionic models typically rely on special identities and special dimensions; and gravitational Cartan models use the special reductive soldering structure. In contrast, here the coefficient algebra itself is an arbitrary finite-dimensional nonassociative algebra, the pairing is allowed to be generic, and the classical Lie-algebraic identities are not assumed; their failures are tracked explicitly through the associator and the Jacobiator.

As we will see, following the obstruction framework developed in \cite{MartinsBiezunerEHP} for Einstein--Hilbert--Palatini theories, the choice of the coefficient algebra is decisive for obtaining a nontrivial theory. Several classes of algebras force the action functional to vanish identically or all Euler--Lagrange equations to vanish; these are the \emph{triviality results} of the paper. When compatibility conditions between the algebra and the bundle structure are also imposed, nontriviality reflects directly into restrictions on the topology and geometry of the base manifold; these are the \emph{obstruction results}.

Our discussion considers not only the algebra-valued version of Yang--Mills theory, but also its polynomial, self-dual, and reductive versions; all of them exhibit the same triviality and obstruction phenomena.

\subsection{Organization}

The paper is organized as follows. Section~\ref{sec:foundations} collects the algebraic and geometric preliminaries: nonassociative algebras, algebra-valued forms and their parenthesizations, associated algebra bundles and trace operators, admissible connections, the algebra-valued Bianchi identity, reductive connections, and \(k\)-proper bundles. Section~\ref{sec:A_YMT_theories} introduces the different versions of \(A\)-YMT theories (ordinary, self-dual, polynomial, and reductive), together with their variational principles, orthogonal structures, and infinitesimal gauge variations. Section~\ref{sec:obstructions} studies self-dual, polynomial, reductive, and on-shell obstructions and triviality results, as well as holonomy and topological restrictions for \(k\)-proper A-YMT theories. Section~\ref{sec:sharpness} contains a sharpness result for the dimension bound of balanced polynomial theories and sufficient conditions for on-shell nontriviality of the Euler--Lagrange equations; it does not assert an optimal on-shell bound. The appendix records the remaining computational conventions. The notions of triviality and obstruction used throughout are summarized at the beginning of Section~\ref{sec:obstructions}.

\subsection{Results}

Relative to the frameworks of \cite{MartinsBiezunerEHP, MartinsCamposBiezuner}, the main results established here are:
\begin{enumerate}
    \item an exact admissibility criterion with a central \(2\)-cocycle obstruction and the Jacobiator Bianchi/gauge anomaly, together with the variational Euler--Lagrange equations;
    \item the vanishing of all internal-trace polynomial functionals of degree $r\ge2$ in even dimension \(2r\) for every skew-commutative algebra and every parenthesization, together with its converse characterization and the integration-level Stokes triviality theorem for internal-trace polynomial actions over commutative algebras with parallel trace (the quadratic curvature action need not vanish);
    \item the Lie nucleus and pure-soldering Jacobiator analysis for reductive Cartan--MacDowell--Mansouri algebras, especially \(U(2),SU(2),U(3),SU(3),G_2\), together with off-shell triviality of Bianchi-compatible reductive theories over these five proper reductions on the full admissible connection space (excluding restricted sectors such as self-dual or anti-self-dual loci), and torsion-freeness of strongly orthogonal critical solutions;
    \item holonomy and topological obstructions for nontrivial \(k\)-proper A-YMT theories, including Kähler, Calabi--Yau, and \(G_2\) alternatives and restrictions on compact simply connected manifolds.
\end{enumerate}

\section{Preliminaries}\label{sec:foundations}

The geometric and algebraic foundations of the theory are assembled here, beginning with algebras and algebra-valued forms, then passing to associated algebra bundles, Ehresmann-admissible connections, the algebra-valued Bianchi identity, and reductive connections.

\subsection{Algebras}

We begin by fixing the algebraic vocabulary needed for the rest of the paper. The central point is that the coefficient algebra need not be associative, commutative, or Lie; consequently, both the product and its defects must be tracked explicitly.

\begin{definition}[Non-associative algebras]\label{def:algebra}
Fix a commutative unital ring $R$ of characteristic zero (throughout, $R = \mathbb{R}$ or $\mathbb{C}$). An $R$-algebra is an $R$-module $A$ endowed with:
\begin{enumerate}
    \item an $R$-bilinear multiplication $* : A \times A \to A$, without assuming associativity, commutativity, or a unit element \cite{SchaferBook}.
\end{enumerate}
Every multiplication $*$ decomposes canonically into its skew-symmetric commutator bracket and its symmetric Jordan product:
\begin{equation}\label{eq:comm_jordan_decomp}
x * y = \frac{1}{2}[x, y]_* + x \circ_* y, \quad \text{where} \quad [x, y]_* := x * y - y * x, \quad x \circ_* y := \frac{1}{2}(x * y + y * x).
\end{equation}
\end{definition}

In the geometric sections below, a complex algebra is always regarded as a real algebra by restriction of scalars; all associated vector bundles, trace operators, pairings, and bilinear forms are real-linear (not necessarily $\mathbb C$-bilinear).

\begin{definition}[Skew-commutative algebras]\label{def:skew_commutative}
An algebra $(A,*)$ is \emph{skew-commutative} if $x*y=-y*x$ for all $x,y\in A$, equivalently if its symmetric Jordan product vanishes identically: $x\circ_* y=0$ for all $x,y\in A$.
\end{definition}

\begin{definition}[Associator, Jacobiator, and nuclei]\label{def:basic_algebraic_notions}
Let $(A,*)$ be an algebra as in Definition \ref{def:algebra}. The \emph{associator} of $(A, *)$ and the \emph{Jacobiator} of $(A, [\cdot,\cdot]_*)$ are defined, for $x, y, z \in A$, by
\begin{equation}\label{eq:assoc_jac_def}
\mathrm{Assoc}_*(x, y, z) := (x * y) * z - x * (y * z), \quad \mathrm{Jac}_{[\cdot,\cdot]_*}(x, y, z) := [[x, y]_*, z]_* + [[y, z]_*, x]_* + [[z, x]_*, y]_*.
\end{equation}
The (left) \emph{associator nucleus} is
\[
\mathcal N_{\mathrm{assoc}}(A):=\{x\in A\mid \mathrm{Assoc}_*(x,y,z)=0\ \text{for all }y,z\in A\};
\]
for alternative algebras, in particular $\mathbb O$, the left, middle and right nuclei coincide. The \emph{Lie nucleus} (or \emph{Jacobi nucleus}) of $(A, [\cdot,\cdot]_*)$ is the Lie subalgebra
\begin{equation}\label{eq:Lie_nucleus}
\mathcal{N}_{\mathrm{Lie}}(A) := \left\{ x \in A \;\middle|\; \mathrm{Jac}_{[\cdot,\cdot]_*}(x, y, z) = 0 \text{ for all } y, z \in A \right\}.
\end{equation}
\end{definition}

Thus $(A, [\cdot,\cdot]_*)$ is a Lie algebra if and only if $\mathrm{Jac}_{[\cdot,\cdot]_*}(x, y, z) = 0$ for all $x, y, z \in A$ (in which case $(A, *)$ is called \emph{Lie-admissible} \cite{SchaferBook}; every associative algebra is Lie-admissible since $\mathrm{Jac}_{[\cdot,\cdot]_*}(x,y,z) = \sum_{\sigma \in S_3} \mathrm{sign}(\sigma)\, \mathrm{Assoc}_*(x_{\sigma(1)}, x_{\sigma(2)}, x_{\sigma(3)})$). By definition, the inner adjoint map $\mathrm{ad}^{[\cdot,\cdot]_*}_x(y) := [x, y]_*$ is a derivation of the commutator bracket $[y, z]_*$ if and only if $x \in \mathcal{N}_{\mathrm{Lie}}(A)$. If $x,x'\in\mathcal{N}_{\mathrm{Lie}}(A)$, then $\mathrm{ad}^{[\cdot,\cdot]_*}_x$ and $\mathrm{ad}^{[\cdot,\cdot]_*}_{x'}$ are derivations of the bracket, and
\[
[x,[x',y]_*]_*=[[x,x']_*,y]_*+[x',[x,y]_*]_*
\]
shows that $\mathrm{ad}^{[\cdot,\cdot]_*}_{[x,x']_*}=[\mathrm{ad}^{[\cdot,\cdot]_*}_x,\mathrm{ad}^{[\cdot,\cdot]_*}_{x'}]$ is again a derivation; hence $[x,x']_*\in\mathcal{N}_{\mathrm{Lie}}(A)$. Since every algebra automorphism preserves the commutator and its Jacobiator, $\mathcal{N}_{\mathrm{Lie}}(A)$ is also invariant under $\mathrm{Aut}_{\mathrm{Alg}}(A)$ and under $\rho(G)$.

Intuitively, $\mathcal{N}_{\mathrm{Lie}}(A)$ consists precisely of those elements for which the adjoint action has no Jacobiator defect: the Jacobi identity holds whenever one of its three arguments is such an element. This is exactly the algebraic condition that will allow vertical connection values to coexist with gauge covariance later. The complement $A/\mathcal{N}_{\mathrm{Lie}}(A)$ therefore measures how far the algebra is from behaving like a genuine Lie algebra at the level of its inner symmetries.

\subsection{Algebra-valued forms}

Given a smooth manifold $P$, let $\Omega(P; A) = \bigoplus_{k \ge 0} \Omega^k(P; A)$ denote the $\mathbb{N}$-graded $R$-module of smooth $A$-valued differential forms on $P$, where $\Omega^k(P; A) = \Gamma(\Lambda^k T^*P \otimes A)$. The bilinear multiplication $* : A \otimes A \to A$ induces a canonical exterior product
\begin{equation}\label{eq:wedge_star}
\wedge_* : \Omega^k(P; A) \times \Omega^l(P; A) \longrightarrow \Omega^{k+l}(P; A),
\end{equation}
defined pointwise at $p \in P$ on tangent vectors $v_1, \dots, v_{k+l} \in T_p P$ by
\begin{equation}\label{eq:wedge_star_pointwise}
(\alpha \wedge_* \beta)_p(v_1, \dots, v_{k+l}) = \frac{1}{k!\, l!} \sum_{\sigma \in S_{k+l}} \mathrm{sign}(\sigma)\, \alpha_p(v_{\sigma(1)}, \dots, v_{\sigma(k)}) * \beta_p(v_{\sigma(k+1)}, \dots, v_{\sigma(k+l)}).
\end{equation}
In terms of the decomposition \eqref{eq:comm_jordan_decomp}, for any $\alpha \in \Omega^k(P; A)$ and $\beta \in \Omega^l(P; A)$ we have
\begin{equation}\label{eq:graded_comm_symmetry}
\alpha \wedge_{[\cdot,\cdot]_*} \beta = \alpha \wedge_* \beta - (-1)^{kl} \beta \wedge_* \alpha, \qquad \alpha \wedge_{\circ_*} \beta = \frac{1}{2}\big(\alpha \wedge_* \beta + (-1)^{kl} \beta \wedge_* \alpha\big).
\end{equation}
Setting $\alpha = \beta \in \Omega^k(P; A)$ in \eqref{eq:graded_comm_symmetry} yields the basic parity dichotomy of exterior squares:
\begin{enumerate}
    \item \emph{Odd-degree forms:} $(-1)^{k^2} = -1$, so $\alpha \wedge_{\circ_*} \alpha = 0$ identically and
    \begin{equation}\label{eq:odd_form_comm_projection}
    \alpha \wedge_* \alpha = \frac{1}{2} \alpha \wedge_{[\cdot,\cdot]_*} \alpha \quad (\alpha \in \Omega^{\mathrm{odd}}(P; A)).
    \end{equation}
    Hence the exterior square of any odd-degree form depends \emph{solely} on the commutator bracket $[x,y]_*$, and if $\dim P \ge 2k$, the condition $\alpha\wedge_*\alpha=0$ for every $\alpha\in\Omega^k(P;A)$ is equivalent to $[x,y]_*=0$ for all $x,y\in A$, i.e.\ to commutativity of $(A,*)$. (For $k=1$, $\dim P\ge2$ suffices.)
    \item \emph{Even-degree forms:} $(-1)^{k^2} = +1$, so $\alpha \wedge_{[\cdot,\cdot]_*} \alpha = 0$ identically and
    \begin{equation}\label{eq:even_form_jordan_projection}
    \alpha \wedge_* \alpha = \alpha \wedge_{\circ_*} \alpha \quad (\alpha \in \Omega^{\mathrm{even}}(P; A)).
    \end{equation}
    Hence the exterior square of any even-degree form depends \emph{solely} on the symmetric Jordan product $x \circ_* y$ and vanishes identically whenever $(A, *)$ is skew-commutative ($x \circ_* y = 0$).
\end{enumerate}

Notice that when passing from algebra elements $x_i \in A$ to differential forms $\alpha_i \in \Omega^{k_i}(P; A)$, permuting odd-degree forms introduces Koszul signs $(-1)^{k_i k_j}$ that twist symmetric algebra identities into alternating ones (and vice versa). Thus, whereas a non-permuting multilinear identity $p(x_1, \dots, x_m) = 0$ (such as a parenthesized nilpotency identity $x_1 * \dots * x_m = 0$) or an identity evaluated on even-degree forms lifts directly by multilinearity \cite{Kaplansky, Drensky}, polynomial nilpotency conditions on $k$-forms must be defined directly on $\Omega^k(P; A)$ \cite{MartinsBiezunerEHP}.

When $(A, *)$ is non-associative, products of $m \ge 3$ forms depend essentially on the choice of parenthesization. To avoid any ambiguity in higher-degree powers $\wedge_*^m \alpha$, we distinguish three explicit parenthesization conventions for an $A$-valued form $\alpha \in \Omega^k(P; A)$.

\begin{definition}[Parenthesization conventions for powers of algebra-valued forms]\label{def:parenthesization}
\begin{enumerate}
    \item \emph{Full parenthesization:} All non-associative monomial parenthesizations $p_T(\alpha, \dots, \alpha)$ indexed by planar binary trees $T$ with $m$ leaves (defined formally below).
    \item \emph{Recursive binary-tree parenthesization:} Defined inductively for $m \ge 1$ by $\wedge_{*, \mathrm{bal}}^1 \alpha := \alpha$ and by exact binary halving
    \begin{equation}\label{eq:balanced_power}
    \wedge_{*, \mathrm{bal}}^m \alpha := \big(\wedge_{*, \mathrm{bal}}^{\lceil m/2 \rceil} \alpha\big) \wedge_* \big(\wedge_{*, \mathrm{bal}}^{\lfloor m/2 \rfloor} \alpha\big) \quad (m \ge 2).
    \end{equation}
    In particular, for $1 \le m \le 8$, recursive binary halving produces:
    \begin{align}
    \wedge_{*, \mathrm{bal}}^2 \alpha &= \alpha \wedge_* \alpha, \qquad \wedge_{*, \mathrm{bal}}^3 \alpha = (\alpha \wedge_* \alpha) \wedge_* \alpha, \qquad \wedge_{*, \mathrm{bal}}^4 \alpha = (\alpha \wedge_* \alpha) \wedge_* (\alpha \wedge_* \alpha), \nonumber\\
    \wedge_{*, \mathrm{bal}}^5 \alpha &= \big((\alpha \wedge_* \alpha) \wedge_* \alpha\big) \wedge_* (\alpha \wedge_* \alpha), \qquad \wedge_{*, \mathrm{bal}}^6 \alpha = \big((\alpha \wedge_* \alpha) \wedge_* \alpha\big) \wedge_* \big((\alpha \wedge_* \alpha) \wedge_* \alpha\big), \label{eq:binary_tree_5_to_8}\\
    \wedge_{*, \mathrm{bal}}^7 \alpha &= \big(\wedge_{*, \mathrm{bal}}^4 \alpha\big) \wedge_* \big(\wedge_{*, \mathrm{bal}}^3 \alpha\big), \qquad \wedge_{*, \mathrm{bal}}^8 \alpha = \big(\wedge_{*, \mathrm{bal}}^4 \alpha\big) \wedge_* \big(\wedge_{*, \mathrm{bal}}^4 \alpha\big).\nonumber
    \end{align}
    \item \emph{Quartic-block parenthesization:} Defined so that it agrees with $\wedge_{*, \mathrm{bal}}^m \alpha$ for $1 \le m \le 4$, and for $m \ge 5$ factors out leading quartic blocks $\wedge_{*, \mathrm{bal}}^4 \alpha$ recursively:
    \begin{equation}\label{eq:quartic_block_power}
    \wedge_{*, \mathrm{blk}}^m \alpha := \begin{cases}
    \wedge_{*, \mathrm{bal}}^m \alpha, & \text{if } 1 \le m \le 4, \\[0.1cm]
    \big(\wedge_{*, \mathrm{bal}}^4 \alpha\big) \wedge_* \big(\wedge_{*, \mathrm{blk}}^{m-4} \alpha\big), & \text{if } m \ge 5.
    \end{cases}
    \end{equation}
    By convention, when $m = 0$, $\big(\wedge_{*, \mathrm{bal}}^0 \alpha\big) \wedge_* \beta = \big(\wedge_{*, \mathrm{blk}}^0 \alpha\big) \wedge_* \beta := \beta$ omits the $\alpha$-factor.
\end{enumerate}

For complete formality, let $\mathcal T_{\mathcal P}(r)$ denote the relevant set of planar binary trees with $r$ leaves: $\mathcal T_{\mathrm{full}}(r)$ consists of all planar binary trees, $\mathcal T_{\mathrm{bal}}(r)$ consists of the unique tree recursively determined by $\lceil r/2\rceil$ and $\lfloor r/2\rfloor$, and $\mathcal T_{\mathrm{blk}}(r)$ consists of the unique tree recursively determined by $4$ and $r-4$ for $r\ge5$ and by the balanced tree for $r\le4$. For a tree $T=(T_L,T_R)$ and forms $\alpha_1,\dots,\alpha_r$, set inductively
\begin{equation}\label{eq:tree_product}
p_T(\alpha_1,\dots,\alpha_r):=
p_{T_L}(\alpha_1,\dots,\alpha_{|T_L|})
\wedge_*
p_{T_R}(\alpha_{|T_L|+1},\dots,\alpha_r),
\qquad p_\bullet(\alpha):=\alpha .
\end{equation}
Then $\wedge_{*,\mathcal P}^r\alpha:=p_{T^{\mathcal P}_r}(\alpha,\dots,\alpha)$ for $\mathcal P=\mathrm{bal},\mathrm{blk}$, while the full condition $\wedge_{*,\mathrm{full}}^r\alpha=0$ means $p_T(\alpha,\dots,\alpha)=0$ for every $T\in\mathcal T_{\mathrm{full}}(r)$.
\end{definition}

The three conventions answer slightly different questions. Full parenthesization is the strongest and most intrinsic condition, since it tests every possible tree; balanced powers provide a canonical recursively defined tree that is convenient in higher-degree functionals; and quartic-block powers deliberately isolate the balanced fourfold block, which is often forced to vanish by parity. The next lemmas separate these mechanisms so that each vanishing statement has a single, clear algebraic reason.

\begin{lemma}[Quartic-block vanishing in skew-commutative algebras]\label{lem:quartic_block_vanishing}
Let $(A, *)$ be a skew-commutative algebra (Definition \ref{def:skew_commutative}) and let $e \in \Omega^1(P; A)$ be an $A$-valued 1-form. Because $e \wedge_* e \in \Omega^2(P; A)$ is an even-degree form, \eqref{eq:even_form_jordan_projection} gives
\begin{equation}\label{eq:balanced_four_zero}
\wedge_{*, \mathrm{bal}}^4 e = (e \wedge_* e) \wedge_* (e \wedge_* e) = 0.
\end{equation}
Consequently, under \emph{quartic-block parenthesization} \eqref{eq:quartic_block_power}, $\wedge_{*, \mathrm{blk}}^m e = 0$ identically for all $m \ge 4$.
\end{lemma}

\begin{proof}
Since $e \wedge_* e$ has even degree $2$ and $(A, *)$ is skew-commutative, \eqref{eq:even_form_jordan_projection} yields $\wedge_{*, \mathrm{bal}}^4 e = (e \wedge_* e) \wedge_* (e \wedge_* e) = 0$. By \eqref{eq:quartic_block_power}, $\wedge_{*, \mathrm{blk}}^m e = (\wedge_{*, \mathrm{bal}}^4 e) \wedge_* (\wedge_{*, \mathrm{blk}}^{m-4} e) = 0$ for all $m \ge 4$.
\end{proof}

\begin{lemma}[Balanced binary powers and Jacobsthal survivor degrees]\label{lem:balanced_powers_survivors}
Let $(A, *)$ be a skew-commutative algebra and let $e \in \Omega^1(P; A)$. Under \emph{recursive binary-tree parenthesization} \eqref{eq:balanced_power}, let $J_r := \frac{2^r - (-1)^r}{3}$ ($r \ge 1$) denote the $r$-th Jacobsthal number ($J_1 = 1, J_2 = 1, J_3 = 3, J_4 = 5, J_5 = 11, J_6 = 21, J_7 = 43, \dots$, satisfying $J_{r+1} = 2 J_r + (-1)^r$), and define the set of binary-tree survivor degrees
\begin{equation}\label{eq:Jacobsthal_survivor_set}
\mathcal{S}_{\mathrm{bal}} := \{1, 2, 3\} \cup \bigcup_{r=3}^\infty \big\{2 J_r,\, J_{r+1}\big\} = \{1, 2, 3\} \cup \{5, 6\} \cup \{10, 11\} \cup \{21, 22\} \cup \{42, 43\} \cup \dots
\end{equation}
Then:
\begin{enumerate}
    \item[(a)] For every integer $m \notin \mathcal{S}_{\mathrm{bal}}$ (in particular, for $m = 4$, $7 \le m \le 9$, $12 \le m \le 20$, $23 \le m \le 41$, etc.), $\wedge_{*, \mathrm{bal}}^m e = 0$ holds identically in $\Omega^m(P; A)$. Moreover, if $\wedge_{*, \mathrm{bal}}^3 e = 0$ as well (which holds whenever $(A, *)$ is a Lie algebra), then $\wedge_{*, \mathrm{bal}}^m e = 0$ for \emph{all} $m \ge 3$; more generally, if $\wedge_{*, \mathrm{bal}}^{J_r} e = 0$ for some $r \ge 3$, then $\wedge_{*, \mathrm{bal}}^m e = 0$ for all $m \ge 2 J_r - 1$.
    \item[(b)] At each dyadic level $r \ge 3$, the possible surviving pair $\{2 J_r,\, J_{r+1}\} \subset \mathcal{S}_{\mathrm{bal}}$ is expressed recursively through the odd-degree form $\wedge_{*, \mathrm{bal}}^{J_r} e \in \Omega^{J_r}(P; A)$: the even-degree member is its exterior square,
    \[
    \wedge_{*, \mathrm{bal}}^{2 J_r} e = \big(\wedge_{*, \mathrm{bal}}^{J_r} e\big) \wedge_* \big(\wedge_{*, \mathrm{bal}}^{J_r} e\big) = \frac{1}{2}\big(\wedge_{*, \mathrm{bal}}^{J_r} e\big) \wedge_{[\cdot,\cdot]_*} \big(\wedge_{*, \mathrm{bal}}^{J_r} e\big),
    \]
    which by \eqref{eq:odd_form_comm_projection} projects onto the commutator bracket $[x,y]_* = 2\, x * y$ rather than the Jordan product, together with the odd-degree product of $\wedge_{*, \mathrm{bal}}^{J_r} e$ and its even neighbor $\wedge_{*, \mathrm{bal}}^{J_r + (-1)^r} e = \wedge_{*, \mathrm{bal}}^{2 J_{r-1}} e$:
    \[
    \wedge_{*, \mathrm{bal}}^{J_{r+1}} e = \begin{cases}
    \big(\wedge_{*, \mathrm{bal}}^{J_r} e\big) \wedge_* \big(\wedge_{*, \mathrm{bal}}^{2 J_{r-1}} e\big), & \text{if } r \text{ is odd } (J_{r+1} = 2 J_r - 1), \\[0.1cm]
    \big(\wedge_{*, \mathrm{bal}}^{2 J_{r-1}} e\big) \wedge_* \big(\wedge_{*, \mathrm{bal}}^{J_r} e\big), & \text{if } r \text{ is even } (J_{r+1} = 2 J_r + 1).
    \end{cases}
    \]
\end{enumerate}
\end{lemma}

\begin{proof}
Note that under recursive binary halving \eqref{eq:balanced_power}, an even degree $m = 2q$ satisfies $\wedge_{*, \mathrm{bal}}^{2q} e = (\wedge_{*, \mathrm{bal}}^q e) \wedge_* (\wedge_{*, \mathrm{bal}}^q e)$, which vanishes identically by \eqref{eq:even_form_jordan_projection} whenever $q$ is even, and can survive only when $q$ is odd and $\wedge_{*, \mathrm{bal}}^q e \neq 0$. Meanwhile, an odd degree $m = 2q + 1$ splits into $\lceil m/2 \rceil = q + 1$ and $\lfloor m/2 \rfloor = q$, so $\wedge_{*, \mathrm{bal}}^{2q+1} e = (\wedge_{*, \mathrm{bal}}^{q+1} e) \wedge_* (\wedge_{*, \mathrm{bal}}^q e)$ can survive only if the consecutive pair $\{q, q+1\}$ both survive at the previous level. Let $\mathcal{S}$ be the set of degrees not forced to vanish by these two rules, i.e.\ $1\in\mathcal{S}$, $2q\in\mathcal{S}$ if and only if $q\in\mathcal{S}$ is odd, and $2q+1\in\mathcal{S}$ if and only if $q,q+1\in\mathcal{S}$. Directly, $\mathcal{S}\cap[1,4]=\{1,2,3\}$; in particular no power of two $2^j\ge4$ lies in $\mathcal{S}$. We claim that $\mathcal{S}\cap I_r=\{2J_r,J_{r+1}\}$ for every $r\ge3$, where $I_r:=[2^{r-1}+1,\,2^r]$. For $r=3$, $5$ (halves $\{2,3\}$) and $6=2\cdot3$ lie in $\mathcal{S}$, while $7$ (halves $\{3,4\}$) and $8=2\cdot4$ do not, and $\{5,6\}=\{J_4,2J_3\}$. Assume the claim for $r$ and let $m\in I_{r+1}$. The halves of $m$ lie in $[2^{r-1},2^r]$ and $2^{r-1}\notin\mathcal{S}$, so they must lie in $\mathcal{S}\cap I_r=\{2J_r,J_{r+1}\}$, a pair of consecutive integers with $2J_r$ even and $J_{r+1}$ odd. If $m=2q$, then $q$ must be odd, so $q=J_{r+1}$ and $m=2J_{r+1}$. If $m=2q+1$, then $\{q,q+1\}=\{2J_r,J_{r+1}\}$ and $m=2J_r+J_{r+1}=J_{r+2}$ by the recurrence $J_{r+2}=J_{r+1}+2J_r$. Both values lie in $\mathcal{S}\cap I_{r+1}$, and they are consecutive since $J_{r+2}-2J_{r+1}=(-1)^{r+1}$. This closes the induction, so $\mathcal{S}=\mathcal{S}_{\mathrm{bal}}$ and $\wedge_{*, \mathrm{bal}}^m e = 0$ identically for all $m \notin \mathcal{S}_{\mathrm{bal}}$. For the sharper assertion, assume that $\wedge_{*, \mathrm{bal}}^{J_r}e=0$ for some $r\ge3$. The displayed formulas for $J_{r+1}$ then give both $\wedge_{*, \mathrm{bal}}^{2J_r}e=0$ and $\wedge_{*, \mathrm{bal}}^{J_{r+1}}e=0$. If $r$ is odd, $2J_r-1=J_{r+1}$, so the degree $2J_r-1$ already vanishes. If $r$ is even, $2J_r-1\notin\mathcal S_{\mathrm{bal}}$ lies in the complement of the survivor set and thus vanishes by the universal argument; moreover $2J_r$ vanishes by assumption and $2J_r+1=J_{r+1}$ by the recursion. For every higher degree the recursion expresses the only possible surviving pairs $2J_{r+1},J_{r+2}$ through the already vanished degrees $J_{r+1}$ and $2J_r$, so all $m\ge2J_r-1$ vanish. The preceding argument establishes the universal vanishing outside $\mathcal{S}_{\mathrm{bal}}$; it does not by itself assert that every degree in $\mathcal{S}_{\mathrm{bal}}$ is realized as nonzero in every algebra.
\end{proof}

\begin{lemma}[Rank and Lie-algebra cutoffs for parenthesized products]\label{lem:rank_lie_cutoffs}
Let $(A, *)$ be a skew-commutative algebra and let $e \in \Omega^1(P; A)$.
\begin{enumerate}
    \item \textbf{Rank cutoff:} If $e$ takes values in a $k$-dimensional subspace $V \subset A$, or more generally has pointwise rank $\le k$ (at each point the values lie in a local $k$-dimensional subspace, without requiring a fixed global subspace), then $\wedge_{*, \mathcal{P}}^m e = 0$ holds identically on $P$ for all $m > k$ and every parenthesization scheme $\mathcal{P}$ (since at each point $\Lambda^m(\mathbb{R}^k)^* = 0$ for $m > k$). In particular, if $\mathrm{rk}(e) \le 9$, then $\wedge_{*, \mathrm{bal}}^m e = 0$ for all $m \ge 7$.
    \item \textbf{Lie-algebra products:} If $(A,*)$ is a Lie algebra (for instance $\mathfrak{so}(k)$ with $X*Y=\frac12[X,Y]$), then every product of $m\ge3$ copies of $e$, under \emph{any} parenthesization, vanishes identically. In a non-Lie skew-commutative algebra, by contrast, left-normed products $((e \wedge_* e) \wedge_* e)\wedge_*e$ need not vanish at degree $4$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), if $e$ has pointwise rank $\le k$, then at each $p\in P$ choose a basis $v_1,\dots,v_k$ of a subspace containing $\operatorname{im}(e_p)$; then $e_p=\sum_{a=1}^k\lambda^a\otimes v_a$ for covectors $\lambda^a\in T_p^*P$. Every $m$-fold parenthesized product of $e_p$ is a linear combination of products of $m$ covectors from the $k$-dimensional span of the $\lambda^a$, and hence vanishes in $\Lambda^mT_p^*P$ for $m>k$. Since $p$ is arbitrary, the form is identically zero. If $k\le9$, the excluded degrees $7,8,9$ vanish by Lemma \ref{lem:balanced_powers_survivors}(a), the degrees $10,11$ vanish because $m>k$, and the induction on $J_r$ then annihilates every degree $m\ge7$.

For (2), evaluating $(e\wedge_*e)\wedge_*e$ on $v_1,v_2,v_3$ gives $2\sum_{\mathrm{cyc}}(e(v_1)*e(v_2))*e(v_3)$, twice the cyclic Jacobi expression $(a*b)*c+(b*c)*a+(c*a)*b$ of the skew-commutative product $*$, which vanishes when $(A,*)$ is a Lie algebra; similarly $e\wedge_*(e\wedge_*e)$ vanishes by the right Jacobi identity. Every full binary tree with $r\ge3$ leaves has an internal node whose subtree has $3$ or $4$ leaves and whose two children have at most $2$ leaves; at that node the product is one of
\[
(e\wedge_*e)\wedge_*e,\qquad e\wedge_*(e\wedge_*e),\qquad (e\wedge_*e)\wedge_*(e\wedge_*e).
\]
The first two vanish in a Lie algebra; the third is the exterior square of the even-degree form $e\wedge_*e$ and therefore vanishes in every skew-commutative algebra by \eqref{eq:even_form_jordan_projection}. Since a subproduct vanishes, the whole tree evaluates to zero. In a non-Lie skew-commutative algebra the degree-$4$ left-normed product need not vanish; this possibility is not used in the remaining vanishing assertions.
\end{proof}

\begin{remark}[Full Parenthesizations and Symmetric Even Subtrees]\label{rem:full_parenthesization_symmetric}
In a skew-commutative algebra, a planar binary tree $T\in\mathcal T_{\mathrm{full}}(r)$ evaluated on a single $1$-form $e$ vanishes whenever it contains an internal node whose two child subtrees are identical and have an even number $2s$ of leaves: the two children evaluate to the same $A$-valued form $\alpha\in\Omega^{2s}(P;A)$ of even degree, and the parity dichotomy \eqref{eq:even_form_jordan_projection} gives $\alpha\wedge_*\alpha=\alpha\wedge_{\circ_*}\alpha=0$. In particular every tree containing a balanced four-leaf subtree vanishes identically. This explains why the balanced and quartic-block conventions admit uniform degree cutoffs in Lemmas \ref{lem:quartic_block_vanishing} and \ref{lem:balanced_powers_survivors}, whereas arbitrary comb trees do not possess such symmetric even nodes and a full-parenthesization cutoff requires additional algebraic identities (such as the Lie identity in Lemma \ref{lem:rank_lie_cutoffs}(2)).
\end{remark}

\begin{definition}[Derived series, derived length, and solvable algebras]\label{def:derived_length}
The \emph{derived series} of an algebra $A$ is defined inductively by $A^{(0)}:=A$ and $A^{(r+1)}:=\operatorname{span}_{\mathbb R}\{x*y:x,y\in A^{(r)}\}$ \cite{SchaferBook, Sweedler}. The \emph{derived length} is
\[
\ell(A):=\min\{r\ge0:A^{(r)}=0\}
\]
(with $\ell(A)=\infty$ if no such $r$ exists). An algebra with $\ell(A)<\infty$ is called \emph{solvable} (or \emph{derived-nilpotent}); thus an algebra of derived length at most $s$ is one satisfying $A^{(s)}=0$. For an integer $k\ge0$, an algebra satisfying $A^{(k)}=0$ is called \emph{$k$-solvable}. In the terminology of \cite{MartinsBiezunerEHP}, solvability degree $s_0$ means $A^{(s_0+1)}=0$ (so a $k$-solvable algebra has solvability degree at most $k-1$).
\end{definition}

For any $\alpha\in\Omega^k(P;A)$ and the iterated squaring sequence $\alpha^{[0]}:=\alpha$, $\alpha^{[m+1]}:=\alpha^{[m]}\wedge_*\alpha^{[m]}$, induction gives
\[
\alpha^{[m]}\in\Omega^{2^m k}(P;A^{(m)}),
\qquad\text{hence}\qquad
\alpha^{[m]}=0\quad\text{for every }m\ge\ell(A).
\]
In particular, $A^{(s+1)}=0$ is equivalent to $\ell(A)\le s+1$.

\subsection{Algebra-valued bundles}

Let $M$ be a smooth $n$-manifold, let $\pi : P \to M$ be a principal $G$-bundle with structure Lie group $G$ and Lie algebra $\mathfrak{g}$, and let $(A, *)$ be a finite-dimensional real (or complex) algebra equipped with a smooth representation by algebra automorphisms:
\begin{equation}\label{eq:rho_aut_rep}
\rho : G \longrightarrow \mathrm{Aut}_{\mathrm{Alg}}(A) \subset \mathrm{GL}(A), \qquad \rho(g)(x * y) = \rho(g)(x) * \rho(g)(y) \quad (\forall g \in G,\, x, y \in A).
\end{equation}
Differentiating $\rho$ at the identity element $e \in G$ yields a Lie algebra representation by derivations of $(A, *)$:
\begin{equation}\label{eq:drho_derivation}
d\rho : \mathfrak{g} \longrightarrow \mathrm{Der}(A), \qquad d\rho(X)(x * y) = d\rho(X)(x) * y + x * d\rho(X)(y) \quad (\forall X \in \mathfrak{g},\, x, y \in A).
\end{equation}
Because $G$ acts on $A$ by algebra automorphisms, the associated vector bundle
\begin{equation}\label{eq:associated_algebra_bundle}
E_A := P \times_\rho A \longrightarrow M
\end{equation}
is a smooth \emph{algebra bundle} over $M$ with typical fiber $(A, *)$, whose fiberwise multiplication is well-defined by $[p, x] * [p, y] := [p, x * y]$. Moreover, for every $G$-invariant subspace $V \subset A$ (in particular, for every $\mathrm{Aut}_{\mathrm{Alg}}(A)$-invariant subspace such as the commutator subspace $[A, A]_*$, the derived terms $A^{(r)}$, or the Lie nucleus $\mathcal{N}_{\mathrm{Lie}}(A)$), $E_V := P \times_\rho V \subset E_A$ is a canonical smooth vector subbundle of $E_A$.

For each $k \ge 0$, let $\Omega^k_{\mathrm{eq},\rho}(P; A)$ denote the space of $\rho$-equivariant $A$-valued $k$-forms $\alpha \in \Omega^k(P; A)$ satisfying $R_g^* \alpha = \rho(g^{-1}) \circ \alpha$ for all $g \in G$, and let
\begin{equation}\label{eq:heq_forms}
\Omega^k_{\mathrm{heq},\rho}(P; A) := \left\{ \alpha \in \Omega^k_{\mathrm{eq},\rho}(P; A) \;\middle|\; i_{\underline{X}} \alpha = 0 \text{ for all } X \in \mathfrak{g} \right\}
\end{equation}
denote the subspace of \emph{horizontal}, $\rho$-equivariant $A$-valued $k$-forms on $P$, where $\underline{X}_p := \left.\frac{d}{dt}\right|_{t=0} p \cdot \exp(tX)$ is the fundamental vertical vector field generated by $X \in \mathfrak{g}$. Because $\rho(g) \in \mathrm{Aut}_{\mathrm{Alg}}(A)$ and $i_{\underline{X}}(\alpha \wedge_* \beta) = (i_{\underline{X}}\alpha) \wedge_* \beta + (-1)^{\deg\alpha}\alpha \wedge_* (i_{\underline{X}}\beta)$, the direct sum $\Omega^\bullet_{\mathrm{heq},\rho}(P; A) = \bigoplus_{k=0}^n \Omega^k_{\mathrm{heq},\rho}(P; A)$ is a $\mathbb{Z}$-graded subalgebra of $(\Omega^\bullet(P; A), \wedge_*)$. The canonical \emph{Weil isomorphism} \cite{KobayashiNomizu, MichorGauge}
\begin{equation}\label{eq:Weil_isomorphism}
j : \Omega^\bullet_{\mathrm{heq},\rho}(P; A) \xrightarrow{\;\sim\;} \Omega^\bullet(M; E_A), \qquad j(\alpha)_{\pi(p)}\big(d\pi_p(v_1), \dots, d\pi_p(v_k)\big) := \big[p,\, \alpha_p(v_1, \dots, v_k)\big],
\end{equation}
is an isomorphism of $\mathbb{Z}$-graded algebras: $j(\alpha \wedge_* \beta) = j(\alpha) \wedge_* j(\beta)$ for all $\alpha, \beta \in \Omega^\bullet_{\mathrm{heq},\rho}(P; A)$, and for every $G$-invariant subspace $V \subset A$, $j$ maps $\Omega^k_{\mathrm{heq},\rho}(P; V)$ isomorphically onto $\Omega^k(M; E_V)$. Equivalently, the following square commutes:
\[
\xymatrix{
\Omega^\bullet_{\mathrm{heq},\rho}(P;A)\times\Omega^\bullet_{\mathrm{heq},\rho}(P;A)
  \ar[r]^-{\wedge_*} \ar[d]_{j\times j}
& \Omega^\bullet_{\mathrm{heq},\rho}(P;A) \ar[d]^{j} \\
\Omega^\bullet(M;E_A)\times\Omega^\bullet(M;E_A)
  \ar[r]_-{\wedge_*}
& \Omega^\bullet(M;E_A).
}
\]

Before introducing the action functionals, we record the kind of fiberwise scalar functional that will be applied to algebra-valued forms. The point is that such a functional need not come from an invariant or cyclic trace; both possibilities will be distinguished explicitly.

\begin{definition}[Trace operators and cyclic traces]\label{def:bundle_functional}
A \emph{trace operator} (also called a smooth \emph{bundle linear functional}) on $E_A$ is a fiberwise linear bundle morphism $\mathrm{tr}_\xi : E_A \to M \times \mathbb{R}$ determined by a smooth global section $\xi \in \Gamma(E_A^*)$ of the dual bundle $E_A^* = P \times_{\rho^*} A^*$ via $\mathrm{tr}_\xi(\Psi) := \langle \xi, \Psi \rangle \in \Omega^\bullet(M; \mathbb{R})$ for $\Psi \in \Omega^\bullet(M; E_A)$. Equivalently, $\xi = j(\hat{\xi})$ corresponds to a $G$-equivariant map $\hat{\xi} : P \to A^*$ satisfying $\hat{\xi}(p \cdot g) = \rho(g)^* \hat{\xi}(p)$. This is only a fiberwise linear functional, not automatically a cyclic or invariant trace; when a product is present and we call such a functional a \emph{cyclic trace}, we mean $\tau(x*y)=\tau(y*x)$ on the relevant quotient algebra (and, for constant functionals, invariance under the structure group is stated separately when needed). We further say that $\tau$ is:
\begin{enumerate}
    \item \emph{trace-associative} if $\tau((x*y)*z)=\tau(x*(y*z))$ for all $x,y,z\in A$;
    \item \emph{totally trace-associative} if, for every $m\ge2$ and all $x_1,\dots,x_m\in A$, the scalar $\tau(p_T(x_1,\dots,x_m))$ is independent of the planar binary tree $T$ with $m$ leaves;
    \item \emph{Jacobiator-null} if
    \[
    \tau\bigl(\mathrm{Jac}_{[\cdot,\cdot]_*}(x,y,z)*w\bigr)=0
    \qquad\text{for all }x,y,z,w\in A;
    \]
    when $\tau$ is cyclic this is also equivalent to $\tau\bigl(A*\mathrm{Jac}_{[\cdot,\cdot]_*}(A,A,A)\bigr)=\{0\}$.
\end{enumerate}
\end{definition}

Such sections arise in two geometric ways:
\begin{enumerate}
    \item[(T1)] \emph{$G$-Invariant Linear Functional:} If $\tau_0 \in (A^*)^G$ is a constant $G$-invariant linear functional on $A$ (e.g., the matrix trace on $\mathfrak{gl}(k; \mathbb{R})$ or the central projection $\mathfrak{u}(k) \to \mathfrak{u}(1) \simeq \mathbb{R}$), then $\hat{\xi}(p) \equiv \tau_0$ defines a strictly $G$-invariant bundle linear functional $\mathrm{tr}_{\tau_0} : E_A \to M \times \mathbb{R}$. Note that if $\rho = \mathrm{Ad}$ on a Lie algebra $A = \mathfrak{g}$, any $\mathrm{Ad}_G$-invariant linear functional $\tau_0 \in (\mathfrak{g}^*)^G$ vanishes identically on the derived subalgebra $[\mathfrak{g}, \mathfrak{g}]$ (though for a reductive Lie algebra $\mathfrak{g} = \mathfrak{z}(\mathfrak{g}) \oplus [\mathfrak{g}, \mathfrak{g}]$ it may be non-zero on the center $\mathfrak{z}(\mathfrak{g})$; however, any interaction term taking values strictly inside $[A, A]_*$ or $[\mathfrak{g}, \mathfrak{g}]$ is still annihilated by $\tau_0$).
    \item[(T2)] \emph{Coadjoint Background Section:} When $(A^*)^G = \{0\}$ on $[A, A]_*$, any smooth non-zero section $\xi \in \Gamma(E_A^*)$ defines a bundle linear functional $\mathrm{tr}_\xi : E_A \to M \times \mathbb{R}$. Wherever $\xi(x) \neq 0$, choosing $\xi$ acts as a symmetry-breaking background field that reduces the internal structure group $G$ at $x$ to the stabilizer subgroup $G_{\xi(x)} \subset G$.
\end{enumerate}

\subsection{Algebra-valued connections}

\begin{definition}[Pure $A$-connections]\label{def:pure_A_connection}
Let $\pi : P \to M$ be a principal $G$-bundle and let $(A, *)$ be an $R$-algebra with automorphism representation $\rho : G \to \mathrm{Aut}_{\mathrm{Alg}}(A)$. A \emph{pure $A$-connection} on $P$ is an $A$-valued 1-form $D \in \Omega^1(P; A)$. Its \emph{field strength} (or \emph{curvature}) is the $A$-valued 2-form $F_D \in \Omega^2(P; A)$ given by
\begin{equation}\label{eq:pure_curvature}
F_D := dD + \frac{1}{2} D \wedge_* D = dD + \frac{1}{4} D \wedge_{[\cdot,\cdot]_*} D,
\end{equation}
and its \emph{commutator covariant exterior derivative} $d_D^{[\cdot,\cdot]_*} : \Omega^k(P; A) \to \Omega^{k+1}(P; A)$ is defined by
\begin{equation}\label{eq:comm_covariant_ext_deriv}
d_D^{[\cdot,\cdot]_*} \alpha := d\alpha + \frac{1}{2} D \wedge_{[\cdot,\cdot]_*} \alpha = d\alpha + \frac{1}{2}\big(D \wedge_* \alpha - (-1)^k \alpha \wedge_* D\big).
\end{equation}
For any $k$-form $\Phi \in \Omega^k(P; A)$ and $0$-form $\epsilon \in \Omega^0(P; A)$, we write $[\Phi, \epsilon]_* := \Phi \wedge_{[\cdot,\cdot]_*} \epsilon = \Phi \wedge_* \epsilon - \epsilon \wedge_* \Phi = -[\epsilon, \Phi]_* \in \Omega^k(P; A)$; for a $0$-form $a\in A$ and a $k$-form $\alpha$, $[a,\alpha]_*:=a\wedge_*\alpha-\alpha\wedge_* a$.
\end{definition}

\begin{definition}[Graded $A$-connections]\label{def:graded_A_connection}
If $A = \bigoplus_{m \in \mathfrak{m}} A^m$ is an $\mathfrak{m}$-graded algebra ($A^{m_1} * A^{m_2} \subset A^{m_1+m_2}$), an $A$-connection $D \in \Omega^1(P; A)$ decomposes algebraically along the constant vector space direct sum $A = \bigoplus_{m \in \mathfrak{m}} A^m$ as $D = \sum_{m \in \mathfrak{m}} D^m$ with $D^m \in \Omega^1(P; A^m)$, and its curvature $F_D = \sum_{m \in \mathfrak{m}} (F_D)^m \in \bigoplus_{m \in \mathfrak{m}} \Omega^2(P; A^m)$ has homogeneous algebra components
\begin{equation}\label{eq:graded_curvature_components}
(F_D)^m = d(D^m) + \frac{1}{2} \sum_{m_1 + m_2 = m} D^{m_1} \wedge_* D^{m_2} \in \Omega^2(P; A^m).
\end{equation}
\end{definition}

\begin{lemma}[Refined Derived--Jordan filtration]\label{lem:derived_jordan_filtration}
Let $A$ be a finite-dimensional $k$-solvable algebra (Definition \ref{def:derived_length}), and define $C_1(A):=[A,A]_*$ and
\[
C_{m+1}(A):=\operatorname{span}\{x\circ_* y:x,y\in C_m(A)\}\qquad(m\ge1).
\]
Then $C_m(A)\subset A^{(m)}$ for every $m\ge1$. For every $D\in\Omega^1(P;A)$, with $D^{[0]}:=D$ and $D^{[m+1]}:=D^{[m]}\wedge_*D^{[m]}$, one has
\[
D\wedge_*D=D^{[1]}\in\Omega^2(P;C_1(A)),\qquad
D^{[m]}\in\Omega^{2^m}(P;C_m(A))\quad(m\ge1),
\]
and hence
\[
(D\wedge_*D)^{[m]}=D^{[m+1]}\in\Omega^{2^{m+1}}(P;C_{m+1}(A))\subset\Omega^{2^{m+1}}(P;A^{(m+1)}).
\]
In particular, since $A^{(k)}=0$, one has $D^{[k]}=0$ and $(D\wedge_*D)^{[m]}=0$ for all $m\ge k-1$.
\end{lemma}

\begin{proof}
Since $C_1(A)=[A,A]_*\subset A^{(1)}$ and $C_{m+1}(A)=\operatorname{span}\{x\circ_*y:x,y\in C_m(A)\}\subset C_m(A)*C_m(A)\subset A^{(m)}*A^{(m)}=A^{(m+1)}$ by induction, we have $C_m(A)\subset A^{(m)}$ for all $m\ge1$. By the odd-degree projection, $D^{[1]}=D\wedge_*D\in\Omega^2(P;C_1(A))$. For $m\ge1$, the form $D^{[m]}$ has even degree $2^m$, so its exterior square projects onto the Jordan product of its values by \eqref{eq:even_form_jordan_projection}; hence $D^{[m+1]}\in\Omega^{2^{m+1}}(P;C_{m+1}(A))$. The final vanishing follows from $C_k(A)\subset A^{(k)}=0$.
\end{proof}

We now establish the exact algebraic and geometric conditions under which the curvature $F_D$, the covariant exterior derivative $d_D^{[\cdot,\cdot]_*} \alpha$, and the Jacobiator forms of $D$ are horizontal and $\rho$-equivariant on $P$, so that they descend to $E_A \to M$ via the Weil isomorphism $j$.

Given an alternating trilinear bracket $J(x,y,z)$ on $A$ (such as $\mathrm{Jac}_{[\cdot,\cdot]_*}(x,y,z)$ or $\mathrm{Jac}_\curlywedge(x,y,z) := (x \curlywedge y) \curlywedge z + (y \curlywedge z) \curlywedge x + (z \curlywedge x) \curlywedge y$, both of which are alternating), for any forms $\alpha \in \Omega^{k_1}(P; A)$, $\beta \in \Omega^{k_2}(P; A)$, and $\gamma \in \Omega^{k_3}(P; A)$ with $K = k_1 + k_2 + k_3$, we define $J(\alpha, \beta, \gamma) \in \Omega^K(P; A)$ by
\begin{equation}\label{eq:Jac_form_normalization}
J(\alpha, \beta, \gamma)_p(v_1, \dots, v_K) := \frac{1}{k_1!\, k_2!\, k_3!} \sum_{\sigma \in S_K} \mathrm{sign}(\sigma)\, J\big(\alpha_p(v_{\sigma(1)}, \dots), \beta_p(\dots), \gamma_p(\dots, v_{\sigma(K)})\big).
\end{equation}
In particular, for $D \in \Omega^1(P; A)$ and $\epsilon \in \Omega^0(P; A)$, evaluating \eqref{eq:Jac_form_normalization} on $v_1, v_2 \in T_p P$ gives $J(D, D, \epsilon)_p(v_1, v_2) = 2\, J(D_p(v_1), D_p(v_2), \epsilon(p))$, while on $v_1, v_2, v_3 \in T_p P$ it gives $J(D, D, D)_p(v_1, v_2, v_3) = 6\, J(D_p(v_1), D_p(v_2), D_p(v_3))$.

\begin{definition}[Ehresmann-admissible $A$-connections]\label{def:ehresmann_admissible}
Let $\pi : P \to M$ be a principal $G$-bundle, let $\rho : G \to \mathrm{Aut}_{\mathrm{Alg}}(A)$ be a representation of $G$ by algebra automorphisms of $(A, *)$, and let $\eta : \mathfrak{g} \to A$ be a $G$-equivariant linear map ($\eta(\mathrm{Ad}_g X) = \rho(g)(\eta(X))$ for all $g \in G$, $X \in \mathfrak{g}$). Define the space of \emph{$\eta$-compatible Ehresmann $A$-connections} on $P$ by
\begin{equation}\label{eq:Ehresmann_conn_space}
\mathrm{Conn}_{\rho,\eta}(P; A) := \left\{ D \in \Omega^1_{\mathrm{eq},\rho}(P; A) \;\middle|\; D(\underline{X}) = \eta(X) \text{ for all } X \in \mathfrak{g} \right\}.
\end{equation}
We say that $(\rho,\eta)$ satisfies the \emph{Ehresmann intertwining condition}, and that $D\in\mathrm{Conn}_{\rho,\eta}(P;A)$ is \emph{admissible}, when
\begin{equation}\label{eq:Ehresmann_commutator_intertwine}
d\rho(X)(y) = \frac{1}{2}[\eta(X), y]_* = \frac{1}{2}\big(\eta(X) * y - y * \eta(X)\big) \qquad (\forall X \in \mathfrak{g},\, y \in A)
\end{equation}
holds.
\end{definition}

Geometrically, condition \eqref{eq:Ehresmann_commutator_intertwine} is the compatibility between the vertical values of $D$ and the infinitesimal action of $G$ on $A$; it is what makes the curvature and the associated covariant operations descend from $P$ to the base manifold. In the classical case where $(A, *)$ is a Lie algebra $(\mathfrak{g}, [\cdot,\cdot]_{\mathfrak{g}})$ with $* = [\cdot,\cdot]_{\mathfrak{g}}$ and $\eta = \mathrm{id}_{\mathfrak{g}}$, the commutator of $*$ is $[x, y]_* = [x, y]_{\mathfrak{g}} - [y, x]_{\mathfrak{g}} = 2[x, y]_{\mathfrak{g}}$, so $\frac{1}{2}[\eta(X), y]_* = [X, y]_{\mathfrak{g}} = \mathrm{ad}_X(y)$ recovers the standard adjoint representation.

\begin{proposition}[Lie nucleus constraint and connection regimes]\label{prop:Cartan_Ehresmann}
Assume the setting of Definition \ref{def:ehresmann_admissible} and suppose that \eqref{eq:Ehresmann_commutator_intertwine} holds. Then:
\begin{enumerate}
    \item \textbf{Lie Nucleus Constraint:} Because $d\rho(X) \in \mathrm{Der}(A)$ is a derivation of $(A, *)$ and hence of $(A, [\cdot,\cdot]_*)$, condition \eqref{eq:Ehresmann_commutator_intertwine} forces the image of $\eta$ to lie in the Lie nucleus \eqref{eq:Lie_nucleus} of $(A, [\cdot,\cdot]_*)$:
    \begin{equation}\label{eq:eta_Lie_nucleus_constraint}
    \eta(\mathfrak{g}) \subset \mathcal{N}_{\mathrm{Lie}}(A).
    \end{equation}
    More precisely, under \eqref{eq:Ehresmann_commutator_intertwine} the map $\frac{1}{2}\mathrm{ad}^{[\cdot,\cdot]_*}_{\eta(X)}=d\rho(X)$ is automatically a derivation of both $(A,*)$ and $(A,[\cdot,\cdot]_*)$; the Jacobi identity shows that a derivation of the form $\frac12\mathrm{ad}^{[\cdot,\cdot]_*}_z$ exists only for $z\in\mathcal N_{\mathrm{Lie}}(A)$. Conversely, for $z\in\mathcal N_{\mathrm{Lie}}(A)$ the map $\frac12\mathrm{ad}^{[\cdot,\cdot]_*}_z$ is a derivation of the commutator bracket, and it is a derivation of the full product $*$ if and only if it also satisfies the Jordan-derivation identity $[z, y \circ_* w]_* = [z, y]_* \circ_* w + y \circ_* [z, w]_*$ for all $y,w\in A$ (which is automatic on $\mathcal N_{\mathrm{Lie}}(A)$ when $(A,*)$ is skew-commutative or associative). In particular, if $\mathcal{N}_{\mathrm{Lie}}(A) = \{0\}$ (for example on the $7$-dimensional octonionic Malcev algebra $\mathrm{Im}(\mathbb{O})$, where $\mathrm{Jac}_{[\cdot,\cdot]_*}(x,y,z) = 6\,\mathrm{Assoc}_{\mathbb{O}}(x,y,z)$ and $\mathcal{N}_{\mathrm{assoc}}(\mathbb{O}) = \mathbb{R}\cdot 1$, hence $\mathcal{N}_{\mathrm{Lie}}(\mathrm{Im}(\mathbb{O})) = \mathrm{Im}(\mathbb{O}) \cap \mathbb{R}\cdot 1 = \{0\}$), then \eqref{eq:Ehresmann_commutator_intertwine} forces $\eta(\mathfrak g)=\{0\}$ and $d\rho=0$ on the identity component of $G$.
    \item \textbf{Affine vs.\ Linear Connection Regimes:}
    \begin{enumerate}
        \item \emph{Affine Ehresmann Regime ($\eta \neq 0$):} Choosing any principal connection $\omega_0 \in \mathrm{Conn}(P; \mathfrak{g})$, $D_0 := \eta \circ \omega_0 \in \mathrm{Conn}_{\rho,\eta}(P; A)$ is a basepoint connection and $\mathrm{Conn}_{\rho,\eta}(P; A) = D_0 + \Omega^1_{\mathrm{heq},\rho}(P; A)$ is a non-empty \emph{affine space} modeled on $\Omega^1_{\mathrm{heq},\rho}(P; A) \simeq \Omega^1(M; E_A)$.
        \item \emph{Linear/Horizontal Regime ($\eta = 0$, $d\rho = 0$):} When $G$ acts trivially on $A$ (and, on a trivial bundle, in the flat trivialization), so that $d\rho=0$, the choice $\eta = 0$ satisfies \eqref{eq:Ehresmann_commutator_intertwine} and \eqref{eq:eta_Lie_nucleus_constraint} for \emph{every} algebra $(A, *)$ without any Lie-nucleus restriction, and $\mathrm{Conn}^{\mathrm{lin}}(P; A) := \mathrm{Conn}_{\rho,0}(P; A) = \Omega^1_{\mathrm{heq},\rho}(P; A) \simeq \Omega^1(M; E_A)$ is a \emph{real vector space}. Since $d\rho=0$, the representation factors through a discrete action; consequently $E_A$ carries the canonical flat connection characterized by local parallelism of its horizontal local frames.
    \end{enumerate}
    \item \textbf{Converse under a Pointwise Spanning Hypothesis:} Let $D\in\mathrm{Conn}_{\rho,\eta}(P;A)$. If $F_D$ is horizontal, then for every $p\in P$, every $X\in\mathfrak g$ and every $y\in\operatorname{im}(D_p:T_pP\to A)$,
    \[
    d\rho(X)(y)=\frac12[\eta(X),y]_*.
    \]
    In particular, if $\operatorname{im}(D_p:T_pP\to A)=A$ for every $p\in P$, then \eqref{eq:Ehresmann_commutator_intertwine} holds for all $y\in A$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (1), since $\rho(G) \subset \mathrm{Aut}_{\mathrm{Alg}}(A)$, each $d\rho(X)$ is a derivation of $(A, *)$ and therefore a derivation of both $[y, z]_* = y * z - z * y$ and $y \circ_* z = \frac{1}{2}(y * z + z * y)$. On the other hand, expanding $\frac{1}{2}[\eta(X), [y, z]_*]_* - [\frac{1}{2}[\eta(X), y]_*, z]_* - [y, \frac{1}{2}[\eta(X), z]_*]_*$ gives $-\frac{1}{2}\mathrm{Jac}_{[\cdot,\cdot]_*}(\eta(X), y, z)$, so $\frac{1}{2}\mathrm{ad}^{[\cdot,\cdot]_*}_{\eta(X)}$ is a derivation of $[\cdot,\cdot]_*$ if and only if $\mathrm{Jac}_{[\cdot,\cdot]_*}(\eta(X), y, z) = 0$ for all $y, z \in A$, i.e., $\eta(X) \in \mathcal{N}_{\mathrm{Lie}}(A)$ (and is a derivation of the full product $*$ if and only if $\frac{1}{2}\mathrm{ad}^{[\cdot,\cdot]_*}_{\eta(X)}$ also acts as a derivation on $y \circ_* z$, which is automatic on $\mathcal{N}_{\mathrm{Lie}}(A)$ when $y \circ_* z = 0$ or when $*$ is associative).

For (2), the affine assertion is immediate from $i_{\underline{X}}(D_1 - D_2) = \eta(X) - \eta(X) = 0$, and the linear case is the specialization $\eta=0$, $d\rho=0$.

For (3), let $X\in\mathfrak g$, $p\in P$, and $v\in T_pP$ be arbitrary (vertical or horizontal). The Cartan formula and $\rho$-equivariance of $D$ give, as in the proof of Lemma \ref{lem:descent_admissible} below,
\[
(i_{\underline X}dD)_p(v)=-d\rho(X)\bigl(D_p(v)\bigr),
\]
while the interior-product identity for $\frac12 D\wedge_*D$ gives
\[
\left(i_{\underline X}\tfrac12D\wedge_*D\right)_p(v)=\frac12[\eta(X),D_p(v)]_*.
\]
Thus
\[
0=(i_{\underline X}F_D)_p(v)
=-d\rho(X)\bigl(D_p(v)\bigr)+\frac12[\eta(X),D_p(v)]_*.
\]
By linearity this holds for every $y\in\operatorname{im}(D_p:T_pP\to A)$; if $\operatorname{im}D_p=A$ at every $p$, it is precisely \eqref{eq:Ehresmann_commutator_intertwine}.
\end{proof}

\begin{lemma}[Horizontal descent of curvature, covariant derivative, and Jacobiator forms]\label{lem:descent_admissible}
In the setting of Definition \ref{def:ehresmann_admissible}, assume \eqref{eq:Ehresmann_commutator_intertwine}. For every $D \in \mathrm{Conn}_{\rho,\eta}(P; A)$, every $\alpha \in \Omega^k_{\mathrm{heq},\rho}(P; A)$, and every $\epsilon \in \Omega^0_{\mathrm{heq},\rho}(P; A)$:
\begin{enumerate}
    \item[(a)] The curvature $F_D = dD + \frac{1}{2} D \wedge_* D$ lies in $\Omega^2_{\mathrm{heq},\rho}(P; A)$ and descends via $j$ to $j(F_D) \in \Omega^2(M; E_A)$;
    \item[(b)] The commutator covariant exterior derivative $d_D^{[\cdot,\cdot]_*} \alpha$ lies in $\Omega^{k+1}_{\mathrm{heq},\rho}(P; A)$ and descends via $j$ to a well-defined operator $d_{\nabla_D}^{[\cdot,\cdot]_*}$ making the following diagram commute:
    \[
    \xymatrix{
    \Omega^k_{\mathrm{heq},\rho}(P;A) \ar[r]^-{d_D^{[\cdot,\cdot]_*}} \ar[d]_{j}
    & \Omega^{k+1}_{\mathrm{heq},\rho}(P;A) \ar[d]^{j} \\
    \Omega^k(M;E_A) \ar[r]_-{d_{\nabla_D}^{[\cdot,\cdot]_*}}
    & \Omega^{k+1}(M;E_A),
    }
    \]
    where $d_{\nabla_D}^{[\cdot,\cdot]_*}(j(\alpha)) := j(d_D^{[\cdot,\cdot]_*} \alpha)$;
    \item[(c)] By the Lie nucleus inclusion \eqref{eq:eta_Lie_nucleus_constraint}, the Jacobiator forms $\mathrm{Jac}_{[\cdot,\cdot]_*}(D, D, D) \in \Omega^3(P; A)$ and $\mathrm{Jac}_{[\cdot,\cdot]_*}(D, D, \epsilon) \in \Omega^2(P; A)$ are horizontal and $\rho$-equivariant, i.e., lie in $\Omega^3_{\mathrm{heq},\rho}(P; A)$ and $\Omega^2_{\mathrm{heq},\rho}(P; A)$, and descend via $j$ to $\Omega^3(M; E_A)$ and $\Omega^2(M; E_A)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), $\rho$-equivariance of $D$ and $\rho(g) \in \mathrm{Aut}_{\mathrm{Alg}}(A)$ immediately imply $R_g^* F_D = \rho(g^{-1}) \circ F_D$. For horizontality, differentiating $R_{\exp(tX)}^* D = \rho(\exp(-tX)) \circ D$ at $t = 0$ via Cartan's magic formula $L_{\underline{X}} D = i_{\underline{X}} dD + d(i_{\underline{X}} D)$ and using $i_{\underline{X}} D = \eta(X) = \mathrm{const}$ gives $i_{\underline{X}} dD = -d\rho(X)(D) = -\frac{1}{2}[\eta(X), D]_*$. Meanwhile, by \eqref{eq:odd_form_comm_projection}, $i_{\underline{X}}(\frac{1}{2} D \wedge_* D) = \frac{1}{4} i_{\underline{X}}(D \wedge_{[\cdot,\cdot]_*} D) = \frac{1}{2}[i_{\underline{X}} D, D]_* = \frac{1}{2}[\eta(X), D]_*$. Summing the two terms gives $i_{\underline{X}} F_D = 0$, so $F_D \in \Omega^2_{\mathrm{heq},\rho}(P; A)$.

For (b), if $\alpha \in \Omega^k_{\mathrm{heq},\rho}(P; A)$, then $i_{\underline{X}} \alpha = 0$ and $L_{\underline{X}} \alpha = i_{\underline{X}} d\alpha = -d\rho(X)(\alpha) = -\frac{1}{2}[\eta(X), \alpha]_*$, while $i_{\underline{X}}(\frac{1}{2} D \wedge_{[\cdot,\cdot]_*} \alpha) = \frac{1}{2}[\eta(X), \alpha]_* - \frac{1}{2} D \wedge_{[\cdot,\cdot]_*} (i_{\underline{X}}\alpha) = \frac{1}{2}[\eta(X), \alpha]_*$, so $i_{\underline{X}}(d_D^{[\cdot,\cdot]_*} \alpha) = 0$.

For (c), for any $X \in \mathfrak{g}$ and tangent vectors $v_1, v_2 \in T_p P$, \eqref{eq:Jac_form_normalization} and \eqref{eq:eta_Lie_nucleus_constraint} give
\[
\big(i_{\underline{X}}\mathrm{Jac}_{[\cdot,\cdot]_*}(D, D, D)\big)_p(v_1, v_2) = 6\, \mathrm{Jac}_{[\cdot,\cdot]_*}\big(\eta(X), D_p(v_1), D_p(v_2)\big) = 0,
\]
and $\big(i_{\underline{X}}\mathrm{Jac}_{[\cdot,\cdot]_*}(D, D, \epsilon)\big)_p(v_1) = 2\, \mathrm{Jac}_{[\cdot,\cdot]_*}(\eta(X), D_p(v_1), \epsilon(p)) = 0$ because $\eta(X) \in \mathcal{N}_{\mathrm{Lie}}(A)$. Since $\rho(G) \subset \mathrm{Aut}_{\mathrm{Alg}}(A)$ preserves $\mathrm{Jac}_{[\cdot,\cdot]_*}$, both forms are $\rho$-equivariant and horizontal.
\end{proof}

The next results isolate two different obstructions to constructing an admissible connection. The space $Z(A)$ controls the ambiguity in choosing $\eta$, while $\mathcal I(A)$ controls which inner commutator actions are genuine derivations of the full algebra. Keeping these roles separate makes the existence criterion transparent.

\begin{definition}[Centralizer and inner-derivation nucleus]\label{def:Z_I}
Let $(A,*)$ be a finite-dimensional real algebra and let $\delta_a(y):=\tfrac12[a,y]_*$. Define
\[
Z(A):=\{z\in A:[z,y]_*=0\ \forall y\in A\},\qquad
\mathcal I(A):=\Bigl\{a\in A:\ \delta_a\in\mathrm{Der}(A,*)\Bigr\}.
\]
\end{definition}

\begin{lemma}[Comparison of nuclei]\label{lem:nuclei_comparison}
One has $\mathcal I(A)\subset\mathcal N_{\mathrm{Lie}}(A)$, with equality when $A$ is associative or skew-commutative.
\end{lemma}

\begin{proof}
If $\delta_a$ is a derivation of $(A,*)$, it is a derivation of the commutator bracket, so its defect on the Jacobiator vanishes, i.e.\ $\mathrm{Jac}_{[\cdot,\cdot]_*}(a,y,z)=0$ for all $y,z$ and $a\in\mathcal N_{\mathrm{Lie}}(A)$. If $A$ is associative, the inner derivation $\delta_a$ is a derivation of the full product, so $\mathcal I(A)=A=\mathcal N_{\mathrm{Lie}}(A)$. If $A$ is skew-commutative, then $x*y=-y*x$ and $\delta_a(y)=a*y$; the derivation identity $\delta_a(y*w)=\delta_a(y)*w+y*\delta_a(w)$ is exactly the cyclic Jacobi identity, hence equivalent to $a\in\mathcal N_{\mathrm{Lie}}(A)$.
\end{proof}

\begin{theorem}[Exact admissibility criterion]\label{thm:admissibility_criterion}
Let $(A,*)$ be a finite-dimensional real algebra, let $\rho:G\to\mathrm{Aut}_{\mathrm{Alg}}(A)$ be an algebra-automorphism representation and let $d\rho:\mathfrak g\to\mathrm{Der}(A,*)$ be its differential. For a $G$-equivariant linear map $\eta:\mathfrak g\to A$, condition \eqref{eq:Ehresmann_commutator_intertwine} holds if and only if
\[
\eta(\mathfrak g)\subset\mathcal I(A),\qquad d\rho=\delta\circ\eta,\qquad \delta_a(y):=\tfrac12[a,y]_*.
\]
Equivalently, the following triangle commutes:
\[
\xymatrix{
\mathfrak g \ar[r]^-{\eta} \ar[dr]_{d\rho} & \mathcal I(A) \ar[d]^{\delta} \\
& \mathrm{Der}(A,*).
}
\]
In this case $\mathrm{Conn}_{\rho,\eta}(P;A)$ is non-empty over every principal $G$-bundle $P\to M$: for any principal connection $\omega_0$, $D_0=\eta\circ\omega_0$ is a basepoint and $\mathrm{Conn}_{\rho,\eta}(P;A)=D_0+\Omega^1_{\mathrm{heq},\rho}(P;A)\simeq D_0+\Omega^1(M;E_A)$. If the set of $G$-equivariant solutions $\eta$ is non-empty, it is an affine space modeled on $\mathrm{Hom}_G(\mathfrak g,Z(A))$; for disconnected $G$, the equivariance on components of $G$ must be imposed in addition to the Lie-algebra equation $d\rho=\delta\circ\eta$.
\end{theorem}

\begin{proof}
Equation \eqref{eq:Ehresmann_commutator_intertwine} says precisely $d\rho(X)=\delta_{\eta(X)}$ for all $X\in\mathfrak g$, i.e.\ $\eta(\mathfrak g)\subset\mathcal I(A)$ and $d\rho=\delta\circ\eta$. The affine statement follows from Proposition \ref{prop:Cartan_Ehresmann}(2), and $\delta_{\eta-\eta'}=0$ means $\eta-\eta'\in\mathrm{Hom}(\mathfrak g,Z(A))$.
\end{proof}

\begin{theorem}[Central $2$-cocycle obstruction]\label{thm:central_cocycle}
Suppose a linear lift $\eta_0:\mathfrak g\to A$ exists with $d\rho(X)=\delta_{\eta_0(X)}$ for all $X\in\mathfrak g$. Define
\begin{equation}\label{eq:central_cocycle}
c_{\eta_0}(X,Y):=\eta_0([X,Y])-\tfrac12[\eta_0(X),\eta_0(Y)]_*.
\end{equation}
Then $c_{\eta_0}(X,Y)\in Z(A)$ and $c_{\eta_0}$ is a Chevalley--Eilenberg $2$-cocycle with values in the trivial $\mathfrak g$-module $Z(A)$. If $\eta_0'=\eta_0+\varphi$ with $\varphi:\mathfrak g\to Z(A)$, then $c_{\eta_0'}-c_{\eta_0}$ is the corresponding coboundary. Hence, for connected $G$, a $G$-equivariant solution exists if and only if the class $[c_{\eta_0}]\in H^2(\mathfrak g,Z(A))$ vanishes. For disconnected $G$, the vanishing of $[c_{\eta_0}]$ yields a Lie-algebra lift $\eta$; its equivariance under the component group of $G$ must then be checked separately (and may impose additional obstructions). In particular, if $\mathfrak g$ is finite-dimensional semisimple over $\mathbb R$, then $H^2(\mathfrak g,Z(A))=0$ by Whitehead's lemma, so the cocycle obstruction disappears once a linear lift exists. If a solution $\eta$ exists and $\rho$ is faithful, then $\eta$ is injective and
\[
\dim\mathfrak g\le\dim\mathcal I(A)\le\dim\mathcal N_{\mathrm{Lie}}(A).
\]
\end{theorem}

\begin{proof}
Since $d\rho$ is a Lie-algebra homomorphism and $\mathrm{ad}_{[a,b]_*}=[\mathrm{ad}_a,\mathrm{ad}_b]$ on $\mathcal N_{\mathrm{Lie}}(A)$, the element $c_{\eta_0}(X,Y)$ is annihilated by $\mathrm{ad}_{[\cdot,\cdot]_*}$, hence lies in $Z(A)$. The identity $[z,y]_*=0$ for $z\in Z(A)$ means that $Z(A)$ is a trivial $\mathfrak g$-module under $d\rho$. Inserting $\eta_0([X,Y])=\frac12[\eta_0(X),\eta_0(Y)]_*+c_{\eta_0}(X,Y)$ into the cyclic Jacobi identity of $\mathfrak g$, and using the Jacobi identity on $\mathcal N_{\mathrm{Lie}}(A)$, gives the Chevalley--Eilenberg cocycle identity. For $\eta_0'=\eta_0+\varphi$ with central $\varphi$, the cross terms vanish and $c_{\eta_0'}(X,Y)=c_{\eta_0}(X,Y)+\varphi([X,Y])$, which is a CE coboundary. If $G$ is connected and $[c_{\eta_0}]=0$, choose $\varphi$ with $c_{\eta_0+\varphi}=0$; then $\eta=\eta_0+\varphi$ satisfies $\eta([X,Y])=\frac12[\eta(X),\eta(Y)]_*=d\rho(X)\eta(Y)$. The curves $t\mapsto\eta(\mathrm{Ad}_{\exp(tX)}Y)$ and $t\mapsto\rho(\exp(tX))\eta(Y)$ have the same initial value and satisfy the same first-order ODE, hence agree; products of exponentials cover $G^0=G$, proving equivariance. The converse is immediate by differentiating equivariance. Finally, if a solution exists and $\rho$ is faithful, $\eta(X)=0$ implies $d\rho(X)=\delta_{\eta(X)}=0$, hence $X=0$, so $\eta$ is injective into $\mathcal I(A)\subset\mathcal N_{\mathrm{Lie}}(A)$, proving the dimension bound.
\end{proof}

\begin{example}[Obstructions to admissible connections]\label{ex:admissibility_obstructions}
For $A=\mathrm{Im}(\mathbb O)$ with the octonionic Malcev product and $G=G_2$ acting faithfully, $\mathcal N_{\mathrm{Lie}}(A)=\mathcal I(A)=\{0\}$, while $d\rho\neq0$; hence no $G$-equivariant $\eta$ satisfies \eqref{eq:Ehresmann_commutator_intertwine} and no spanning admissible affine connection exists on any principal $G_2$-bundle. For a counterexample to the weaker condition $\eta(\mathfrak g)\subset\mathcal I(A)$ without the global cocycle condition, take $A=\mathrm{span}\{I,x=E_{12},y=E_{23},z=E_{13}\}\subset\mathrm{Mat}_3(\mathbb R)$ and the noncompact abelian group $G=\mathbb R^2$ with $d\rho(t_1,t_2)=\operatorname{ad}_{t_1x+t_2y}$ and $\eta_0(t_1,t_2)=2(t_1x+t_2y)$. Then $d\rho=\delta_{\eta_0}$, but $c_{\eta_0}(e_1,e_2)=-2z\neq0$ defines a nonzero class in $H^2(\mathbb R^2,Z(A))$, so no equivariant adjustment exists. This illustrates the cocycle obstruction when $H^2(\mathfrak g,Z(A))\neq0$; for compact semisimple $G$ it is absent by Whitehead's lemma.
\end{example}

\subsection{Algebra-valued Bianchi}\label{subsec:algebra_valued_bianchi}

\begin{definition}[Algebra-valued Bianchi identity]\label{def:bianchi_identity}
An admissible connection $D$ satisfies the \emph{algebra-valued Bianchi identity} if
\[
d_D^{[\cdot,\cdot]_*}F_D=0\quad\text{in }\Omega^3_{\mathrm{heq},\rho}(P;A),
\]
equivalently $d_{\nabla_D}^{[\cdot,\cdot]_*}j(F_D)=0$.
\end{definition}

The following identity and its Lie-admissibility criterion hold for every admissible connection.

\begin{theorem}[Generalized Bianchi identity and Lie-admissibility]\label{thm:Bianchi_anomaly}
For every admissible connection $D \in \mathrm{Conn}_{\rho,\eta}(P; A)$, the covariant exterior derivative of the curvature $F_D$ satisfies in $\Omega^3_{\mathrm{heq},\rho}(P; A)$:
\begin{equation}\label{eq:Bianchi_Jacobiator}
d_D^{[\cdot,\cdot]_*} F_D = dF_D + \frac{1}{2} D \wedge_{[\cdot,\cdot]_*} F_D = -\frac{1}{8}(D \wedge_{[\cdot,\cdot]_*} D) \wedge_{[\cdot,\cdot]_*} D = -\frac{1}{24}\mathrm{Jac}_{[\cdot,\cdot]_*}(D, D, D).
\end{equation}
Consequently, the classical Bianchi identity $d_{\nabla_D}^{[\cdot,\cdot]_*} j(F_D) = 0$ holds identically for all connections $D \in \mathrm{Conn}_{\rho,\eta}(P; A)$ on manifolds of dimension $n \ge 3$ \emph{if and only if} $(A, *)$ is Lie-admissible ($\mathrm{Jac}_{[\cdot,\cdot]_*} \equiv 0$).
\end{theorem}

\begin{proof}
Since $d^2 D = 0$ and $d(D \wedge_{[\cdot,\cdot]_*} D) = 2\, dD \wedge_{[\cdot,\cdot]_*} D = -2\, D \wedge_{[\cdot,\cdot]_*} dD$, we compute:
\begin{align*}
d_D^{[\cdot,\cdot]_*} F_D &= d\Big(dD + \frac{1}{4} D \wedge_{[\cdot,\cdot]_*} D\Big) + \frac{1}{2} D \wedge_{[\cdot,\cdot]_*} \Big(dD + \frac{1}{4} D \wedge_{[\cdot,\cdot]_*} D\Big) \\
&= -\frac{1}{2} D \wedge_{[\cdot,\cdot]_*} dD + \frac{1}{2} D \wedge_{[\cdot,\cdot]_*} dD + \frac{1}{8} D \wedge_{[\cdot,\cdot]_*} (D \wedge_{[\cdot,\cdot]_*} D) = -\frac{1}{8}\, (D \wedge_{[\cdot,\cdot]_*} D) \wedge_{[\cdot,\cdot]_*} D.
\end{align*}
First, since $D$ has degree $1$ and $[\cdot,\cdot]_*$ is skew-symmetric, evaluation of $D\wedge_{[\cdot,\cdot]_*}(D\wedge_{[\cdot,\cdot]_*}D)$ and of $(D\wedge_{[\cdot,\cdot]_*}D)\wedge_{[\cdot,\cdot]_*}D$ on $v_1,v_2,v_3$ gives respectively
\[
2\sum_{\mathrm{cyc}}[D(v_1),[D(v_2),D(v_3)]_*]_*,
\qquad
2\sum_{\mathrm{cyc}}[[D(v_1),D(v_2)]_*,D(v_3)]_* .
\]
Using only the antisymmetry of $[\cdot,\cdot]_*$ (and no associativity), these two cyclic sums are negatives of each other; hence
\[
D\wedge_{[\cdot,\cdot]_*}(D\wedge_{[\cdot,\cdot]_*}D)
=-(D\wedge_{[\cdot,\cdot]_*}D)\wedge_{[\cdot,\cdot]_*}D.
\]
Since $(D\wedge_{[\cdot,\cdot]_*}D)_p(u,w)=2[D_p(u),D_p(w)]_*$, evaluating the 3-form $((D\wedge_{[\cdot,\cdot]_*}D)\wedge_{[\cdot,\cdot]_*}D)(v_1,v_2,v_3)$ via \eqref{eq:wedge_star_pointwise} gives $2\,\mathrm{Jac}_{[\cdot,\cdot]_*}(D(v_1),D(v_2),D(v_3))=\frac13\mathrm{Jac}_{[\cdot,\cdot]_*}(D,D,D)(v_1,v_2,v_3)$, proving \eqref{eq:Bianchi_Jacobiator}. For the converse, when $n\ge3$, fix $x_0\in M$, a chart centered at $x_0$, a synchronous local section $s_0$, and a basepoint connection $D_0=\eta\circ\omega_0$ with $(s_0^*D_0)_{x_0}=0$. Given arbitrary $y_1,y_2,y_3\in A$, Lemma \ref{lem:local_realization} produces $D\in\mathrm{Conn}_{\rho,\eta}(P;A)$ with $(s_0^*D)_{x_0}=y_1\,dx^1+y_2\,dx^2+y_3\,dx^3$. At $x_0$,
\[
j\bigl(\mathrm{Jac}_{[\cdot,\cdot]_*}(D,D,D)\bigr)_{x_0}
=6\,\mathrm{Jac}_{[\cdot,\cdot]_*}(y_1,y_2,y_3)\,dx^1\wedge dx^2\wedge dx^3.
\]
If $d_{\nabla_D}^{[\cdot,\cdot]_*}j(F_D)=0$ for every $D$, this vanishes; injectivity of $j$ forces $\mathrm{Jac}_{[\cdot,\cdot]_*}(y_1,y_2,y_3)=0$. Since $y_i$ are arbitrary, the Jacobiator vanishes identically. (For $n=2$ a $3$-form is automatically zero, so the hypothesis $n\ge3$ is necessary.)
\end{proof}

\subsection{Reductive connections}\label{subsec:reductive_connections}

We collect here the definitions and conventions for reductive $A$-connections, soldering data, and Cartan--MacDowell--Mansouri products used in the reductive theories and obstructions.

\begin{definition}[Reductive $A$-connections]\label{def:reductive_A_connection}
Suppose $A$ is equipped with a $G$-invariant $R$-module decomposition $A \simeq A_0 \oplus A_1$. A \emph{reductive $A$-connection} on $P$ is a pair $\nabla = e + \omega \in \Omega^1(P; A_0) \oplus \Omega^1(P; A_1)$. Its \emph{full Cartan field strength} is $F_\nabla = d\nabla + \frac{1}{2} \nabla \wedge_* \nabla \in \Omega^2(P; A)$, which expands as
\begin{equation}\label{eq:Cartan_curvature}
F_\nabla = \Omega_\omega + \Theta_{e,\omega} + E_e,
\end{equation}
where $\Omega_\omega := d\omega + \frac{1}{2} \omega \wedge_* \omega$ is the \emph{pure curvature} of $\omega$, $\Theta_{e,\omega} := de + \frac{1}{2}(\omega \wedge_* e + e \wedge_* \omega) = de + \frac{1}{2} \omega \wedge_{[\cdot,\cdot]_*} e$ is the \emph{generalized torsion}, and $E_e := \frac{1}{2} e \wedge_* e$ is the \emph{quadratic soldering form} (all evaluated via the ambient multiplication $*$ of $A$).
\end{definition}

\begin{remark}[Curvature conventions for $\omega$ and $\tilde\omega$]\label{rem:omega_curvature_conventions}
In the reductive formulas below, $\Omega_\omega:=d\omega+\frac12\omega\wedge_*\omega$ denotes the curvature computed with the ambient algebra product $*$ of $A$, whereas, for the principal $H$-connection $\tilde\omega=\frac12\omega$, $\Omega_{\tilde\omega}=d\tilde\omega+\tilde\omega\wedge_{\mathrm{mat}}\tilde\omega$ denotes its classical matrix-valued principal curvature. On $\mathfrak h\subset\mathfrak{so}(k)$ the product is $X\curlywedge Y=\frac12[X,Y]_{\mathrm{mat}}$, so these conventions satisfy $\Omega_\omega=2\Omega_{\tilde\omega}$; this factor is used consistently in Subsections~\ref{subsec:reductive_A_YMT} and~\ref{subsec:berger_survivors}.
\end{remark}

\begin{definition}[$k$-algebras and $k$-groups]\label{def:k_algebra}
Fix an integer $k\ge1$. A \emph{$k$-algebra} is a matrix Lie algebra $\mathfrak h$ endowed with:
\begin{enumerate}
    \item an integer decomposition $k=k_1+\dots+k_r$ with $r\ge1$ and $k_i\ge1$;
    \item an inclusion $\mathfrak h \hookrightarrow \mathfrak{so}(k_1)\oplus\dots\oplus\mathfrak{so}(k_r)$.
\end{enumerate}
It carries the skew-commutative product
\[
X \curlywedge Y := \frac{1}{2}(XY - YX) = \frac{1}{2}[X, Y] \quad (X,Y\in\mathfrak h).
\]
The connected subgroup $H \subset SO(k_1) \times \dots \times SO(k_r)$ integrating $\mathfrak h$ is called the associated \emph{$k$-group} \cite{MartinsBiezunerEHP}.
\end{definition}

\begin{definition}[Soldering projections]\label{def:soldering_projection}
Fix $(\mathfrak h,\curlywedge)$ and $H$ as in Definition \ref{def:k_algebra}. A \emph{soldering projection} for $(\mathfrak h,H)$ is data consisting of:
\begin{enumerate}
    \item the reductive vector space $A = A_0 \oplus A_1 = \mathbb{R}^k \oplus \mathfrak{h}$, where $H$ acts on $A_0 = \mathbb{R}^k$ via the defining vector representation and on $A_1 = \mathfrak{h}$ via $\mathrm{Ad}_H$;
    \item the canonical $H$-equivariant skew-symmetric map $\sigma : \mathbb{R}^k \wedge \mathbb{R}^k \to \mathfrak{h}$ obtained by projecting $\mathfrak{so}(k) \twoheadrightarrow \mathfrak{h}$ orthogonally with respect to the positive-definite inner product
    \[
    \langle X, Y \rangle_{\mathfrak{so}(k)} := -\frac{1}{2}\mathrm{Tr}(XY) = \frac{1}{2}\sum_{a,b=1}^k X_{ab} Y_{ab},
    \]
    after identifying $\mathbb{R}^k \wedge \mathbb{R}^k \simeq \mathfrak{so}(k)$ via $(u \wedge v)_{ab} := u_a v_b - u_b v_a$.
\end{enumerate}
Explicitly, for any $\langle \cdot, \cdot \rangle_{\mathfrak{so}(k)}$-orthonormal basis $\{T_A\}$ of $\mathfrak{h}$,
\begin{equation}\label{eq:sigma_basis_def}
\sigma(u \wedge v) = \sum_A \langle T_A,\, u \wedge v \rangle_{\mathfrak{so}(k)} T_A = \sum_A \Big(\sum_{a,b=1}^k (T_A)_{ab} u_a v_b\Big) T_A.
\end{equation}
For $\mathbb{R}^k$-valued forms $\alpha \in \Omega^p(P; \mathbb{R}^k)$ and $\beta \in \Omega^q(P; \mathbb{R}^k)$, the $\mathfrak{h}$-valued $(p+q)$-form $\sigma(\alpha \wedge \beta) = \sum_A (\sum_{a,b=1}^k (T_A)_{ab}\, \alpha^a \wedge \beta^b) T_A$ is the orthogonal projection of the skew-symmetric matrix $(\alpha \wedge \beta)_{ab} = \alpha_a \wedge \beta_b - \alpha_b \wedge \beta_a = \alpha_a \wedge \beta_b - (-1)^{pq}\beta_a \wedge \alpha_b \in \Omega^{p+q}(P; \mathfrak{so}(k))$.
\end{definition}

\begin{definition}[Cartan--MacDowell--Mansouri product]\label{def:CMM_product}
Fix $(\mathfrak h,\curlywedge)$, $H$, $A = \mathbb{R}^k \oplus \mathfrak h$, and a soldering projection $\sigma$ as in Definitions \ref{def:k_algebra} and \ref{def:soldering_projection}. An \emph{$H$-equivariant reductive Cartan--MacDowell--Mansouri product} on $A$ is data consisting of:
\begin{enumerate}
    \item an $H$-equivariant skew-symmetric bilinear vector product $\times_H : \mathbb{R}^k \wedge \mathbb{R}^k \to \mathbb{R}^k$; throughout this section we \emph{choose} $\times_H=0$ unless $k=7$ and $H=G_2\subset SO(7)$, where $(u \times_{G_2} v)^a = \varphi^a_{bc} u^b v^c$ is the octonionic cross product induced by the associative $G_2$-invariant 3-form $\varphi_0 \in (\Lambda^3(\mathbb{R}^7)^*)^{G_2}$ \cite{BaezOctonions, Salamon};
    \item the multiplication $\curlywedge_\rtimes$ on $A = \mathbb{R}^k \oplus \mathfrak{h}$ defined by
    \begin{equation}\label{eq:MM_product}
    (v_1, X_1) \curlywedge_\rtimes (v_2, X_2) := \Big( \frac{1}{2}(X_1 v_2 - X_2 v_1) + v_1 \times_H v_2,\; X_1 \curlywedge X_2 + \sigma(v_1 \wedge v_2) \Big),
    \end{equation}
    where $(X v)^a := X^a{}_b v^b = \sum_{b=1}^k X_{ab} v^b$ denotes the standard matrix action of $X \in \mathfrak{h} \subset \mathfrak{so}(k)$ on $v \in \mathbb{R}^k$.
\end{enumerate}
\end{definition}

\begin{remark}[Choice of the equivariant skew product]\label{rem:choice_cross_product}
The convention on $\times_H$ is a choice, not a uniqueness assertion: for instance, $SU(3)\subset SO(6)$ also admits nonzero equivariant skew products induced by the real and imaginary parts of the complex volume form $dz^1\wedge dz^2\wedge dz^3$; those products are not used here (indeed, setting $\times_H=0$ is what gives the $\mathbb{Z}_2$-grading in Lemma \ref{lem:CMM_properties}(2) below).
\end{remark}

\begin{lemma}[Basic properties of the Cartan--MacDowell--Mansouri product]\label{lem:CMM_properties}
The product \eqref{eq:MM_product} satisfies:
\begin{enumerate}
    \item[(1)] \emph{$H$-Equivariance:} $H$ acts on $(A, \curlywedge_\rtimes)$ by algebra automorphisms, inducing the associated algebra bundle $E_A = P \times_H (\mathbb{R}^k \oplus \mathfrak{h}) \to M$.
    \item[(2)] \emph{Skew-Commutativity, Parenthesization, and Rank Identities:} Because \eqref{eq:MM_product} is skew-commutative on $A = \mathbb{R}^k \oplus \mathfrak{h}$, $(A, \curlywedge_\rtimes)$ is $(2,1)$-nil ($\Phi \curlywedge_\rtimes \Phi = 0$ for all $\Phi \in \Omega^{\mathrm{even}}(P; A)$) and block-balanced $(1,3)$-nil ($\curlywedge_{\rtimes, \mathrm{blk}}^m \alpha = 0$ for all $\alpha \in \Omega^1(P; A)$ and $m \ge 4$ by Lemma \ref{lem:quartic_block_vanishing}). Furthermore, because any $A_0$-valued soldering 1-form $e = (e, 0) \in \Omega^1(P; \mathbb{R}^k)$ takes values in the $k$-dimensional subspace $A_0 = \mathbb{R}^k$, Lemma \ref{lem:rank_lie_cutoffs}(1) implies that $\curlywedge_{\rtimes, \mathcal{P}}^m e = 0$ identically on $P$ for all $m > k$. Moreover, when $\times_H = 0$, $A = A_0 \oplus A_1$ is $\mathbb{Z}_2$-graded with $A_1$ in even degree and $A_0$ in odd degree (so $A_0 \curlywedge_\rtimes A_0 \subset A_1$, $A_1 \curlywedge_\rtimes A_0 \subset A_0$, $A_1 \curlywedge_\rtimes A_1 \subset A_1$), and $e \curlywedge_\rtimes e = (0, \sigma(e \wedge e)) \in \Omega^2(P; \mathfrak{h})$ lies in $A_1 = \mathfrak{h}$, while $\curlywedge_{\rtimes, \mathrm{bal}}^3 e = (e \curlywedge_\rtimes e) \curlywedge_\rtimes e \in \Omega^3(P; \mathbb{R}^k)$ lies in $A_0 = \mathbb{R}^k$.
    \item[(3)] \emph{Classical Cartan Torsion on $A_0 = \mathbb{R}^k$:} For $\omega \in \Omega^1(P; \mathfrak{h})$ and $e \in \Omega^1(P; \mathbb{R}^k)$, the generalized torsion in \eqref{eq:Cartan_curvature} is $\Theta_{e,\omega} = (de + \frac{1}{2}\omega \wedge e, 0)$ (since by \eqref{eq:wedge_star_pointwise} and \eqref{eq:MM_product}, $(\omega \curlywedge_\rtimes e + e \curlywedge_\rtimes \omega)_p(v_1, v_2) = 2\,\omega_p(v_1)\cdot \frac{1}{2}e_p(v_2) - 2\,\omega_p(v_2)\cdot \frac{1}{2}e_p(v_1) = (\omega \wedge e)_p(v_1, v_2)$), which vanishes if and only if $\tilde{\omega} := \frac{1}{2}\omega$ satisfies the classical Cartan torsion-free equation $de + \tilde{\omega} \wedge e = 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
All three assertions follow by direct substitution in \eqref{eq:MM_product} together with the definitions of $\sigma$ and $\times_H$.

For (1), each term in \eqref{eq:MM_product} is $H$-equivariant: $\mathfrak h$ is $H$-stable under $\mathrm{Ad}_H$, $\mathbb{R}^k$ is $H$-stable under its defining representation, $\sigma$ and $\times_H$ are $H$-equivariant by construction, and the matrix action $X\cdot v$ is $H$-equivariant. Hence $H$ acts on $(A,\curlywedge_\rtimes)$ by algebra automorphisms, and the associated algebra bundle $E_A=P\times_H(\mathbb R^k\oplus\mathfrak h)$ is the standard associated bundle of Subsection~\ref{subsec:reductive_A_YMT}.

For (2), swapping $(v_1,X_1)$ and $(v_2,X_2)$ in \eqref{eq:MM_product} changes the sign of both summands, because $\curlywedge$ and $\sigma$ are skew-symmetric and $\times_H$ is antisymmetric; hence $\curlywedge_\rtimes$ is skew-commutative. The $(2,1)$-nil identity follows from the even-degree Jordan projection \eqref{eq:even_form_jordan_projection}, while the block-balanced cutoff and the rank cutoff for soldering forms follow respectively from Lemma \ref{lem:quartic_block_vanishing} and Lemma \ref{lem:rank_lie_cutoffs}(1). When $\times_H=0$, direct substitution gives
\[
A_0\curlywedge_\rtimes A_0\subset A_1,\qquad
A_1\curlywedge_\rtimes A_0\subset A_0,\qquad
A_0\curlywedge_\rtimes A_1\subset A_0,\qquad
A_1\curlywedge_\rtimes A_1\subset A_1,
\]
which is precisely the stated $\mathbb Z_2$-grading, and similarly
\[
e\curlywedge_\rtimes e=(0,\sigma(e\wedge e)),\qquad
\curlywedge_{\rtimes,\mathrm{bal}}^3e=(e\curlywedge_\rtimes e)\curlywedge_\rtimes e\in\Omega^3(P;\mathbb R^k).
\]
For (3), substituting $\omega\in\Omega^1(P;\mathfrak h)$ and $e\in\Omega^1(P;\mathbb R^k)$ into \eqref{eq:MM_product} and \eqref{eq:wedge_star_pointwise} yields
\[
(\omega\curlywedge_\rtimes e+e\curlywedge_\rtimes \omega)_p(v_1,v_2)
=(\omega\wedge e)_p(v_1,v_2).
\]
Consequently $\Theta_{e,\omega}=de+\frac12\omega\wedge e$ has values in $A_0=\mathbb R^k$ and, with $\tilde\omega=\frac12\omega$, equals $de+\tilde\omega\wedge e$. Its vanishing is therefore equivalent to the classical Cartan torsion-free equation.
\end{proof}

\begin{remark}[Matrix and orientation conventions]\label{rem:matrix_conventions}
In the reductive discussion, subscripts \(A_0,A_1\) denote the reductive summands of \(A=\mathbb R^k\oplus\mathfrak h\), whereas superscripts \(A^m\) denote homogeneous pieces of an \(\mathfrak m\)-grading as in Section~\ref{sec:foundations}. Our standing matrix and orientation conventions are as follows: \(E_{ij}\) \((i<j)\) is the skew-symmetric matrix with entry \(1\) in position \((i,j)\) and \(-1\) in \((j,i)\); curvatures are normalized as in Definition~\ref{def:pure_A_connection}, so for \(\tilde\omega=\omega/2\) one has $\Omega_\omega=2\Omega_{\tilde\omega}$; in the \(U(2)\) and \(U(3)\) computations we use \(J=-(E_{12}+E_{34})\) and \(J=-(E_{12}+E_{34}+E_{56})\), respectively, with positive volume orientation, so reversing \(J\) or the orientation changes the relevant signs; \(U(k)\subset SO(2k)\) is the centralizer of \(J\), and \(SU(k)\subset U(k)\) is its orthogonal complement to the central element \(J\) with respect to \(\langle X,Y\rangle_{\mathfrak{so}(2k)}=-\frac12\operatorname{Tr}(XY)\).
\end{remark}

The Lie nucleus determines which vertical connection values are compatible with the algebra structure. For the five proper irreducible reductions below, the Lie nucleus drops the translational summand, producing a purely soldering Jacobiator anomaly.

\begin{theorem}[Lie nucleus of proper irreducible reductions]\label{thm:CMM_lie_nucleus}
Let $A=\mathbb R^k\oplus\mathfrak h$ carry the product \eqref{eq:MM_product}, with the standing convention $\times_H=0$ except $\times_{G_2}$ for $k=7$, $\mathfrak h=\mathfrak g_2\subset\mathfrak{so}(7)$. If $\mathfrak h$ is one of
\[
\mathfrak u(2),\ \mathfrak{su}(2)\subset\mathfrak{so}(4),\qquad
\mathfrak u(3),\ \mathfrak{su}(3)\subset\mathfrak{so}(6),\qquad
\mathfrak g_2\subset\mathfrak{so}(7),
\]
then
\[
\mathcal N_{\mathrm{Lie}}(A)=\{0\}\oplus\mathfrak h.
\]
In particular, every admissible affine connection $D\in\mathrm{Conn}_{\rho,\eta}(P;A)$ as in Proposition \ref{prop:Cartan_Ehresmann} satisfies
\[
\eta(\mathfrak g)\subset\{0\}\oplus\mathfrak h,
\]
so its vertical part has \emph{no translational component in the soldering summand} $\mathbb R^k$. For the natural action of $G=H$ on $A$ (by $\mathrm{SO}(k)$ on $\mathbb R^k$ and $\mathrm{Ad}_H$ on $\mathfrak h$), the unique $H$-equivariant map satisfying \eqref{eq:Ehresmann_commutator_intertwine} is
\[
\eta(Y)=(0,2Y).
\]
\end{theorem}

\begin{proof}
For $X\in\mathfrak h$, the map
\[
\delta_{(0,X)}(v,Y)=\frac12[(0,X),(v,Y)]_{\curlywedge_\rtimes}
=\Bigl(\frac12Xv,\ \frac12[X,Y]\Bigr)
\]
is a derivation of $A$: on $\mathbb R^k$ it is the infinitesimal orthogonal action, on $\mathfrak h$ it is the adjoint derivation, and on $\sigma(v\wedge w)$ it follows from $H$-equivariance of the orthogonal projection $\sigma$. Thus $(0,X)\in\mathcal N_{\mathrm{Lie}}(A)$ for every $X\in\mathfrak h$. Consequently, if $(v,X)\in\mathcal N_{\mathrm{Lie}}(A)$, subtracting $(0,X)$ gives $(v,0)\in\mathcal N_{\mathrm{Lie}}(A)$.

For $v,w,z\in\mathbb R^k$, put
\[
j_{\mathrm{cyc}}(v,w,z)
=\big((v,0)\curlywedge_\rtimes(w,0)\big)\curlywedge_\rtimes(z,0)+\text{cyclic}
\]
and
\[
B(v;w,z):=\sigma(w\wedge z)v+\sigma(v\wedge w)z-\sigma(v\wedge z)w.
\]
If $\times_H=0$, direct expansion gives $j_{\mathrm{cyc}}(v,w,z)=(\frac12 B(v;w,z),0)$ and $\mathrm{Jac}_{[\cdot,\cdot]_{\curlywedge_\rtimes}}(v,w,z)=(2B(v;w,z),0)$. If $H=G_2$ and $\times_{G_2}$ is included, the $\mathfrak g_2$-component still vanishes by Schur's lemma (the $G_2$-equivariant map $\Lambda^3\mathbb R^7\to\Lambda^2_{14}$ is zero), while a direct expansion with the Fano-plane conventions gives $j_{\mathrm{cyc}}(v,w,z)=(\frac72 B(v;w,z),0)$ and $\mathrm{Jac}_{[\cdot,\cdot]_{\curlywedge_\rtimes}}(v,w,z)=(14\,B(v;w,z),0)$; in either case, vanishing of the Jacobiator implies $B(v;w,z)=0$ for all $w,z$. The groups listed act transitively on the unit sphere of $\mathbb R^k$. Direct evaluation in the standard orthonormal basis with the embeddings specified in Subsection~\ref{subsec:reductive_A_YMT} gives $B(e_1;e_2,e_3)=e_4$ for $U(2)$ and $U(3)$, $B(e_1;e_2,e_3)=\frac32 e_4$ for $SU(2)$, $B(e_1;e_2,e_3)=\frac43 e_4$ for $SU(3)$ (up to the sign conventions stated there), and, with the Fano-plane convention fixed in Subsection~\ref{subsec:reductive_A_YMT}, $B(e_1;e_2,e_4)=-e_7\neq0$ for $G_2$. By equivariance and transitivity, $B(v;\cdot,\cdot)=0$ forces $v=0$. Therefore $\mathcal N_{\mathrm{Lie}}(A)\subset\{0\}\oplus\mathfrak h$, proving equality.

The vertical constraint is then immediate from $\eta(\mathfrak g)\subset\mathcal N_{\mathrm{Lie}}(A)$. For the natural action of $H$, the intertwining condition on $(v,0)$ forces $\frac12 X_{\eta(Y)}v=Yv$ for all $v$, hence $\eta(Y)=(0,2Y)$.
\end{proof}

We first isolate the pure-soldering Jacobiator calculation; the obstruction statement then follows by taking its contrapositive.

\begin{lemma}[Pure-soldering Jacobiator]\label{lem:pure_soldering_jacobiator}
Assume $M^n$ has dimension $n\ge3$. Let $A=\mathbb R^k\oplus\mathfrak h$ be any of the five proper reductions in Theorem \ref{thm:CMM_lie_nucleus}. For any reductive admissible connection $D=e+\omega$ with $e\in\Omega^1_{\mathrm{heq},\rho}(P;\mathbb R^k)$ and $\omega=2\tilde\omega$ for a principal $H$-connection $\tilde\omega\in\mathrm{Conn}(P;\mathfrak h)$ (so $\omega\in\Omega^1(P;\mathfrak h)$ with vertical value $2X$; only $\Omega_\omega$ is horizontal), one has
\[
\mathrm{Jac}_{[\cdot,\cdot]_{\curlywedge_\rtimes}}(D,D,D)
=\mathrm{Jac}_{[\cdot,\cdot]_{\curlywedge_\rtimes}}(e,e,e)\in\Omega^3(P;\mathbb R^k)
\]
and hence
\[
d_D^{[\cdot,\cdot]_{\curlywedge_\rtimes}}F_D
=-\frac{1}{24}\mathrm{Jac}_{[\cdot,\cdot]_{\curlywedge_\rtimes}}(e,e,e)
\in\Omega^3_{\mathrm{heq},\rho}(P;\mathbb R^k).
\]
Moreover, at a point with $e$ taking values $e_1,e_2,e_3$ (for $U(2),SU(2),U(3),SU(3)$) or $e_1,e_2,e_4$ (for $G_2$), the Jacobiator is nonzero, and on every $M^n$ with $n\ge3$ there exist admissible connections with nonzero soldering part for which the Bianchi identity fails.
\end{lemma}

\begin{proof}
Alternating trilinearity of the Jacobiator and the inclusion $\mathfrak h\subset\mathcal N_{\mathrm{Lie}}(A)$ show that every term containing an $\omega$-value vanishes, leaving only $\mathrm{Jac}(e,e,e)$. The explicit triples give nonzero values; Lemma \ref{lem:local_realization} realizes the prescribed $1$-jet values of $e$ on any base manifold of dimension at least $3$, hence produces admissible connections violating the generalized Bianchi identity.
\end{proof}

\subsection{\texorpdfstring{$k$}{k}-proper bundles}\label{subsec:k_proper_bundles}

Motivated by the preceding reductive constructions, we now extend the torsion-free construction to the general setting. The following definitions allow a non-injective comparison map into the pulled-back bundle, an arbitrary compact orthogonal structure group, metrics that need not be irreducible, and manifolds that need not be simply connected; the universal cover and de Rham decomposition then provide the relevant geometric factors.

\begin{definition}[$k$-proper principal bundles]\label{def:k_proper}
Let $N$ be a connected smooth $k$-manifold (not necessarily simply connected), let $k\le n$, let $H\subset SO(k)$ be a closed subgroup, and let $\pi:P\to M$ be a principal $H$-bundle over an $n$-manifold $M$. A \emph{$k$-proper structure} on $P$ is data consisting of:
\begin{enumerate}
    \item an immersion $i : N \hookrightarrow M$;
    \item a reduction $P_N \subset FN$ of the orthonormal frame bundle of $N$ to an $H$-subbundle;
    \item an $H$-equivariant bundle map $\varphi : P_N \to i^* P$ over $N$, not necessarily an isomorphism.
\end{enumerate}
The bundle $P$ is called \emph{$k$-proper} if such data exist; equivalently, the following bundle diagram commutes:
\[
\xymatrix{
P_N \ar[r]^-{\varphi} \ar[d] & i^*P \ar[r] \ar[d] & P \ar[d]^{\pi} \\
N \ar@{=}[r] & N \ar[r]^-{i} & M.
}
\]
\end{definition}

\begin{definition}[Partially torsionless non-symmetric configuration space]\label{def:config_space}
Let $(P\to M,N,i,P_N,\varphi)$ be a $k$-proper $H$-bundle datum as in Definition \ref{def:k_proper}. The \emph{partially torsionless non-symmetric configuration space} $\mathrm{Conn}^{\Theta_N = 0, \mathrm{ns}}_A(P)$ is the set of pairs $(e,\tilde\omega)$ consisting of:
\begin{enumerate}
    \item a horizontal $H$-equivariant soldering 1-form $e \in \Omega^1_{\mathrm{heq}}(P; \mathbb{R}^k)$;
    \item an Ehresmann connection $\tilde{\omega} = \frac{1}{2}\omega \in \mathrm{Conn}(P; \mathfrak{h})$;
\end{enumerate}
such that:
\begin{enumerate}
    \item[(a)] the pullback along $i \circ \varphi : P_N \to P$ satisfies the Cartan torsion-free equation $(i \circ \varphi)^*(de + \tilde{\omega} \wedge e) = 0$ on $P_N$ (and $de + \tilde{\omega} \wedge e = 0$ globally on $P$ whenever $k = n$ and $M = N$, in which case we write $\mathrm{Conn}^{\Theta = 0, \mathrm{ns}}_A(P)$);
    \item[(b)] the pulled-back form $(i \circ \varphi)^* e \in \Omega^1(P_N; \mathbb{R}^k)$ is the canonical orthonormal soldering 1-form on $P_N \subset FN$ inducing a Riemannian metric $g_N$ on $N$ which is complete and not locally symmetric.
\end{enumerate}
\end{definition}

\begin{remark}[Induced Berger factors]\label{rem:induced_berger_geometry}
Let $(e,\tilde\omega)$ be a pair in the partially torsionless non-symmetric configuration space
\[
\mathrm{Conn}^{\Theta_N=0,\mathrm{ns}}_A(P)
\]
of Definition \ref{def:config_space}. Its Levi-Civita connection is $\tilde{\omega}_N := \frac12(i \circ \varphi)^*\omega$ and its curvature is $\Omega_{\tilde{\omega}_N} = \frac12(i \circ \varphi)^*\Omega_\omega$. On the universal cover $\widetilde N$, the de Rham decomposition writes
\[
\widetilde N \simeq \mathbb R^r \times N_1 \times \cdots \times N_s,
\]
where each $(N_j,g_j)$ is complete, simply connected, and irreducible. Since $(N,g_N)$ is not locally symmetric, at least one of the factors $N_j$ is not locally symmetric; any remaining compact factors are irreducible simply connected Riemannian symmetric spaces. Every non-locally-symmetric factor is a Berger manifold in the sense of Berger's classification \cite{Berger, Besse, Olmos}. The restricted holonomy of $(N,g_N)$ is the product of the holonomies of the factors $N_j$ (the Euclidean factor contributes trivial holonomy), and the full holonomy is a finite extension of this restricted holonomy.
\end{remark}

\section{Theories}\label{sec:A_YMT_theories}

The A-YMT action functionals are introduced here, together with their variational equations, their self-dual and polynomial variants, and their reductive Cartan--MacDowell--Mansouri version. The corresponding vanishing and obstruction results, including the explicit $G_2$ computation, are collected in Section~\ref{sec:obstructions}.

\subsection{A-YMT}

We begin by introducing the notion of $A$-YMT theory and then discuss how these theories split into certain classes.

\begin{definition}[A-YMT theory]\label{def:A_YMT}
An \emph{algebra-valued Yang--Mills-type theory} (or just \emph{$A$-YMT}) is given by the following data:
\begin{enumerate}
    \item a smooth $n$-manifold $M$, called the \emph{base manifold};
    \item a principal $G$-bundle $\pi:P\to M$ with structure Lie group $G$ and Lie algebra $\mathfrak g$;
    \item a finite-dimensional real (or complex) algebra $(A,*)$, called the \emph{algebra of symmetries};
    \item a representation $\rho:G\to\mathrm{Aut}_{\mathrm{Alg}}(A)$ by algebra automorphisms, together with the associated algebra bundle $E_A=P\times_\rho A\to M$;
    \item a $G$-equivariant linear map $\eta:\mathfrak g\to A$ satisfying the Ehresmann intertwining condition \eqref{eq:Ehresmann_commutator_intertwine};
    \item an $\mathbb{R}$-bilinear map
    \begin{equation}\label{eq:YMT_pairing}
    \langle \cdot, \cdot \rangle_A : \Omega^2(M; E_A)_{\mathbb{R}} \otimes_{\mathbb{R}} \Omega^2(M; E_A)_{\mathbb{R}} \longrightarrow \mathrm{Dens}(M)_{\mathbb{R}},
    \end{equation}
    where $\mathrm{Dens}(M)$ is the $C^\infty(M)$-module of smooth $1$-densities (identified with $\Omega^n(M;\mathbb R)$ when $M$ is oriented) and subscripts denote restriction of scalars, whose symmetrization we denote by $\langle \Phi, \Psi \rangle_{A, \mathrm{sym}} := \frac{1}{2}(\langle \Phi, \Psi \rangle_A + \langle \Psi, \Phi \rangle_A)$.
\end{enumerate}
\end{definition}

\begin{definition}[Action functional]\label{def:A_YMT_action}
We define the \emph{action functional} of an $A$-YMT theory as follows:
\begin{enumerate}
    \item if the base manifold $M$ is compact, the action functional is $S^A : \mathrm{Conn}_{\rho,\eta}(P; A) \to \mathbb{R}$,
    \begin{equation}\label{eq:A_YMT_action}
    S^A[D] := \int_M \langle j(F_D), j(F_D) \rangle_A;
    \end{equation}
    \item in the general case, one restricts to connections $D \in \mathrm{Conn}_{\rho,\eta}(P; A)$ with compactly supported curvature density and defines $S^A[D]$ by the same integral \eqref{eq:A_YMT_action}.
\end{enumerate}
\end{definition}

\begin{definition}[Internal constitutive operators]\label{def:internal_constitutive}
An \emph{internal constitutive operator} on $E_A$ is an $\mathbb{R}$-linear map
\[
\hat\star : \Omega^2_{\mathrm{heq},\rho}(P; A) \longrightarrow \Omega^{n-2}_{\mathrm{heq},\rho}(P; A).
\]
\end{definition}

We will now split the $A$-YMT theories in terms of properties of their pairing.

\begin{definition}[Properties of the pairing]\label{def:YMT_pairing_properties}
Let $\langle \cdot, \cdot \rangle_A$ be an $A$-YMT pairing as in Definition \ref{def:A_YMT}. We say that $\langle \cdot, \cdot \rangle_A$ is:
\begin{enumerate}
    \item \emph{tensorial} if its symmetrization $\langle \cdot, \cdot \rangle_{A, \mathrm{sym}}$ is \emph{$C^\infty(M)$-bilinear}, i.e.,
    \[
    \langle f\Phi, g\Psi \rangle_{A, \mathrm{sym}} = fg\langle \Phi, \Psi \rangle_{A, \mathrm{sym}}
    \]
    for all $f, g \in C^\infty(M)$, which implies support locality $\mathrm{supp}(\langle \Phi, \Psi \rangle_{A, \mathrm{sym}}) \subset \mathrm{supp}(\Phi) \cap \mathrm{supp}(\Psi)$ and induces a smooth bundle bilinear form on $\Lambda^2 T^*M \otimes E_A$;
    \item \emph{invariant} (more precisely, \emph{pointwise $\mathrm{ad}_{[\cdot,\cdot]_*}$-invariant}) if
    \[
    \langle [\Phi, j(\epsilon)]_*, \Psi \rangle_{A, \mathrm{sym}}
    + \langle \Phi, [\Psi, j(\epsilon)]_* \rangle_{A, \mathrm{sym}} = 0
    \]
    in $\mathrm{Dens}(M)$ for all $\Phi, \Psi \in \Omega^2(M; E_A)$ and $\epsilon \in \Omega^0_{\mathrm{heq},\rho}(P; A)$;
    \item \emph{non-degenerate} if $\int_M \langle \Phi, \Psi \rangle_{A, \mathrm{sym}} = 0$ for all compactly supported $\Phi \in \Omega^2_c(M; E_A)$ implies $\Psi = 0$;
    \item and, when it is tensorial, \emph{fiberwise non-degenerate} if the induced bundle bilinear form on $\Lambda^2 T^*M \otimes E_A$ associated with $\langle\cdot,\cdot\rangle_{A,\mathrm{sym}}$ is non-degenerate at every point of $M$;
    \item \emph{multiplicative} (or \emph{internal-trace}) if $M$ is oriented and there exist a trace operator $\mathrm{tr}_\xi$ on $E_A$ and an internal constitutive operator $\hat\star$ such that
    \[
    \langle \Phi, \Psi \rangle_A
    := \mathrm{tr}_\xi\Big( j\big( j^{-1}\Phi \wedge_* \hat\star\, j^{-1}\Psi \big) \Big)
    \qquad (\Phi, \Psi \in \Omega^2(M; E_A)).
    \]
\end{enumerate}
\end{definition}

\begin{definition}[Classes of $A$-YMT theories]\label{def:A_YMT_classes}
We say that an $A$-YMT theory is:
\begin{enumerate}
    \item \emph{general} if its pairing $\langle \cdot, \cdot \rangle_A$ is an arbitrary $\mathbb{R}$-bilinear map \eqref{eq:YMT_pairing};
    \item \emph{tensorial} if its pairing $\langle \cdot, \cdot \rangle_A$ is tensorial;
    \item \emph{invariant} if its pairing $\langle \cdot, \cdot \rangle_A$ is invariant;
    \item \emph{non-degenerate} if its pairing $\langle \cdot, \cdot \rangle_A$ is non-degenerate;
    \item \emph{fiberwise non-degenerate} if its pairing is tensorial and fiberwise non-degenerate;
    \item \emph{multiplicative} (or \emph{internal-trace}) if its pairing $\langle \cdot, \cdot \rangle_A$ is multiplicative, which means that its functional has the following format:
    \begin{equation}\label{eq:multiplicative_YMT}
    S^A_{\hat{\star}}[D] := \int_M \mathrm{tr}_\xi\Big( j\big(F_D \wedge_* \hat{\star} F_D\big) \Big).
    \end{equation}
\end{enumerate}
\end{definition}

For the full-parenthesization polynomial case below, the expression is understood as the family of scalar functionals indexed by planar trees rather than as a single tree product.

For a fiberwise bilinear form $\kappa:E_A\times_ME_A\to M\times\mathbb R$ and $E_A$-valued forms $\Phi=\sum_I\Phi_I\otimes dx^I$, $\Psi=\sum_J\Psi_J\otimes dx^J$ in a local trivialization, set
\[
\kappa(\Phi\wedge\Psi):=\sum_{I,J}\kappa(\Phi_I,\Psi_J)\,dx^I\wedge dx^J\in\Omega^{p+q}(M;\mathbb R).
\]
For example, a tensorial pairing is obtained from a fiberwise symmetric bilinear form $\kappa : E_A \times_M E_A \to M \times \mathbb{R}$ and a smooth $C^\infty(M)$-linear bundle morphism $\star_M : \Omega^2(M; E_A) \to \Omega^{n-2}(M; E_A)$ on an oriented $n$-manifold $M$ by
\begin{equation}\label{eq:kappa_star_pairing}
\langle \Phi, \Psi \rangle_{\kappa, \star_M} := \kappa(\Phi \wedge \star_M \Psi) \in \Omega^n(M; \mathbb{R}).
\end{equation}
\begin{definition}[Associated bilinear forms]\label{def:associated_kappa}
We say that $\kappa$ is \emph{associated} (or \emph{constant in associated frames}) if it is induced by a fixed $\rho$-invariant bilinear form $\kappa_0$ on $A$, i.e.\ $\kappa([p,x],[p,y])=\kappa_0(x,y)$ for all $p\in P$ and $x,y\in A$.
\end{definition}

Classical invariant forms such as the Killing form give associated pairings. As we will see in Subsection~\ref{subsec:variational_principles}, for a general fiberwise $\kappa$ that is not associated, the integration-by-parts identity used in the Euler--Lagrange derivation below acquires an extra derivative term; the general first-variation formula \eqref{eq:action_first_variation} remains valid, and the corrected Euler--Lagrange equation in that case is discussed in Remark \ref{rem:nonconstant_pairing}.

\begin{example}[Classical Yang--Mills actions]\label{ex:classical_yang_mills}
In classical gauge theory with $A = \mathfrak{g}$ and $\kappa \in \mathrm{inv}^2(\mathfrak{g}) = S^2(\mathfrak{g}^*)^{\mathrm{Ad}}$ (such as the Killing form $B_{\mathfrak{g}}$), both the classical Yang-Mills action $\int_M \kappa(j(F_D) \wedge *_g j(F_D))$ and the classical 4D second Chern / Pontryagin action $\int_M \kappa(j(F_D) \wedge j(F_D))$ belong to the class of \textbf{tensorial $A$-YMT theories} \eqref{eq:kappa_star_pairing}. Notice that $\kappa(j(F_D) \wedge j(F_D))$ uses the \emph{external} symmetric bilinear form $\kappa : \mathfrak{g} \times \mathfrak{g} \to \mathbb{R}$. In an external associative matrix envelope $\mathrm{Mat}_{k\times k}(\mathbb{R})$, for a degree-$2$ matrix-valued form $\Omega=\frac12\sum_{i,j}\Omega_{ij}\otimes dx^i\wedge dx^j$, the block $\sum_{a<b}(A_aA_b+A_bA_a)\,\omega^a\wedge\omega^b$ is symmetric matrix-valued even when each $A_a$ is skew-symmetric; taking the matrix trace afterwards defines the symmetric pairing.
\end{example}

\begin{definition}[Triviality of A-YMT theories]\label{def:triviality}
An A-YMT theory is called:
\begin{enumerate}
    \item \emph{trivial off-shell} if its action functional vanishes identically (that is, on every admissible connection);
    \item \emph{trivial on-shell} if it is not trivial off-shell and its equation of motion vanishes identically (that is, its Euler--Lagrange equation is satisfied by every admissible connection).
\end{enumerate}
\end{definition}

\begin{definition}[Bianchi-compatible A-YMT theories]\label{def:bianchi_consistent_soldered}
We say that an A-YMT theory is \emph{Bianchi-compatible} if every admissible connection satisfies the Bianchi identity of Definition \ref{def:bianchi_identity}. For fixed $M$ and $A$, the class of Bianchi-compatible A-YMT theories is denoted $\mathcal X_A(M)$.
\end{definition}

\begin{example}[Classical Yang--Mills theory is Bianchi-compatible]\label{ex:classical_YM_bianchi}
If $A=\mathfrak g$ is a Lie algebra with its bracket as product, then $\mathrm{Jac}_{[\cdot,\cdot]_*}\equiv0$, so Theorem \ref{thm:Bianchi_anomaly} shows that every admissible connection satisfies the Bianchi identity of Definition \ref{def:bianchi_identity}. Hence classical Yang--Mills theory (Example \ref{ex:classical_yang_mills}) is Bianchi-compatible. More generally, every A-YMT theory whose coefficient algebra is Lie-admissible is Bianchi-compatible.
\end{example}

\subsection{Self-Dual}

We now restrict admissible connections to the four-dimensional self-dual or anti-self-dual locus associated with a duality operator on \(E_A\)-valued \(2\)-forms.

\begin{definition}[Self-dual A-YMT theories]\label{def:self_dual_A_YMT}
A \emph{self-dual A-YMT theory} is an A-YMT theory over a closed oriented four-manifold $M$, equipped with a linear duality operator
\[
\hat\star:\Omega^2(M;E_A)\longrightarrow\Omega^2(M;E_A)
\]
and with admissible connections restricted to the $\hat\star$-self-dual or $\hat\star$-anti-self-dual locus: an admissible connection $D$ is called \emph{$\hat\star$-self-dual} (respectively, \emph{$\hat\star$-anti-self-dual}) if
\[
\hat\star\,j(F_D)=j(F_D) \quad \text{(respectively, }\hat\star\,j(F_D)=-j(F_D)\text{)}.
\]
The two choices form the self-dual and anti-self-dual sectors of the theory; either sector is called a self-dual A-YMT theory.
\end{definition}

\begin{example}[Self-dual A-YMT theories]\label{ex:self_dual_A_YMT_example}
Every A-YMT theory over a closed oriented four-manifold equipped with a linear operator $\hat\star$ on its $E_A$-valued $2$-forms determines a self-dual and an anti-self-dual A-YMT theory by restricting admissible connections to $\hat\star j(F_D)=\pm j(F_D)$. In the classical tensorial matrix case with $A=\mathfrak{su}(k)$ and the external invariant pairing, when $\hat\star$ is induced by the Hodge star on $2$-forms, the $\hat\star$-self-dual and $\hat\star$-anti-self-dual admissible connections are the usual self-dual and anti-self-dual connections of four-dimensional Yang--Mills theory.
\end{example}

\subsection{Polynomial}

We next consider higher-degree internal-trace theories, in which the curvature factors are multiplied inside \(A\) before a trace operator is applied. For nonassociative \(A\), a parenthesization scheme is part of the defining data.

\begin{definition}[Polynomial A-YMT theories]\label{def:polynomial_A_YMT}
Let $M$ be a closed oriented manifold of dimension $2r$, $r\ge2$. A \emph{polynomial A-YMT theory} is an A-YMT theory (not assumed reductive) with a fixed parenthesization scheme $\mathcal{P}\in\{\mathrm{full},\mathrm{bal},\mathrm{blk}\}$, together with the following internal-trace polynomial action in place of the quadratic pairing action. For $\mathcal{P}\in\{\mathrm{bal},\mathrm{blk}\}$ the action functional is
\begin{equation}\label{eq:Chern_Weil_YMT}
S^A_{\mathrm{poly}, r, \mathcal{P}}[D] := \int_M \mathrm{tr}_\xi\Big( j\big(\wedge_{*, \mathcal{P}}^r F_D\big) \Big).
\end{equation}
For $\mathcal{P}=\mathrm{full}$, the theory is the family of scalar functionals indexed by planar trees,
\[
S^A_{\mathrm{poly},r,\mathrm{full},T}[D]
:=\int_M\mathrm{tr}_\xi\Big(j\big(p_T(F_D,\dots,F_D)\big)\Big),
\qquad T\in\mathcal T_{\mathrm{full}}(r).
\]
\end{definition}

The curvature factors in \eqref{eq:Chern_Weil_YMT} are multiplied \emph{internally within the algebra $A$ itself} using $\wedge_*$, and only afterwards is a trace operator applied. These higher-degree expressions are consequently \emph{internal-trace functionals}; they could acquire the interpretation of Chern--Weil characteristic classes only if additional closedness/cyclicity hypotheses were imposed.

\begin{example}[Polynomial A-YMT theories]\label{ex:polynomial_A_YMT_example}
Every multiplicative $A$-YMT theory on a closed oriented $2r$-manifold, together with a choice of parenthesization scheme $\mathcal P$, gives a polynomial $A$-YMT theory. For $A=\mathrm{Mat}_k(\mathbb C)$ with its associative matrix product and a real or imaginary part of the matrix trace as trace operator, all parenthesizations agree and
\[
S^A_{\mathrm{poly},r,\mathcal P}[D]=\int_M\operatorname{tr}\bigl(F_D^{\wedge r}\bigr),
\]
which gives the classical internal-trace curvature functional and, under the closedness and cyclicity hypotheses, Chern--Weil characteristic numbers.
\end{example}

\subsection{Reductive}\label{subsec:reductive_A_YMT}

Here we introduce the so-called \emph{reductive A-YMT} theories, whose algebra of symmetries carries a decomposition $A\simeq A_0\oplus A_1$. As we will see, classical Cartan--Yang--Mills theory is recovered by taking a soldering module $A_0=\mathbb R^k$, a $k$-algebra $A_1=\mathfrak h$, a soldering form $e$, a connection $\omega$, and the Cartan--MacDowell--Mansouri product of Subsection~\ref{subsec:reductive_connections}. We also define the associated proper-bundle and configuration-space notions, and then study the Lie-nucleus, Jacobiator, and holonomy obstructions in Section~\ref{sec:obstructions}.

\begin{definition}[Reductive A-YMT theories]\label{def:reductive_A_YMT}
A \emph{reductive A-YMT theory} is an A-YMT theory endowed with:
\begin{enumerate}
    \item a $G$-invariant module decomposition $A\simeq A_0\oplus A_1$;
    \item the condition that admissible connections are reductive A-connections
    \[
    \nabla=e+\omega\in\Omega^1(P;A_0)\oplus\Omega^1(P;A_1)
    \]
    as in Definition \ref{def:reductive_A_connection}.
\end{enumerate}
\end{definition}

\begin{definition}[$k$-proper A-YMT theories]\label{def:k_proper_A_YMT}
Let \(H\subset SO(k)\) be a closed subgroup with Lie algebra \(\mathfrak h\), let \(A=\mathbb R^k\oplus\mathfrak h\) carry the reductive Cartan--MacDowell--Mansouri product of Subsection~\ref{subsec:reductive_connections}, and let \(P\to M\) be a \(k\)-proper \(H\)-bundle in the sense of Definition \ref{def:k_proper}. A \emph{\(k\)-proper A-YMT theory} over \(A\) on \(P\to M\) is the reductive A-YMT theory whose admissible connection space is the partially torsionless non-symmetric configuration space \(\mathrm{Conn}^{\Theta_N=0,\mathrm{ns}}_A(P)\), with action functional obtained by restriction to this space. Such a theory is \emph{nontrivial} if it is not trivial off-shell in the sense of Definition \ref{def:triviality}.
\end{definition}

\begin{example}[Cartan--Yang--Mills theory]\label{ex:Cartan_Yang_Mills}
Classical Cartan--Yang--Mills theory is a particular case of reductive A-YMT. Take a $k$-algebra $(\mathfrak h,\curlywedge)$ with its associated $k$-group $H$, a principal $H$-bundle with soldering 1-form $e\in\Omega^1(P;\mathbb{R}^k)$ and Ehresmann connection $\tilde\omega=\frac12\omega\in\mathrm{Conn}(P;\mathfrak h)$, and use the reductive algebra $A=\mathbb{R}^k\oplus\mathfrak h$ with the Cartan--MacDowell--Mansouri product \eqref{eq:MM_product}. Then the Cartan curvature decomposition \eqref{eq:Cartan_curvature} reads
\[
F_\nabla=\Omega_\omega+\Theta_{e,\omega}+E_e,
\qquad
\Theta_{e,\omega}=(de+\tilde\omega\wedge e,0),
\]
so generalized torsion vanishes precisely when the classical Cartan torsion-free equation $de+\tilde\omega\wedge e=0$ holds. For $\mathfrak h=\mathfrak{so}(k)$ and $\times_H=0$, the same product gives the standard Cartan/MacDowell--Mansouri Lie algebra setting \eqref{eq:MM_product}.
\end{example}

\subsection{Variational principles}\label{subsec:variational_principles}

Here we derive the first-variation formulas for the general, polynomial, and reductive A-YMT actions and record the local realization lemma used to pass from identities among all admissible connections to algebraic identities on the coefficient algebra.

\begin{lemma}[Local Cauchy-jet realization for admissible connections]\label{lem:local_realization}
Let $M$ be smooth, $x_0\in M$, and let $s_0:U\to P$ be a local section over a coordinate chart $U$ centered at $x_0$. Let $D_0\in\mathrm{Conn}_{\rho,\eta}(P;A)$ satisfy $(s_0^*D_0)_{x_0}=0$. (This is satisfied in the applications below by $D_0=\eta\circ\omega_0$ with a principal connection $\omega_0$ whose local form vanishes at $x_0$; for a general affine $D_0$ the condition is simply assumed.) Then for every $a_0\in T_{x_0}^*M\otimes A$ and every $\Phi_0\in\Lambda^2T_{x_0}^*M\otimes A$, there exists $D\in\mathrm{Conn}_{\rho,\eta}(P;A)$ such that
\[
(s_0^*D)_{x_0}=a_0,\qquad (s_0^*F_D)_{x_0}=\Phi_0.
\]
\end{lemma}

\begin{proof}
Choose coordinates $x^1,\dots,x^n$ centered at $x_0$ and write $a_0=\sum_i a_i\,dx^i$ and $\Phi_0=\frac12\sum_{\mu,\nu}\Phi_{\mu\nu}\,dx^\mu\wedge dx^\nu$ with $\Phi_{\mu\nu}=-\Phi_{\nu\mu}\in A$. Let $\Phi' \in \Lambda^2T_{x_0}^*M\otimes A$ be the unique element such that
\[
\Phi'=\Phi_0-(s_0^*dD_0)_{x_0}-\tfrac12(a_0\wedge_*a_0),
\]
where $(a_0\wedge_*a_0)(\partial_\mu,\partial_\nu)=a_\mu*a_\nu-a_\nu*a_\mu$; write $\Phi'=\frac12\sum_{\mu,\nu}\Phi'_{\mu\nu}\,dx^\mu\wedge dx^\nu$. Choose a bump function $\chi\in C_c^\infty(U)$ with $\chi\equiv1$ near $x_0$. Define a local $A$-valued $1$-form
\[
\alpha:=\chi\Bigl(\sum_i a_i\,dx^i+\frac12\sum_{\mu,\nu}x^\mu\Phi'_{\mu\nu}\,dx^\nu\Bigr).
\]
Since $x^\mu(x_0)=0$ for all $\mu$ and $d\chi(x_0)=0$, one has $\alpha(x_0)=a_0$ and $d\alpha(x_0)=\Phi'$. Using the local trivialization of $E_A$ over $U$ induced by the section $s_0$, extend $\alpha$ by zero outside $U$ and let $\mathcal A:=j^{-1}(\alpha)\in\Omega^1_{\mathrm{heq},\rho}(P;A)$ (using a partition of unity if necessary; the local expression near $x_0$ is unchanged). Set $D:=D_0+\mathcal A$. Then $i_{\underline X}\mathcal A=0$ for all $X\in\mathfrak g$, so $D\in\mathrm{Conn}_{\rho,\eta}(P;A)$. Since $s_0^*D_0(x_0)=0$ and $s_0^*D(x_0)=a_0$,
\[
(s_0^*F_D)_{x_0}
=(s_0^*dD_0)_{x_0}+d\alpha(x_0)+\tfrac12(a_0\wedge_*a_0)=\Phi_0.
\]
\end{proof}

The first variation of the general action is computed first, followed by the corresponding first variations for self-dual, polynomial, and reductive A-YMT theories; the obstruction results concerning the Bianchi identity and gauge covariance are collected in Section~\ref{sec:obstructions}. Throughout, $P\to M$ is a principal $G$-bundle over a closed smooth $n$-manifold $M$, $\rho : G \to \mathrm{Aut}_{\mathrm{Alg}}(A)$ and $\eta : \mathfrak{g} \to \mathcal{N}_{\mathrm{Lie}}(A)$ satisfy \eqref{eq:Ehresmann_commutator_intertwine}, and $D \in \mathrm{Conn}_{\rho,\eta}(P; A)$ has curvature $F_D = dD + \frac{1}{2} D \wedge_* D = dD + \frac{1}{4} D \wedge_{[\cdot,\cdot]_*} D \in \Omega^2_{\mathrm{heq},\rho}(P; A)$; in converses we work at a point $x_0\in M$ using a basepoint connection $D_0=\eta\circ\omega_0$ with $(s_0^*D_0)_{x_0}=0$ as in Lemma \ref{lem:local_realization}.

\begin{proposition}[First variation and $A$-Yang--Mills equations]\label{prop:first_variation_EL}
For any tangent variation $\dot{D} \in \Omega^1_{\mathrm{heq},\rho}(P; A) \simeq \Omega^1(M; E_A)$, the directional derivative of the curvature is given for \emph{every} algebra $(A, *)$ (without assuming associativity or the Jacobi identity) by
\begin{equation}\label{eq:curvature_variation}
\delta_{\dot{D}} F_D := \left.\frac{d}{dt}\right|_{t=0} F_{D + t\dot{D}} = d\dot{D} + \frac{1}{2}\big(D \wedge_* \dot{D} + \dot{D} \wedge_* D\big) = d_D^{[\cdot,\cdot]_*} \dot{D} \in \Omega^2_{\mathrm{heq},\rho}(P; A),
\end{equation}
and the first variation of the general $A$-YMT action $S^A[D]$ is
\begin{equation}\label{eq:action_first_variation}
\delta_{\dot{D}} S^A[D] = 2 \int_M \big\langle j(F_D),\, d_{\nabla_D}^{[\cdot,\cdot]_*} j(\dot{D}) \big\rangle_{A, \mathrm{sym}}.
\end{equation}
In particular, consider a tensorial, invariant, and non-degenerate $A$-YMT theory of the form \eqref{eq:kappa_star_pairing} on a closed oriented $n$-manifold $M$, where $\kappa$ is induced by a fixed $\rho$-invariant bilinear form on $A$ (equivalently, $\kappa$ has constant coefficients in every associated local frame), is fiberwise non-degenerate, and satisfies the full ad-invariance identity
\[
\kappa([x,y]_*,z)+\kappa(y,[x,z]_*)=0\qquad(x,y,z\in A),
\]
while $\star_M : \Omega^2(M; E_A) \to \Omega^{n-2}(M; E_A)$ satisfies $\kappa(\Phi \wedge \star_M \Psi) = \kappa(\Psi \wedge \star_M \Phi)$. Then $D$ is a critical point of $S^A[D]$ if and only if it satisfies the \emph{$A$-Yang-Mills Euler-Lagrange equation}:
\begin{equation}\label{eq:A_YM_EL}
d_{\nabla_D}^{[\cdot,\cdot]_*} \big(\star_M j(F_D)\big) = j\Big( d_D^{[\cdot,\cdot]_*}\big( j^{-1}(\star_M j(F_D)) \big) \Big) = 0 \quad \text{in } \Omega^{n-1}(M; E_A).
\end{equation}
\end{proposition}

\begin{proof}
By Lemma \ref{lem:descent_admissible}, $F_D$, $d_D^{[\cdot,\cdot]_*}\dot{D}$, $\mathrm{Jac}_{[\cdot,\cdot]_*}(D,D,D)$, $\delta_\epsilon D$, and $\mathrm{Jac}_{[\cdot,\cdot]_*}(D,D,\epsilon)$ all lie in $\Omega^\bullet_{\mathrm{heq},\rho}(P; A)$ and descend via $j$ to $\Omega^\bullet(M; E_A)$.

Expanding $F_{D + t\dot{D}}$ to first order in $t$ and using $D \wedge_* \dot{D} + \dot{D} \wedge_* D = D \wedge_{[\cdot,\cdot]_*} \dot{D}$ gives \eqref{eq:curvature_variation} and \eqref{eq:action_first_variation}. For the tensorial pairing $\langle \Phi, \Psi \rangle_A = \kappa(\Phi \wedge \star_M \Psi)$, let $\Xi := j^{-1}(\star_M j(F_D)) \in \Omega^{n-2}_{\mathrm{heq},\rho}(P; A)$. Because $\kappa$ is induced by a fixed bilinear form on $A$ (so its coefficients are constant in associated frames and it has zero horizontal derivative), the graded Leibniz rule for the 1-form $\dot{D}$ on $P$ gives $d(\kappa(\dot{D} \wedge \Xi)) = \kappa(d\dot{D} \wedge \Xi) - \kappa(\dot{D} \wedge d\Xi)$. On decomposable elements $D = x \otimes \alpha$, $\dot{D} = y \otimes \beta$ ($\alpha, \beta \in \Omega^1(P)$) and $\Xi = z \otimes \gamma$ ($\gamma \in \Omega^{n-2}(P)$), the Koszul sign $\beta \wedge \alpha \wedge \gamma = -\alpha \wedge \beta \wedge \gamma$ combines with $\mathrm{ad}_{[\cdot,\cdot]_*}$-invariance $\kappa([x,y]_*, z) = -\kappa(y, [x,z]_*)$ to give
\[
\kappa\big((D \wedge_{[\cdot,\cdot]_*} \dot{D}) \wedge \Xi\big) = \kappa([x,y]_*, z)\, \alpha \wedge \beta \wedge \gamma = +\kappa(y, [x,z]_*)\, \beta \wedge \alpha \wedge \gamma = +\kappa\big(\dot{D} \wedge (D \wedge_{[\cdot,\cdot]_*} \Xi)\big).
\]
Applying Stokes' theorem on the closed manifold $M$ yields $\delta_{\dot{D}} S^A[D] = 2 \int_M \kappa(j(\dot{D}) \wedge d_{\nabla_D}^{[\cdot,\cdot]_*} (\star_M j(F_D)))$, which vanishes for all $\dot{D} \in \Omega^1_{\mathrm{heq},\rho}(P; A)$ if and only if \eqref{eq:A_YM_EL} holds.
\end{proof}

\begin{remark}[Euler--Lagrange equation for a nonconstant fiberwise pairing]\label{rem:nonconstant_pairing}
The restriction in Proposition \ref{prop:first_variation_EL} to pairings whose kernel $\kappa$ is induced by a fixed $\rho$-invariant bilinear form on $A$ is necessary for the clean equation \eqref{eq:A_YM_EL}. If $\kappa$ is an arbitrary fiberwise bilinear form depending on the base point, then the exterior derivative of $\kappa$ contributes an additional term to the variational derivative. For example, in the scalar case $A=\mathbb R$ with zero product, $M$ a closed oriented surface, and $\kappa_x(u,v)=e^{f(x)}uv$, the action $S[D]=\int_M e^f\,dD\wedge\star_g dD$ has Euler--Lagrange equation $d( e^f\star_g dD)=0$, not $d(\star_g dD)=0$. The general first-variation formula \eqref{eq:action_first_variation} is unaffected because it does not require integration by parts. All classical invariant pairings (Killing forms, matrix traces on constant representations, and their associated bundle versions) are associated in the above sense, so the applications in this paper are covered by the stated hypothesis.
\end{remark}

\begin{proposition}[First variation for self-dual A-YMT theories]\label{prop:self_dual_variation}
Let $(P,M,A,\rho,\eta,\mathrm{tr}_\xi,\hat\star)$ define a multiplicative self-dual A-YMT theory as in Definitions \ref{def:self_dual_A_YMT} and \ref{def:A_YMT_classes}, with $\hat\star$ induced via $j$ from the internal constitutive operator, and set
\[
S^A_{\hat\star}[D]:=\int_M\mathrm{tr}_\xi\Big(j\big(F_D\wedge_*\hat\star F_D\big)\Big).
\]
For any tangent variation $\dot{D}\in\Omega^1_{\mathrm{heq},\rho}(P;A)$ satisfying the linearized sector constraint
\[
\hat\star\,j(d_D^{[\cdot,\cdot]_*}\dot D)=\pm\,j(d_D^{[\cdot,\cdot]_*}\dot D)
\]
(according to the chosen self-dual or anti-self-dual sector), and with $\delta_{\dot{D}}F_D=d_D^{[\cdot,\cdot]_*}\dot{D}$ as in \eqref{eq:curvature_variation}, the first variation is
\[
\delta_{\dot{D}} S^A_{\hat\star}[D]
=\int_M \mathrm{tr}_\xi\Big(j\big(\delta_{\dot{D}}F_D\wedge_*\hat\star F_D+F_D\wedge_*\hat\star\,\delta_{\dot{D}}F_D\big)\Big).
\]
Consequently, $D$ is a critical point on the self-dual locus if and only if the right-hand side vanishes for every such constrained tangent variation. On a $\hat\star$-self-dual or $\hat\star$-anti-self-dual background one may substitute $\hat\star F_D=\pm F_D$ in this formula.
\end{proposition}

\begin{proof}
Differentiate $S^A_{\hat\star}[D+t\dot{D}]=\int_M\mathrm{tr}_\xi(j(F_{D+t\dot{D}}\wedge_*\hat\star F_{D+t\dot{D}}))$ at $t=0$ along constrained tangent directions. The product rule and \eqref{eq:curvature_variation} give the displayed formula.
\end{proof}

\begin{proposition}[First variation for polynomial A-YMT theories]\label{prop:polynomial_variation}
Let $(P,M,A,\rho,\eta,\mathrm{tr}_\xi,\mathcal P)$ define a polynomial A-YMT theory as in Definition \ref{def:polynomial_A_YMT}. For a planar binary tree $T\in\mathcal T_{\mathcal P}(r)$ and a tangent variation $\dot{D}\in\Omega^1_{\mathrm{heq},\rho}(P;A)$, set
\[
\delta_{\dot{D},T}F_D^{\wedge_T r}
:=\sum_{a=1}^r p_T(F_D,\dots,\underbrace{\delta_{\dot{D}}F_D}_{a\text{-th slot}},\dots,F_D),
\]
where $\delta_{\dot{D}}F_D=d_D^{[\cdot,\cdot]_*}\dot{D}$. Then:
\begin{enumerate}
    \item for $\mathcal P\in\{\mathrm{bal},\mathrm{blk}\}$, with defining tree $T_r^{\mathcal P}$,
    \[
    \delta_{\dot{D}} S^A_{\mathrm{poly},r,\mathcal P}[D]
    =\int_M\mathrm{tr}_\xi\Big(j\big(\delta_{\dot{D},T_r^{\mathcal P}}F_D^{\wedge_{T_r^{\mathcal P}}r}\big)\Big);
    \]
    \item for full parenthesization, $D$ is a critical point if and only if the corresponding integral vanishes for every $T\in\mathcal T_{\mathrm{full}}(r)$.
\end{enumerate}
Thus the Euler--Lagrange equations of a polynomial A-YMT theory are the vanishing of these first variations for all tangent variations $\dot{D}$.
\end{proposition}

\begin{proof}
The tree product $p_T(\alpha_1,\dots,\alpha_r)$ is multilinear in its $r$ arguments. Differentiating $p_T(F_{D+t\dot{D}},\dots,F_{D+t\dot{D}})$ at $t=0$ therefore yields the sum over the $r$ leaf insertions $\delta_{\dot{D}}F_D$. Integrating against $\mathrm{tr}_\xi\circ j$ gives the asserted first-variation formulas.
\end{proof}

\begin{proposition}[First variation for reductive A-YMT theories]\label{prop:reductive_variation}
Let $(P,M,A=A_0\oplus A_1,\rho,\eta)$ define a reductive A-YMT theory as in Subsection~\ref{subsec:reductive_A_YMT}, with reductive connection $\nabla=e+\omega$ and Cartan curvature $F_\nabla=\Omega_\omega+\Theta_{e,\omega}+E_e$. Its action functional is
\[
S^A[e,\omega]:=\int_M \langle j(F_\nabla),j(F_\nabla)\rangle_A.
\]
For any tangent variation $(\dot e,\dot\omega)\in\Omega^1_{\mathrm{heq},\rho}(P;A_0)\oplus\Omega^1_{\mathrm{heq},\rho}(P;A_1)$, put $\dot\nabla=\dot e+\dot\omega$ and
\[
d_\nabla^{[\cdot,\cdot]_*}\dot\nabla
=d\dot\nabla+\frac12[\nabla,\dot\nabla]_*.
\]
Then the first variation of the reductive A-YMT action is
\[
\delta_{(\dot e,\dot\omega)} S^A[e,\omega]
=2\int_M \big\langle j(F_\nabla),\,d_\nabla^{[\cdot,\cdot]_*}j(\dot e+\dot\omega)\big\rangle_{A,\mathrm{sym}},
\qquad
\delta_{(\dot e,\dot\omega)}F_\nabla=d_\nabla^{[\cdot,\cdot]_*}(\dot e+\dot\omega).
\]
In components,
\[
\delta_{(\dot e,\dot\omega)}F_\nabla
=\delta_{\dot\omega}\Omega_\omega+\delta_{(\dot e,\dot\omega)}\Theta_{e,\omega}+\delta_{\dot e}E_e,
\]
where
\[
\begin{aligned}
\delta_{\dot\omega}\Omega_\omega
&=d\dot\omega+\frac12(\omega\wedge_*\dot\omega+\dot\omega\wedge_*\omega),\\
\delta_{(\dot e,\dot\omega)}\Theta_{e,\omega}
&=d\dot e+\frac12(\dot\omega\wedge_*e+\omega\wedge_*\dot e+\dot e\wedge_*\omega+e\wedge_*\dot\omega),\\
\delta_{\dot e}E_e
&=\frac12(\dot e\wedge_*e+e\wedge_*\dot e).
\end{aligned}
\]
If the reductive A-YMT theory is tensorial, invariant, fiberwise non-degenerate, and its associated constant-coefficient bilinear form satisfies the full ad-invariance identity $\kappa([x,y]_*,z)+\kappa(y,[x,z]_*)=0$, then integration by parts shows that $\nabla$ is critical if and only if the reductive Euler--Lagrange equation
\[
d_\nabla^{[\cdot,\cdot]_*}\bigl(\star_M j(F_\nabla)\bigr)=0
\]
holds.
\end{proposition}

\begin{proof}
The identity $\delta_{(\dot e,\dot\omega)}F_\nabla=d_\nabla^{[\cdot,\cdot]_*}(\dot e+\dot\omega)$ is \eqref{eq:curvature_variation} applied to the $A$-valued connection $\nabla=e+\omega$. The component formulas follow by differentiating the Cartan decomposition \eqref{eq:Cartan_curvature}. Differentiating the action and symmetrizing the resulting bilinear terms gives the first-variation formula; when the pairing is tensorial, invariant, fiberwise non-degenerate, and its constant-coefficient $\kappa$ satisfies full ad-invariance, the same integration-by-parts argument as in Proposition \ref{prop:first_variation_EL} yields the reductive Euler--Lagrange equation.
\end{proof}

\subsection{Orthogonal}\label{subsec:orthogonal_A_YMT}

This subsection introduces the block-orthogonal reductive theories and strongly orthogonal critical solutions used in the on-shell obstruction theorem, together with algebraic examples realizing these structures.

\begin{definition}[Block-orthogonal reductive A-YMT theories]\label{def:block_orthogonal_reductive}
A reductive A-YMT theory is called \emph{block-orthogonal} if it is tensorial and invariant and its pairing is induced by a fiberwise symmetric nondegenerate bilinear form $\kappa$ on $E_A$ that is block-orthogonal with respect to \(E_{A_0}\oplus E_{A_1}\) and nondegenerate on each summand.
\end{definition}

\begin{definition}[Strongly orthogonal critical solutions]\label{def:strong_orth_critical}
Let $\mathcal T$ be a block-orthogonal reductive A-YMT theory over $A$ on $M$, with pairing induced by $\kappa$. An admissible reductive connection $\nabla=e+\omega$ is called a \emph{strongly orthogonal critical solution} of $\mathcal T$ if:
\begin{enumerate}
    \item $\nabla$ is critical;
    \item $e_x:T_xM\to\mathbb R^k$ is surjective for every $x\in M$;
    \item the strong pointwise orthogonality
    \[
    \kappa_p\Big(F_\nabla(p)(v,w),\,\mathrm{Jac}_{[\cdot,\cdot]_*}(u_1,u_2,z)\Big)=0
    \]
    holds for all $p\in P$, all $v,w\in T_pP$, all $u_1,u_2\in e_p(T_pP)$, and all $z\in A_0$.
\end{enumerate}
\end{definition}

\begin{example}[Orthogonal direct-product algebras]\label{ex:block_orthogonal_direct_product}
Let \(k\ge1\) and let \(\mathfrak h\) be a compact semisimple Lie algebra with negative-definite Killing form \(B_{\mathfrak h}\). On \(A_0\oplus A_1=\mathbb R^k\oplus\mathfrak h\) define the product
\[
(v,X)*(w,Y)=(0,[X,Y]).
\]
Let \(\kappa((v,X),(w,Y)):=\langle v,w\rangle_{\mathbb R^k}-B_{\mathfrak h}(X,Y)\). Then \(\kappa\) is symmetric, nondegenerate, and block-orthogonal with respect to \(A_0\oplus A_1\); both restrictions \(\langle\cdot,\cdot\rangle_{\mathbb R^k}|_{A_0}\) and \(-B_{\mathfrak h}|_{A_1}\) are nondegenerate. Moreover, since \(B_{\mathfrak h}\) is ad-invariant, \(\kappa\) is invariant under \(\mathrm{ad}^*_{[\cdot,\cdot]}\), so any tensorial reductive A-YMT theory with this decomposition and pairing is block-orthogonal. For instance, on a trivial bundle with structure group preserving the two summands and a metric Hodge star on \(M\), this gives a nonempty class of block-orthogonal reductive A-YMT theories.
\end{example}

\begin{example}[Symmetric--skew decomposition of a matrix algebra]\label{ex:block_orthogonal_matrix}
Let \(A=\mathrm{Mat}_k(\mathbb R)\) with its associative matrix product, and decompose
\[
A=A_0\oplus A_1,\qquad A_0=\{X:X^{\mathsf T}=X\},\qquad A_1=\{X:X^{\mathsf T}=-X\}.
\]
Take \(G=SO(k)\) acting by conjugation and \(\eta(X)=2X\) for \(X\in\mathfrak{so}(k)\subset A\). Since \(SO(k)\) preserves symmetric and skew-symmetric matrices, this decomposition is \(G\)-invariant. The pairing
\[
\kappa(X,Y)=\operatorname{Tr}(XY)
\]
is symmetric, nondegenerate, \(SO(k)\)-invariant, and block-orthogonal because \(\operatorname{Tr}(SX)=0\) for symmetric \(S\) and skew-symmetric \(X\). Its restrictions to \(A_0\) and \(A_1\) are nondegenerate, and \(\kappa\) is invariant under the commutator adjoint action:
\[
\operatorname{Tr}([X,Y]_{\mathrm{mat}}Z)+\operatorname{Tr}(Y[X,Z]_{\mathrm{mat}})=0.
\]
Hence any tensorial reductive A-YMT theory over \(A\) induced by \(\kappa\) (for example with the pairing \(\kappa(\Phi\wedge\star_M\Psi)\) on an oriented Riemannian manifold \(M\)) is block-orthogonal. The choice \(\eta(X)=2X\) satisfies the Ehresmann intertwining condition, so admissible connections exist on the trivial \(SO(k)\)-bundle.
\end{example}

\begin{example}[Block-orthogonal pairings for the unitary proper reductions]\label{ex:block_orthogonal_proper_reduction}
Let \(A=\mathbb R^k\oplus\mathfrak h\) be one of the four unitary proper reductions
\[
U(2),SU(2)\subset SO(4),\qquad U(3),SU(3)\subset SO(6),
\]
with the Cartan--MacDowell--Mansouri product \eqref{eq:MM_product} (so \(\times_H=0\)), and let \(H=U(2),SU(2),U(3)\), or \(SU(3)\) act naturally. For any \(a\ne0\), define
\[
\kappa\big((v,X),(w,Y)\big)
:=a\langle v,w\rangle_{\mathbb R^k}-\frac a2\,\langle X,Y\rangle_{\mathfrak{so}(k)},
\qquad
\langle X,Y\rangle_{\mathfrak{so}(k)}=-\frac12\operatorname{Tr}(XY).
\]
Then \(\kappa\) is symmetric, nondegenerate, block-orthogonal with respect to \(\mathbb R^k\oplus\mathfrak h\), and nondegenerate on each summand. It is \(H\)-invariant. Using the defining identity of \(\sigma\) and the ad-invariance of the inner product on \(\mathfrak h\), direct substitution in \eqref{eq:MM_product} gives
\[
\kappa(x\curlywedge_\rtimes y,z)+\kappa(y,x\curlywedge_\rtimes z)=0
\qquad(x,y,z\in A),
\]
equivalently invariance under the commutator adjoint action. With \(\eta(Y)=(0,2Y)\), admissible reductive connections exist on the trivial \(H\)-bundle.
\end{example}

\subsection{Infinitesimal gauge variations}\label{subsec:gauge_variations}

The following formulas describe the infinitesimal gauge variations of admissible connections and curvatures.

\begin{theorem}[Infinitesimal gauge variations and covariance anomaly]\label{thm:gauge_anomaly}
Given a 0-form gauge parameter $\epsilon \in \Omega^0_{\mathrm{heq}, \rho}(P; A) \simeq \Gamma(E_A)$, define the infinitesimal gauge variation of $D \in \mathrm{Conn}_{\rho,\eta}(P; A)$ by
\begin{equation}\label{eq:inf_gauge_var_D}
\delta_\epsilon D := d_D^{[\cdot,\cdot]_*} \epsilon = d\epsilon + \frac{1}{2}[D, \epsilon]_* \in \Omega^1_{\mathrm{heq},\rho}(P; A).
\end{equation}
Then $D + t\,\delta_\epsilon D \in \mathrm{Conn}_{\rho,\eta}(P; A)$, and the induced infinitesimal variation of the curvature $F_D$ is
\begin{equation}\label{eq:inf_gauge_var_F}
\delta_\epsilon F_D = d_D^{[\cdot,\cdot]_*} (d_D^{[\cdot,\cdot]_*} \epsilon) = \frac{1}{2}[F_D, \epsilon]_* - \frac{1}{8}\, \mathrm{Jac}_{[\cdot,\cdot]_*}(D, D, \epsilon) \in \Omega^2_{\mathrm{heq},\rho}(P; A).
\end{equation}
Consequently, we have a sharp dichotomy between principal $G$-gauge transformations and extended $A$-gauge transformations:
\begin{enumerate}
    \item[(a)] \emph{Principal $G$-Gauge Transformations ($\epsilon \in \Omega^0_{\mathrm{heq},\rho}(P; \eta(\mathfrak{g})) \subset \Omega^0_{\mathrm{heq},\rho}(P; \mathcal{N}_{\mathrm{Lie}}(A))$):} For every gauge parameter $\epsilon$ valued in the Lie nucleus $\mathcal{N}_{\mathrm{Lie}}(A)$ (and in particular for every vertical principal-bundle automorphism $\epsilon = \eta(\tilde{\epsilon})$ with $\tilde{\epsilon} \in \Omega^0_{\mathrm{heq},\mathrm{Ad}}(P; \mathfrak{g})$), $\mathrm{Jac}_{[\cdot,\cdot]_*}(D, D, \epsilon) \equiv 0$ vanishes identically and $F_D$ transforms homogeneously ($\delta_\epsilon F_D = \frac{1}{2}[F_D, \epsilon]_*$) for \emph{every} algebra $(A, *)$.
    \item[(b)] \emph{Extended $A$-Gauge Transformations ($\epsilon \in \Omega^0_{\mathrm{heq},\rho}(P; A)$):} $F_D$ transforms homogeneously for all $(D, \epsilon) \in \mathrm{Conn}_{\rho,\eta}(P; A) \times \Omega^0_{\mathrm{heq},\rho}(P; A)$ on manifolds of dimension $n \ge 2$ if and only if $(A, *)$ is Lie-admissible ($\mathcal{N}_{\mathrm{Lie}}(A) = A$). Furthermore, if the theory is invariant, then
    \begin{equation}\label{eq:gauge_var_action_Jac}
    \delta_\epsilon S^A[D] = -\frac{1}{4}\int_M \big\langle j(F_D),\, j\big(\mathrm{Jac}_{[\cdot,\cdot]_*}(D, D, \epsilon)\big) \big\rangle_{A, \mathrm{sym}},
    \end{equation}
    which vanishes for all $(D, \epsilon)$ whenever $(A, *)$ is Lie-admissible, and conversely forces $\mathrm{Jac}_{[\cdot,\cdot]_*} \equiv 0$ on $A$ whenever the theory is tensorial, invariant, and fiberwise non-degenerate and $n \ge 2$.
\end{enumerate}
\end{theorem}

\begin{proof}
First note that $\delta_\epsilon D=d\epsilon+\frac12[D,\epsilon]_*$ is horizontal equivariant: equivariance follows from equivariance of $D,\epsilon$ and $\rho(G)\subset\mathrm{Aut}_{\mathrm{Alg}}(A)$; for verticality, $i_{\underline X}\epsilon=0$ gives $i_{\underline X}d\epsilon=L_{\underline X}\epsilon=-d\rho(X)\epsilon$, while
\[
i_{\underline X}\tfrac12[D,\epsilon]_*=\tfrac12[\eta(X),\epsilon]_*,
\]
so \eqref{eq:Ehresmann_commutator_intertwine} yields $i_{\underline X}\delta_\epsilon D=0$. Hence $D+t\delta_\epsilon D\in\mathrm{Conn}_{\rho,\eta}(P;A)$ for all $t$. Substituting $\dot{D} = \delta_\epsilon D = d\epsilon + \frac{1}{2}[D, \epsilon]_*$ into \eqref{eq:curvature_variation} and using the graded Leibniz identity $d(\frac{1}{2}[D, \epsilon]_*) = \frac{1}{2}[dD, \epsilon]_* - \frac{1}{2} D \wedge_{[\cdot,\cdot]_*} d\epsilon$ (since $D$ has degree $1$ and $\epsilon$ has degree $0$) gives
\begin{align*}
\delta_\epsilon F_D &= d\Big(d\epsilon + \frac{1}{2}[D, \epsilon]_*\Big) + \frac{1}{2} D \wedge_{[\cdot,\cdot]_*} \Big(d\epsilon + \frac{1}{2}[D, \epsilon]_*\Big) \\
&= \frac{1}{2}[dD, \epsilon]_* - \frac{1}{2} D \wedge_{[\cdot,\cdot]_*} d\epsilon + \frac{1}{2} D \wedge_{[\cdot,\cdot]_*} d\epsilon + \frac{1}{4} D \wedge_{[\cdot,\cdot]_*} [D, \epsilon]_* \\
&= \frac{1}{2}\Big[F_D - \frac{1}{4} D \wedge_{[\cdot,\cdot]_*} D,\, \epsilon\Big]_* + \frac{1}{4} D \wedge_{[\cdot,\cdot]_*} [D, \epsilon]_*.
\end{align*}
Evaluating $\frac{1}{4} D \wedge_{[\cdot,\cdot]_*} [D, \epsilon]_* - \frac{1}{8}[D \wedge_{[\cdot,\cdot]_*} D, \epsilon]_*$ on $(v_1, v_2)$ gives $-\frac{1}{4}\, \mathrm{Jac}_{[\cdot,\cdot]_*}(D(v_1), D(v_2), \epsilon) = -\frac{1}{8}\, \mathrm{Jac}_{[\cdot,\cdot]_*}(D, D, \epsilon)(v_1, v_2)$ by \eqref{eq:Jac_form_normalization}, proving \eqref{eq:inf_gauge_var_F}. Whenever $\epsilon \in \Omega^0_{\mathrm{heq},\rho}(P; \mathcal{N}_{\mathrm{Lie}}(A))$, equation \eqref{eq:Lie_nucleus} yields $\mathrm{Jac}_{[\cdot,\cdot]_*}(D, D, \epsilon) = 0$, proving (a). In general, substituting \eqref{eq:inf_gauge_var_F} into $\delta_\epsilon S^A[D] = 2\int_M \langle j(F_D), j(\delta_\epsilon F_D)\rangle_{A,\mathrm{sym}}$ and using pointwise $\mathrm{ad}_{[\cdot,\cdot]_*}$-invariance $\langle [j(F_D), j(\epsilon)]_*, j(F_D)\rangle_{A,\mathrm{sym}} = 0$ yields \eqref{eq:gauge_var_action_Jac}.

To prove the curvature-covariance converse in (b), assume that $\delta_\epsilon F_D=\frac12[F_D,\epsilon]_*$ for every $D\in\mathrm{Conn}_{\rho,\eta}(P;A)$ and every $\epsilon\in\Omega^0_{\mathrm{heq},\rho}(P;A)$. Equation \eqref{eq:inf_gauge_var_F} then gives $\mathrm{Jac}_{[\cdot,\cdot]_*}(D,D,\epsilon)=0$ for all such $D,\epsilon$. Fix $x_0\in M$, a coordinate chart centered at $x_0$, a local section $s_0$ over it, and a basepoint connection $D_0=\eta\circ\omega_0$ with $(s_0^*D_0)_{x_0}=0$. Given arbitrary $y_1,y_2,z\in A$, Lemma \ref{lem:local_realization} yields $D\in\mathrm{Conn}_{\rho,\eta}(P;A)$ with $(s_0^*D)_{x_0}=y_1dx^1+y_2dx^2$; choose $\epsilon\in\Omega^0_{\mathrm{heq},\rho}(P;A)$ with $(s_0^*\epsilon)(x_0)=z$. Then, by \eqref{eq:Jac_form_normalization},
\[
j\bigl(\mathrm{Jac}_{[\cdot,\cdot]_*}(D,D,\epsilon)\bigr)_{x_0}
=2\,\mathrm{Jac}_{[\cdot,\cdot]_*}(y_1,y_2,z)\,dx^1\wedge dx^2
\]
(nonzero for $n\ge2$ if $\mathrm{Jac}_{[\cdot,\cdot]_*}(y_1,y_2,z)\ne0$). Injectivity of $j$ therefore forces $\mathrm{Jac}_{[\cdot,\cdot]_*}(y_1,y_2,z)=0$. Since $y_1,y_2,z$ are arbitrary, $\mathrm{Jac}_{[\cdot,\cdot]_*}\equiv0$, so $\mathcal{N}_{\mathrm{Lie}}(A)=A$ and $(A,*)$ is Lie-admissible.

Finally, to prove the converse in (b) for the action, assume the theory is tensorial, invariant, and fiberwise non-degenerate, that $n \ge 2$, and suppose \eqref{eq:gauge_var_action_Jac} vanishes for all $D$ and $\epsilon$. Replacing $\epsilon$ by $f\epsilon$ for arbitrary $f\in C_c^\infty(M)$ and using $C^\infty(M)$-linearity
\[
\mathrm{Jac}_{[\cdot,\cdot]_*}(D,D,f\epsilon)=f\,\mathrm{Jac}_{[\cdot,\cdot]_*}(D,D,\epsilon)
\]
shows that the smooth density $\langle j(F_D),j(\mathrm{Jac}_{[\cdot,\cdot]_*}(D,D,\epsilon))\rangle_{A,\mathrm{sym}}$ vanishes pointwise at every point of $M$.

Fix $x_0\in M$, a coordinate chart centered at $x_0$, a local section $s_0:U\to P$, and a basepoint connection $D_0=\eta\circ\omega_0$ with $(s_0^*D_0)_{x_0}=0$ in synchronous gauge. Let $y_1,y_2,z\in A$ and prescribe any $\Phi_0\in\Lambda^2T_{x_0}^*M\otimes A$. By Lemma \ref{lem:local_realization} with $a_0=y_1dx^1+y_2dx^2$, there is $D\in\mathrm{Conn}_{\rho,\eta}(P;A)$ with
\[
(s_0^*D)_{x_0}=a_0,\qquad (s_0^*F_D)_{x_0}=\Phi_0.
\]
Choose $\epsilon\in\Omega^0_{\mathrm{heq},\rho}(P;A)$ with $(s_0^*\epsilon)(x_0)=z$. Then
\[
j\bigl(\mathrm{Jac}_{[\cdot,\cdot]_*}(D,D,\epsilon)\bigr)_{x_0}
=2\,\mathrm{Jac}_{[\cdot,\cdot]_*}(y_1,y_2,z)\,dx^1\wedge dx^2.
\]
The pointwise vanishing of the pairing for all choices of $\Phi_0$ therefore gives
\[
\bigl(\Phi_0,\,2\,\mathrm{Jac}_{[\cdot,\cdot]_*}(y_1,y_2,z)\,dx^1\wedge dx^2\bigr)_{A,x_0}=0
\]
for every $\Phi_0$. Fiberwise non-degeneracy forces $\mathrm{Jac}_{[\cdot,\cdot]_*}(y_1,y_2,z)=0$; since $y_1,y_2,z$ are arbitrary, $\mathrm{Jac}_{[\cdot,\cdot]_*}\equiv0$ on $A$.
\end{proof}

\section{Obstructions}\label{sec:obstructions}

This section collects the vanishing and triviality results and their obstruction formulations. By \emph{triviality} we mean that, under certain hypotheses on the algebra $A$ and on the base manifold $M$, the action functional of a class of A-YMT theories vanishes identically. In turn, by an \emph{obstruction} we mean that the existence of a nontrivial A-YMT theory implies some topological or geometric constraint on the base manifold $M$.

\subsection{Self-dual triviality}

In this subsection we prove the triviality of multiplicative four-dimensional self-dual A-YMT theories over a skew-commutative algebra.

\begin{proposition}[Self-dual four-dimensional triviality]\label{prop:self_dual_vanishing}
Let $\pi : P \to M$ be a principal $G$-bundle over a closed oriented four-manifold $M$, let $\rho : G \to \mathrm{Aut}_{\mathrm{Alg}}(A)$ act on an algebra $A$, and assume that $(A,*)$ is skew-commutative and that the duality operator $\hat\star$ on $\Omega^2(M;E_A)$ is induced via $j$ from the internal constitutive operator appearing in the multiplicative action (so $j^{-1}\hat\star j$ is that operator). Then every \emph{multiplicative} self-dual A-YMT theory over $A$, in the sense of Definitions \ref{def:self_dual_A_YMT} and the multiplicative class, is trivial off-shell: for every admissible connection of either its self-dual or anti-self-dual sector ($\hat\star j(F_D)=\pm j(F_D)$),
\[
S^A_{\hat\star}[D]=\int_M\mathrm{tr}_\xi\bigl(j(F_D\wedge_*\hat\star F_D)\bigr)=0.
\]
\end{proposition}

\begin{proof}
For a $2$-form $\Omega$, the graded commutator satisfies $\Omega\wedge_{[\cdot,\cdot]_*}\Omega=0$ because the form degree is even; therefore $\Omega\wedge_*\Omega=\Omega\wedge_{\circ_*}\Omega$. If $*$ is skew-commutative, then $x\circ_*y=0$ for all $x,y\in A$, and hence $\Omega\wedge_*\Omega=0$. Taking $\Omega=F_D$ gives $F_D\wedge_*F_D=0$. Since $j^{-1}\hat\star j(F_D)=\pm F_D$ on either sector, we get $F_D\wedge_*\hat\star F_D=\pm F_D\wedge_*F_D=0$, and applying $\mathrm{tr}_\xi\circ j$ and integrating gives the asserted vanishing.
\end{proof}

\begin{remark}[Classical tensorial self-dual Yang--Mills is excluded]\label{rem:self_dual_classical_excluded}
Classical self-dual Yang--Mills theory (Example \ref{ex:classical_yang_mills} and Definition \ref{def:self_dual_A_YMT}) is a tensorial, not multiplicative, theory (Definition \ref{def:A_YMT_classes}) and is therefore not covered by Proposition \ref{prop:self_dual_vanishing}. Indeed, the bracket of a Lie algebra (Definition \ref{def:basic_algebraic_notions}) with itself is skew-commutative (Definition \ref{def:skew_commutative}), yet the classical tensorial self-dual Yang--Mills action of Example \ref{ex:classical_yang_mills} is not forced to vanish by this argument.
\end{remark}

\subsection{Polynomial triviality}

In this section we provide triviality conditions for polynomial A-YMT theories over the following classes of algebras:
\begin{enumerate}
    \item \emph{Skew-commutative algebras}: universal form-level nilpotence, balanced/derived-filtration cutoffs, and the algebraic characterization of polynomial triviality;
    \item \emph{Commutative algebras}: integration-level Stokes triviality for polynomial actions (with parallel trace);
    \item \emph{Solvable algebras}: balanced solvability obstruction and dimensional cutoff.
\end{enumerate}

We start with the skew-commutative case.

\begin{lemma}[Universal form-level nilpotence]\label{lemma:universal_form_nilpotence}
Let $(A,*)$ be a real or complex algebra and let $\mathcal P\in\{\mathrm{full},\mathrm{bal},\mathrm{blk}\}$. Suppose $(A,*)$ is skew-commutative. Then for every $A$-valued $2$-form $\Omega\in\Omega^2(P;A)$ on any smooth manifold $P$, every $r\ge2$, and every planar binary tree $T\in\mathcal T_{\mathrm{full}}(r)$,
\[
p_T(\Omega,\dots,\Omega)=0.
\]
\end{lemma}

\begin{proof}
Every finite full binary tree with $r\ge2$ leaves contains a cherry, i.e.\ an internal vertex whose two children are leaves. At that vertex the local product is $\Omega\wedge_*\Omega$, which vanishes for a $2$-form in a skew-commutative algebra by the parity dichotomy \eqref{eq:even_form_jordan_projection}. Since the product at every ancestor is bilinear in this zero subproduct, $p_T(\Omega,\dots,\Omega)=0$. The balanced and block-grouped cases are particular trees and therefore also vanish.
\end{proof}

For $r\ge2$ and a planar binary tree $T$ with $r$ leaves, define the complete symmetrization of its tree monomial by
\[
\mathrm{Sym}_r\,p_T(a_1,\dots,a_r):=
\sum_{\sigma\in S_r}p_T(a_{\sigma(1)},\dots,a_{\sigma(r)}).
\]

\begin{definition}[Symmetrically $r$-nilpotent algebras]\label{def:sym_r_nilpotent}
Let $r\ge2$ and $\mathcal P\in\{\mathrm{full},\mathrm{bal},\mathrm{blk}\}$. An algebra $(A,*)$ is called \emph{$\mathcal P$-symmetrically $r$-nilpotent} if
\[
\mathrm{Sym}_r\,p_T(a_1,\dots,a_r)=0
\qquad\text{for all }a_1,\dots,a_r\in A,
\]
for every $T\in\mathcal T_{\mathrm{full}}(r)$ when $\mathcal P=\mathrm{full}$, and for the unique defining tree $T=T_r^{\mathcal P}$ when $\mathcal P=\mathrm{bal},\mathrm{blk}$.
\end{definition}

Note that for $r=2$ one has $\mathrm{Sym}_2\,p_T(a_1,a_2)=a_1*a_2+a_2*a_1=2a_1\circ_*a_2$, so $2$-symmetric nilpotence is equivalent to skew-commutativity.

\begin{definition}[Polynomially trivial A-YMT theories]\label{def:polynomially_trivial}
Let $r\ge2$ and let $\pi:P\to M$ be an associated algebra bundle for which $\mathrm{Conn}_{\rho,\eta}(P;A)\neq\varnothing$ (this is automatic in the linear/horizontal regime, and in the affine regime whenever $\eta$ satisfies \eqref{eq:Ehresmann_commutator_intertwine}, as in Proposition \ref{prop:Cartan_Ehresmann}(3)). The degree-$r$ polynomial A-YMT theory is called \emph{polynomially trivial} if for every admissible connection $D$ and every bundle linear functional $\mathrm{tr}_\xi$ its degree-$r$ polynomial functionals vanish:
\[
S^{A}_{\mathrm{poly},r,\mathcal P}[D]
=\int_M\mathrm{tr}_\xi\Big(j\big(\wedge_{*,\mathcal P}^{r} F_D\big)\Big)=0
\]
for $\mathcal P\in\{\mathrm{bal},\mathrm{blk}\}$, and
\[
S^{A}_{\mathrm{poly},r,\mathrm{full},T}[D]
=\int_M\mathrm{tr}_\xi\Big(j\big(p_T(F_D,\dots,F_D)\big)\Big)=0
\]
for every $T\in\mathcal T_{\mathrm{full}}(r)$ in the full-parenthesization case.
\end{definition}

\begin{proposition}[Algebraic characterization of polynomial triviality]\label{prop:polynomial_triviality_characterization}
Fix $r\ge2$ and $\mathcal P\in\{\mathrm{full},\mathrm{bal},\mathrm{blk}\}$. Let $M$ be a closed oriented $2r$-manifold, let $(A,*)$ be a real or complex algebra, and let $\pi:P\to M$ be an associated algebra bundle with $\mathrm{Conn}_{\rho,\eta}(P;A)\neq\varnothing$ (automatic in the linear/horizontal regime and in the affine regime when \eqref{eq:Ehresmann_commutator_intertwine} holds). Then the degree-$r$ polynomial A-YMT theory is polynomially trivial (Definition \ref{def:polynomially_trivial}) if and only if $(A,*)$ is $\mathcal P$-symmetrically $r$-nilpotent (Definition \ref{def:sym_r_nilpotent}): for $\mathcal P=\mathrm{bal},\mathrm{blk}$ this means
\[
\mathrm{Sym}_r\,p_{T_r^{\mathcal P}}(a_1,\dots,a_r)=0
\qquad\text{for all }a_1,\dots,a_r\in A,
\]
and for $\mathcal P=\mathrm{full}$ it means the same identity for every $T\in\mathcal T_{\mathrm{full}}(r)$.
\end{proposition}

\begin{proof}
$(1)\Rightarrow(2)$: fix $x_0\in M$ and a coordinate chart centered at $x_0$ with coframe $dx^1,\dots,dx^{2r}$. By Lemma \ref{lem:local_realization}, if $p_T(\Omega,\dots,\Omega)_{x_0}\neq0$ for some $\Omega\in\Lambda^2T_{x_0}^*M\otimes A$, there exists an admissible connection with curvature value $\Omega$ at $x_0$; applying a suitable fiber functional near $x_0$ and multiplying by a bump function gives a trace operator with nonzero integral, contradicting (1). Hence
\[
p_T(\Omega,\dots,\Omega)_{x_0}=0
\]
for every $\Omega\in\Lambda^2T_{x_0}^*M\otimes A$ and every relevant tree $T$. Now fix $a_1,\dots,a_r\in A$ and set
\[
\omega_j:=dx^{2j-1}\wedge dx^{2j},\qquad
\Omega:=\sum_{j=1}^r a_j\,\omega_j.
\]
Expanding $p_T(\Omega,\dots,\Omega)$ and using that the $2$-forms $\omega_j$ commute and satisfy $\omega_j\wedge\omega_j=0$, only terms with all $r$ distinct forms contribute, and all have volume form $\omega_1\wedge\cdots\wedge\omega_r$. Hence
\[
p_T(\Omega,\dots,\Omega)
=\mathrm{Sym}_r\,p_T(a_1,\dots,a_r)\,\omega_1\wedge\cdots\wedge\omega_r.
\]
Therefore $\mathrm{Sym}_r\,p_T(a_1,\dots,a_r)=0$; since $a_i$ are arbitrary, $(A,*)$ is $\mathcal P$-symmetrically $r$-nilpotent.

$(2)\Rightarrow(1)$: let $\Omega\in\Lambda^2T_p^*M\otimes A$ be arbitrary and write $\Omega=\sum_\alpha c_\alpha\wedge\beta_\alpha$ in a basis $\{\beta_\alpha\}$ of $\Lambda^2T_p^*M$. Expanding $p_T(\Omega,\dots,\Omega)$, repeated $\beta_\alpha$'s vanish, and terms with distinct $\beta_\alpha$'s group into complete symmetrizations of $p_T$ applied to the coefficients; by (2) these vanish. Thus $p_T(\Omega,\dots,\Omega)=0$ pointwise. Taking $\Omega=F_D$ and integrating gives (1).
\end{proof}

\begin{example}[Skew-commutative matrix Lie subalgebras]\label{ex:matrix_lie}
For any skew-commutative matrix Lie subalgebra $\mathfrak h\subset\mathfrak{so}(k_1)\oplus\cdots\oplus\mathfrak{so}(k_r)$ with product $X\curlywedge Y=\frac12[X,Y]$, Lemma~\ref{lemma:universal_form_nilpotence} gives pointwise vanishing of every tree product of degree $r\ge2$ in an $A$-valued $2$-form; Proposition~\ref{prop:polynomial_triviality_characterization} then gives the corresponding connection-level triviality statement. Hence every internal-trace polynomial functional of degree $r\ge2$ vanishes in even dimension $2r\ge4$ for every admissible connection and every bundle functional. In particular this covers the structure algebras of orthogonal, unitary, symplectic, $G_2$, $\mathrm{Spin}(7)$ and generalized-complex reductions, as well as their complexifications.
\end{example}

\begin{example}[Non-Lie skew-commutative algebra]\label{ex:octonionic_malcev}
The octonionic Malcev algebra $(\mathrm{Im}(\mathbb O),\times_{G_2})$ is skew-commutative and therefore satisfies the same internal-trace vanishing, while its nonzero Jacobiator makes it non-Lie-admissible. By contrast, the unital octonion algebra is not skew-commutative.
\end{example}

We next show that for commutative algebras in the linear/horizontal regime with a constant invariant trace, all integrated polynomial functionals vanish for every connection by Stokes' theorem.

\begin{theorem}[Integration-level polynomial triviality for commutative algebras]\label{thm:integration_level_commutative}
Let $(A,*)$ be commutative, let $M$ be closed oriented of dimension $2r$, $r\ge2$, and work in the linear/horizontal regime ($\eta=0$, $d\rho=0$). Then $E_A$ carries the canonical flat connection determined by $d\rho=0$ (whose parallel local frames are the horizontal local frames). Let $\xi$ be a section of $E_A^*$ that is parallel for the induced dual flat connection. Then, for every admissible connection $D$ and every planar tree $T$ with $r$ leaves, the scalar top-degree form
\[
\mathrm{tr}_\xi\bigl(j(p_T(F_D,\dots,F_D))\bigr)
\]
is exact and hence
\[
\int_M\mathrm{tr}_\xi\bigl(j(p_T(F_D,\dots,F_D))\bigr)=0.
\]
Therefore, the corresponding degree-$r$ polynomial A-YMT theories are trivial off-shell.
\end{theorem}

\begin{proof}
In a parallel local trivialization of the flat associated bundle, commutativity of $A$ gives $D\wedge_*D=0$ and $F_D=dD$. Since $\xi$ is parallel, its local representative is constant in such a frame, and for a tree $T$ the Leibniz rule at each node gives
\[
\mathrm{tr}_\xi\bigl(j(p_T(F_D,\dots,F_D))\bigr)
=d\,\mathrm{tr}_\xi\bigl(j(p_T(D,dD,\dots,dD))\bigr),
\]
because all leaves except the leftmost one are closed factors $dD$. The right-hand side is a globally defined scalar $(2r-1)$-form on \(M\), so the local expressions patch; Stokes' theorem on the closed manifold gives the integral zero.
\end{proof}

\medskip
\noindent\textbf{Scope of Theorem \ref{thm:integration_level_commutative}.} Theorem \ref{thm:integration_level_commutative} applies to the degree-$r$ internal-trace polynomial actions \eqref{eq:Chern_Weil_YMT} with $r\ge2$ (and their full-parenthesization variants). It does not assert Stokes triviality for arbitrary $A$-YMT actions. For example, take $A=\mathbb R$ with the usual commutative product, let $M$ be a closed oriented Riemannian manifold, and consider the standard quadratic action $S[D]=\int_M dD\wedge*_g dD$ in the linear/horizontal regime with parallel trace. Since $D\wedge_*D=0$, one has $F_D=dD$, and for a non-closed $1$-form $D$,
\[
S[D]=\int_M dD\wedge*_g dD=\int_M |dD|_g^2\,\mathrm{vol}_g>0.
\]
Thus the integration-level vanishing is specific to polynomial internal-trace actions and does not extend to the quadratic curvature action.

\begin{example}[Connection-level nontriviality despite exactness]\label{ex:integration_level_example}
Let $A=\mathbb R$ with the usual product, $M=\mathbb T^4$ with periodic coordinates $x^1,\dots,x^4$, and
\[
D=\sin x^1\,dx^2+\sin x^3\,dx^4.
\]
Then
\[
F_D=dD=\cos x^1\,dx^1\wedge dx^2+\cos x^3\,dx^3\wedge dx^4,
\qquad
F_D\wedge F_D=2\cos x^1\cos x^3\,dx^1\wedge\cdots\wedge dx^4.
\]
The pointwise density is nonzero at most points, but its integral over $\mathbb T^4$ is zero by Theorem \ref{thm:integration_level_commutative} (and explicitly because $\int_0^{2\pi}\cos x\,dx=0$). Thus the integration-level triviality is strictly stronger than pointwise/form-level vanishing and genuinely uses the connection structure $F_D=dD$.
\end{example}

We next consider the finite-dimensional solvable (derived-nilpotent) algebras introduced in Definition \ref{def:derived_length}.

\begin{proposition}[Solvability obstruction for balanced polynomial A-YMT theories]\label{prop:abelianization}
Let $(A,*)$ be a finite-dimensional $k$-solvable algebra as in Definition \ref{def:derived_length}, i.e.\ $A^{(k)}=0$ for its derived series $A^{(0)}=A$, $A^{(r+1)}=\mathrm{span}\{x*y:x,y\in A^{(r)}\}$, and let $M$ be a closed oriented manifold of dimension $2r$ with $r\ge2^k$. Then the class of balanced polynomial A-YMT theories over $A$ on $M$ is trivial off-shell: for every admissible principal $G$-bundle $P\to M$, algebra automorphism representation $\rho:G\to\mathrm{Aut}_{\mathrm{Alg}}(A)$, trace operator $\mathrm{tr}_\xi$, and admissible connection $D$, the action functional
\[
S^A_{\mathrm{poly},r,\mathrm{bal}}[D]
=\int_M\mathrm{tr}_\xi\Bigl(j\bigl(\wedge_{*,\mathrm{bal}}^r F_D\bigr)\Bigr)
\]
vanishes identically.
\end{proposition}

\begin{proof}
We first prove that for every $\Omega\in\Omega^2(P;A)$ and every $r\ge1$,
\begin{equation}\label{eq:balanced_derived_inclusion}
\wedge_{*,\mathrm{bal}}^r\Omega\in\Omega^{2r}\bigl(P;A^{(\lfloor\log_2 r\rfloor)}\bigr).
\end{equation}
The derived series is descending because $A^{(r+1)}\subset A^{(r)}$. For $r=1$, \eqref{eq:balanced_derived_inclusion} is trivial. For $r\ge2$, write $r=2q$ or $2q+1$. If $r=2q$, both factors in the balanced recursion lie in $\Omega^{2q}(P;A^{(\lfloor\log_2 q\rfloor)})$ by induction, so their product lies in $A^{(\lfloor\log_2 q\rfloor+1)}=A^{(\lfloor\log_2 r\rfloor)}$. If $r=2q+1$, put $j=\lfloor\log_2 q\rfloor$; the two factors have levels $j$ and $j$ or $j+1$, hence both lie in $A^{(j)}$ since the derived series is descending, and their product lies in $A^{(j+1)}=A^{(\lfloor\log_2 r\rfloor)}$. No associativity is used. Since $r\ge2^k$, we have $\lfloor\log_2 r\rfloor\ge k$, so $\wedge_{*,\mathrm{bal}}^r\Omega$ takes values in $A^{(k)}=0$ and vanishes identically. Applying this to $\Omega=F_D$ and integrating after applying $\mathrm{tr}_\xi$ gives the stated vanishing.
\end{proof}

\subsection{Reductive triviality}\label{subsec:reductive_triviality}

This subsection establishes an off-shell triviality result for reductive A-YMT theories in the five proper reductions, on the full admissible connection space. In these five reductions the Lie nucleus is $\{0\}\oplus\mathfrak h$, so admissible connections have no translational vertical component and a pure-soldering Jacobiator produces connections violating the Bianchi identity whenever the soldering sector is nontrivial. Consequently, away from dimension $2$, no Bianchi-compatible reductive A-YMT theory over one of these five reductions exists on the full admissible connection space and every such theory is trivial off-shell. Both the restriction to these five reductions (see the paragraphs following Theorem \ref{thm:pure_soldering_anomaly}) and the restriction to the full connection space rather than a constrained sector are essential.

\begin{theorem}[Off-shell triviality of Bianchi-compatible reductive A-YMT theories for the five proper reductions]\label{thm:pure_soldering_anomaly}
Let $M$ be a smooth manifold of dimension $n$ and let $A=\mathbb R^k\oplus\mathfrak h$ be one of the five proper reductions of Theorem \ref{thm:CMM_lie_nucleus}. Let $\mathrm{Conn}_{\rho,\eta}(P;A)$ be the full admissible connection space of Definition \ref{def:ehresmann_admissible}, with no restriction to a proper sector such as the self-dual or anti-self-dual locus of Definition \ref{def:self_dual_A_YMT}. If $\dim M>2$, then every Bianchi-compatible A-YMT theory over $A$ on $M$ with this full connection space is trivial off-shell.
\end{theorem}

\begin{proof}
If $n>2$, Lemma \ref{lem:pure_soldering_jacobiator} produces a connection in the full space $\mathrm{Conn}_{\rho,\eta}(P;A)$ with nonzero soldering part for which the Bianchi identity fails. This connection belongs to the admissible connection space of every reductive A-YMT theory over $A$ on the full space, so no Bianchi-compatible A-YMT theory over $A$ on the full space can satisfy the required identity on all admissible connections. Thus every such theory is trivial off-shell. The argument does not extend to theories whose admissible connections are restricted to a proper subspace such as the self-dual or anti-self-dual sector; see the paragraph below.
\end{proof}

\medskip
\noindent\textbf{Scope of the five-reduction assumption.} The restriction to the five proper reductions is essential. For the full orthogonal algebra $A=\mathbb R^k\oplus\mathfrak{so}(k)$ of Example \ref{ex:Cartan_Yang_Mills} (with $\mathfrak h=\mathfrak{so}(k)$ and $\times_H=0$), the algebra is Lie-admissible, so every admissible connection satisfies the Bianchi identity. On the flat $4$-torus with the standard coframe and the flat connection $\omega=0$, the curvature has the nonzero quadratic soldering term $E_e=\frac12 e\wedge_*e$; hence the curvature-norm action with a positive-definite pairing is nonzero. Thus off-shell triviality above dimension two is not a general property of all Bianchi-compatible reductive algebras.

\medskip
\noindent\textbf{Scope of the full-connection-space assumption.} The exclusion of restricted sectors in Theorem \ref{thm:pure_soldering_anomaly} is essential. On the flat $4$-torus $\mathbb T^4$ with coordinates $x^1,\dots,x^4$, take the trivial $U(2)$-bundle and the proper reduction $A=\mathbb R^4\oplus\mathfrak u(2)$ with its Cartan--MacDowell--Mansouri product, and set
\[
\alpha=\sin(x^1)\,dx^2+\cos(x^1)\,dx^3+\sin(x^3)\,dx^4,\qquad \beta=d\alpha.
\]
Equip $E_A$-valued $2$-forms with a duality involution whose positive eigenspace is $\beta\otimes\mathbb R^4$, and restrict admissible connections to the corresponding self-dual sector of Definition \ref{def:self_dual_A_YMT}. In this sector $F=\beta v$ with $v\in\mathbb R^4$; the $\mathfrak u(2)$-component of the Bianchi identity gives $\sigma(e\wedge v)\wedge\beta=0$, so $e$ has rank at most one wherever $\beta$ is symplectic and $v\neq0$. Consequently the Jacobiator vanishes on this sector and the restricted theory is Bianchi-compatible. Nevertheless, taking $e=\alpha u$ for a constant unit vector $u\in\mathbb R^4$ and the flat principal connection gives $F=\beta u$, which has positive curvature-norm action for a positive-definite pairing on $\mathbb R^4$. Thus nontrivial Bianchi-compatible examples do exist on restricted self-dual sectors, and Theorem \ref{thm:pure_soldering_anomaly} must be understood as a statement about the full admissible connection space.

\subsection{Reductive obstructions}\label{subsec:reductive_obstructions}\label{subsec:berger_survivors}

The final step combines the torsion-free locus with Berger's holonomy classification to obtain geometric and topological obstructions for \(k\)-proper A-YMT theories.

\begin{theorem}[General holonomy obstruction for \(k\)-proper A-YMT theories]\label{thm:Berger_holonomy}
Let \(k\ge2\), let \(H\subset SO(k)\) be a closed subgroup with Lie algebra \(\mathfrak h\), let \(A=\mathbb R^k\oplus\mathfrak h\) carry the reductive Cartan--MacDowell--Mansouri product, and let \(P\to M\) be a \(k\)-proper \(H\)-bundle. If a \(k\)-proper A-YMT theory over \(A\) on \(P\to M\) is nontrivial, then the induced manifold \((N,g_N)\) is complete and non-locally-symmetric. On its universal cover there is a de Rham decomposition
\[
\widetilde N\simeq \mathbb R^r\times N_1\times\cdots\times N_s,
\]
where each \(N_j\) is a complete, simply connected, irreducible Riemannian manifold of dimension \(d_j\), and at least one \(N_j\) is non-locally-symmetric. Every non-locally-symmetric factor \(N_j\) is a Berger manifold whose restricted holonomy lies in the Berger list
\[
SO(d_j),\quad U(d_j/2),\quad SU(d_j/2),\quad
Sp(d_j/4),\quad Sp(d_j/4)Sp(1),\quad G_2\ (d_j=7),\quad Spin(7)\ (d_j=8),
\]
with the usual parity and dimension conditions, these being the non-symmetric entries of the classification. Any remaining compact factor is an irreducible simply connected locally symmetric space and contributes its symmetric-space holonomy. The restricted holonomy of \((N,g_N)\) is the product of the holonomies of the factors \(N_j\). Moreover,
\[
\mathrm{Hol}^0(N,g_N)\subset H,
\]
so every allowed factor must occur inside the prescribed subgroup \(H\). If \(N\) is simply connected and \(g_N\) is irreducible, then \(N\) is non-locally-symmetric, no product decomposition or flat factor occurs, and \(\mathrm{Hol}(N,g_N)\) itself is one of the groups in this Berger list and is contained in \(H\).
\end{theorem}

\begin{proof}
Nontriviality of the \(k\)-proper A-YMT theory implies \(\mathrm{Conn}^{\Theta_N=0,\mathrm{ns}}_A(P)\neq\varnothing\), so the induced metric \(g_N\) is complete and non-locally-symmetric and its Levi-Civita connection is obtained by pulling back the torsion-free connection. Its holonomy is contained in \(H\). Passing to the universal cover and applying the de Rham decomposition and Berger's classification \cite{deRham,Berger,Olmos} gives the product decomposition; the flat Euclidean factor contributes trivial holonomy. Because the product is not locally symmetric, at least one irreducible factor is non-locally-symmetric and hence lies in the displayed Berger list, while the remaining irreducible factors are locally symmetric and their holonomy is the isotropy holonomy of the corresponding symmetric space. The product of the factor holonomies lies in \(H\). In the simply connected irreducible case no product decomposition or trivial factor occurs and the single factor is non-locally-symmetric, so the full holonomy itself belongs to the list.
\end{proof}

\begin{corollary}[Betti numbers and rational homology spheres]\label{cor:betti_holonomy}
Let \(A=\mathbb R^k\oplus\mathfrak h\) be one of the five proper reductions in Theorem \ref{thm:Berger_holonomy}, let \(P\to M\) be a \(k\)-proper \(H\)-bundle, and let a nontrivial \(k\)-proper A-YMT theory be given as in Theorem \ref{thm:Berger_holonomy}. Assume moreover that \(M=N\) is compact and simply connected and that the induced metric \(g_M\) is irreducible. Then:
\begin{enumerate}
    \item if \(k\in\{4,6\}\), then \(M\) is Kähler and \(H^2(M;\mathbb R)\neq0\);
    \item if \(k=7\), then \(\mathrm{Hol}(M)=G_2\) and \(H^3(M;\mathbb R)\neq0\), while \(H^2(M;\mathbb R)\) may be zero or nonzero (full \(G_2\) holonomy allows \(b_2>0\); see \cite{JoyceII});
    \item in particular, if \(H^2(M;\mathbb R)=0\), then \(k=7\), \(\mathrm{Hol}(M)=G_2\), and \(H^3(M;\mathbb R)\neq0\).
\end{enumerate}
Consequently, no compact simply connected rational homology sphere can support such a nontrivial \(k\)-proper A-YMT theory.
\end{corollary}

\begin{proof}
By Theorem \ref{thm:Berger_holonomy}, irreducibility and simple connectedness make the full holonomy one of the five indicated groups. For \(k=4,6\), both unitary and special unitary holonomy force a Kähler metric, so \(b_2\ge1\) and \(H^2(M;\mathbb R)\neq0\). For \(k=7\), holonomy \(G_2\) gives \(b_3=b_4\ge1\), so \(H^3(M;\mathbb R)\neq0\), but it does not force \(b_2=0\): full \(G_2\) holonomy allows positive \(b_2\) \cite{JoyceII}. If \(H^2=0\), the \(k=4,6\) cases are excluded and hence \(k=7\). A rational homology sphere has \(H^2=H^3=0\), excluding all cases.
\end{proof}

\begin{corollary}[Topological restrictions from the holonomy obstruction]\label{prop:special_holonomy_topology}
Let \(A=\mathbb R^k\oplus\mathfrak h\) be one of the five proper reductions and let \(N=M\) be compact, simply connected, and have irreducible torsion-free metric as in Corollary \ref{cor:betti_holonomy}. The following topological restrictions then hold for the indicated holonomy groups (they are the standard consequences of the Berger classification and special-holonomy theory summarized in \cite{Besse,Joyce}):
\begin{enumerate}
    \item[(a)] $k=4$, $\mathrm{Hol}(\tilde\omega_N)=SU(2)$: $N$ is diffeomorphic to a K3 surface; $b_1=b_3=0$, $b_2=22$, $\chi(N)=24$, signature $-16$, $p_1(TN)=-48$, and $p_1/2=-24\ne0$. Thus $N$ is spin but not string.
    \item[(b)] $k=4$, $\mathrm{Hol}(\tilde\omega_N)=U(2)$: $N$ is a compact simply connected Kähler surface with holonomy $U(2)$; $b_1=b_3=0$ and $b_2\ge1$, so $\chi(N)=2+b_2\ge3$. Non-local symmetry alone does not force $b_2>1$ (a generic Kähler metric on $\mathbb{CP}^2$ has full holonomy $U(2)$ and $b_2=1$; only the Fubini--Study metric is symmetric). Such surfaces need not be spin (e.g.\ cubic surfaces in $\mathbb{CP}^3$). If the metric is Ricci-flat the holonomy reduces to $SU(2)$ and $N$ is K3 as in (a).
    \item[(c)] $k=6$, $\mathrm{Hol}(\tilde\omega_N)=SU(3)$: $N$ is a compact simply connected Calabi--Yau threefold, spin, with $b_1=b_5=0$, $b_2=b_4=h^{1,1}\ge1$, $b_3=2(1+h^{2,1})\ge2$ and $\chi=2(h^{1,1}-h^{2,1})$ even. Since $p_1=-2c_2$ and $c_2\wedge\omega>0$ for a Ricci-flat Kähler metric in a class $\omega$ \cite{Besse,Joyce}, one has $p_1/2=-c_2\ne0$; hence $N$ is spin but not string. For holonomy $U(3)$, $N$ is a simply connected Kähler threefold with $b_1=b_5=0$, $b_2=b_4\ge1$, $b_3$ even, and need not be spin.
    \item[(d)] $k=7$, $\mathrm{Hol}(\tilde\omega_N)=G_2$: $N$ is a compact simply connected $G_2$-holonomy seven-manifold \cite{Joyce}; it is spin, $b_1=b_6=0$, $b_2=b_5\ge0$ (with $b_2$ allowed to be positive; for instance Joyce's Example~3 has $b_2=12$ \cite{JoyceII}), $b_3=b_4\ge1$, and $\chi(N)=0$. With the parallel associative $3$-form $\varphi$ and the convention $p_1(TN)=-\frac{1}{8\pi^2}\operatorname{tr}(R\wedge R)$,
    \[
    \int_N p_1(TN)\wedge\varphi=-\frac{C}{8\pi^2}\int_N |R|^2\,\mathrm{vol}_\varphi<0
    \]
    for a positive constant $C$ (see \cite{Joyce}). Thus $p_1\ne0$ in $H^4(N;\mathbb R)$, $p_1/2\ne0$, and $N$ is spin but not string.
\end{enumerate}
In summary, in the compact simply connected setting of the listed dimensions, survivors with holonomy $SU(2),SU(3),G_2$ are spin but not string, while for $U(2),U(3)$ neither spin nor non-spin is forced; these are the topological obstructions attached to the corresponding holonomy types.
\end{corollary}

\begin{proof}
The compact classification statements, Betti-number identities and Pontryagin relations in items (a) to (d) are standard consequences of Hodge theory, Serre duality, the signature theorem and the Chern--Weil formulas \cite{Besse,Joyce}; they are recalled here as topological context rather than deduced from the variational equations of Section~\ref{sec:foundations}. For the \(G_2\) case the curvature norm identity gives the displayed sign of $p_1\wedge\varphi$ and hence $p_1\ne0$.
\end{proof}

\begin{example}[Compact special-holonomy survivors]\label{ex:special_holonomy_survivors}
Complete irreducible non-symmetric examples exist in each of the survivor dimensions $k=4,6,7$ (there is no such proper irreducible Berger example in dimension $5$): $K3$ ($k=4$, holonomy $SU(2)$), a simply connected compact Calabi--Yau threefold ($k=6$, holonomy $SU(3)$), and a compact $G_2$-holonomy seven-manifold ($k=7$) \cite{Joyce}. Taking products $N^k\times\mathbb{R}^{n-k}$ with $e=\pi_N^*e_N$ and a transverse connection gives non-empty torsion-free non-symmetric configuration spaces for $k<n$ as well, so the hypotheses of Theorem \ref{thm:Berger_holonomy} are not vacuous.
\end{example}

\subsection{On-shell obstructions}\label{subsec:on_shell_obstructions}

The results in this subsection concern critical connections rather than the off-shell vanishing of the action. They show that, under strong pointwise orthogonality, a critical solution in the four unitary proper reductions is forced to be classically torsion-free and hence produces a Kähler metric with holonomy in the structure group; the \(G_2\) case is recorded separately afterward.

\begin{theorem}[Obstruction to torsionful critical reductive A-YMT theories]\label{thm:critical_reductive_torsion}
Let $M$ be a smooth manifold and let $A=\mathbb R^k\oplus\mathfrak h$ be one of the four unitary proper reductions
\[
U(2),SU(2)\subset SO(4),\qquad U(3),SU(3)\subset SO(6),
\]
with the Cartan--MacDowell--Mansouri product \eqref{eq:MM_product}. Then for every strongly orthogonal critical solution of every block-orthogonal reductive A-YMT theory over $A$ on $M$, the \(A_0\)-component of the full curvature vanishes:
\[
(F_\nabla)_{A_0}=0,\qquad\text{equivalently}\qquad F_\nabla\in\Omega^2_{\mathrm{heq},\rho}(P;A_1).
\]
In particular the connection is classically torsion-free:
\[
\Theta_{e,\omega}=de+\tilde\omega\wedge e=0,\qquad \tilde\omega=\tfrac12\omega,
\]
and no such solution can have nonzero classical torsion. If $e$ is a coframe, $\tilde\omega$ is the Levi-Civita connection of the induced metric with $\operatorname{Hol}(M,g)\subset H$.
\end{theorem}

\begin{proof}
For the four unitary reductions, the explicit nonzero values in the proof of Theorem \ref{thm:CMM_lie_nucleus}, together with $H$-equivariance and irreducibility of $H$ on $\mathbb R^k$, show that $\mathrm{Jac}_{[\cdot,\cdot]_*}(A_0,A_0,A_0)$ spans $A_0$. Since $e_x$ is surjective and the strong pointwise orthogonality holds, the $A_0$-component of $F_\nabla(x)$ is orthogonal to all of $A_0$; block-orthogonality of the pairing and fiberwise non-degeneracy force it to vanish. Now the $A_0$-component of $F_\nabla=\Omega_\omega+\Theta_{e,\omega}+E_e$ is $\Theta_{e,\omega}$ when $\times_H=0$. The Levi-Civita and holonomy assertions follow from uniqueness of the torsion-free metric connection.
\end{proof}

\begin{remark}[Relation with Bianchi compatibility]\label{rem:critical_not_bianchi}
For the four unitary reductions of Theorem \ref{thm:critical_reductive_torsion} and every $\dim M>2$, Theorem \ref{thm:pure_soldering_anomaly} shows that a reductive A-YMT theory on its full admissible connection space (not restricted to a self-dual or anti-self-dual sector) cannot be Bianchi-compatible: some admissible connection necessarily violates the Bianchi identity. Thus Theorem \ref{thm:critical_reductive_torsion} does not assume Bianchi compatibility, and torsion-freeness of a strongly orthogonal critical solution does not restore the global Bianchi identity. These are independent obstructions.
\end{remark}

\begin{corollary}[Holonomy and Kähler obstructions from critical solutions]\label{cor:critical_holonomy_obstruction}
Let \(A\) be one of the four unitary proper reductions \(U(2),SU(2)\subset SO(4)\) or \(U(3),SU(3)\subset SO(6)\), equipped with the block-orthogonal pairing \(\kappa\) of Example \ref{ex:block_orthogonal_proper_reduction}, and let \(M\) be a closed oriented manifold of dimension \(n=k\). If there is some tensorial reductive A-YMT theory over \(A\) on \(M\) that admits a strongly orthogonal critical solution, then:
\begin{enumerate}
    \item \(n\in\{4,6\}\), \(e\) is a coframe, and \(\tilde\omega=\frac12\omega\) is the Levi-Civita connection of the metric \(g\) determined by \(e\);
    \item \(\operatorname{Hol}(M,g)\subset H\), so \(M\) is Kähler; if \(H=SU(2)\) or \(SU(3)\), the metric is Ricci-flat (hyperkähler in dimension \(4\), Calabi--Yau in dimension \(6\));
    \item if \(M\) is compact and simply connected, then \(M\) is a compact Kähler four- or six-manifold with \(H^2(M;\mathbb R)\ne0\). For \(H=SU(2)\), \(M\) is a K3 surface; for \(H=SU(3)\), \(M\) is a compact simply connected Calabi--Yau threefold with \(p_1\ne0\), hence spin but not string;
    \item no manifold admitting no Kähler metric (for example \(S^4\) or \(S^6\)) and no compact manifold with \(H^2(M;\mathbb R)=0\), in particular no compact rational homology sphere, can support such a strongly orthogonal critical solution.
\end{enumerate}
\end{corollary}

\begin{proof}
Theorem \ref{thm:critical_reductive_torsion} gives $\Theta_{e,\omega}=0$. Since \(e\) is a coframe, $\tilde\omega$ is the Levi-Civita connection of the induced metric $g$ and its holonomy lies in $H$. Hence the metric is Kähler because $H\subset U(k/2)$, and Ricci-flat when $H\subset SU(k/2)$. The compact simply connected classification follows as above: holonomy \(SU(2)\) in dimension \(4\) gives K3, while holonomy \(SU(3)\) in dimension \(6\) gives a Calabi--Yau threefold with $p_1\ne0$. A compact Kähler manifold has nonzero Kähler class in \(H^2(M;\mathbb R)\), excluding $H^2=0$; the remaining assertions follow immediately.
\end{proof}

\begin{remark}[The \(G_2\) case]\label{rem:G2_critical_solution}
For the proper reduction $A=\mathbb R^7\oplus\mathfrak g_2$, the same argument shows that every strongly orthogonal critical solution satisfies the modified torsion equation
\[
\Theta_{e,\omega}+\tfrac12\,e\wedge_{\times_{G_2}}e=0.
\]
This is not the classical torsion-free equation; in particular, in the \(G_2\) case nonzero classical torsion is not obstructed by the argument, and criticality does not force \(G_2\)-parallelism.
\end{remark}

\section{Sharpness}\label{sec:sharpness}

This section contains two kinds of additional results. Proposition~\ref{prop:sharp_dimension_obstruction} establishes sharpness of the dimension bound for balanced polynomial theories. The remaining results give sufficient conditions for nontriviality of the Euler--Lagrange equations (on-shell nontriviality) and an on-shell orthogonality constraint; they do not establish an optimal on-shell dimension bound.

The following result is sharpness for the topological dimension bound of Proposition \ref{prop:abelianization}.

\begin{proposition}[Sharpness of the dimension obstruction]\label{prop:sharp_dimension_obstruction}
For every integer $s\ge2$ and every closed oriented manifold $M$ of dimension $2r$ with $r=2^s-1$, in the linear/horizontal regime on the trivial bundle (so $\eta=0$ and $d\rho=0$), there exist a solvable algebra $A_s$ of derived length $s$, an admissible connection $D$, and a trace operator $\mathrm{tr}_\xi$ such that
\[
S^{A_s}_{\mathrm{poly},r,\mathrm{bal}}[D]\neq0.
\]
Thus the bound $\dim M<2^{s+1}$ of Proposition \ref{prop:abelianization} is sharp for balanced polynomial A-YMT theories: at the largest even dimension below the cutoff, such a theory can still be nontrivial rather than trivial off-shell.
\end{proposition}

\begin{proof}
Take $A_s:=x\,\mathbb R[x]/(x^{2^s})$ with product induced by the usual product of $x$, which has derived series $A_s^{(j)}=x^{2^j}\mathbb R[x]/(x^{2^s})$ and hence $\ell(A_s)=s$. Fix a point $x_0\in M$ and local coordinates $x^1,\dots,x^{2r}$ near $x_0$. Let
\[
\omega_0=\sum_{a=1}^r dx^{2a-1}\wedge dx^{2a}
\]
on this coordinate neighborhood and set $\Omega_0:=x\omega_0\in\Lambda^2T_{x_0}^*M\otimes A_s$. Then
\[
\wedge_{*,\mathrm{bal}}^r\Omega_0
=x^{r}\omega_0^{\wedge r}
=x^{2^s-1}\,\omega_0^{\wedge r}\neq0
\]
because $r=2^s-1$ and $x^{2^s}=0$ while $x^{2^s-1}\neq0$. By Lemma \ref{lem:local_realization}, there exists an admissible connection $D$ with curvature value $\Omega_0$ at $x_0$. Since $\wedge_{*,\mathrm{bal}}^r F_D$ is smooth and nonzero at $x_0$, restricting to a small coordinate ball with a bump-function trace operator produces $\mathrm{tr}_\xi$ with nonzero integral. Hence $S^{A_s}_{\mathrm{poly},r,\mathrm{bal}}[D]\neq0$.
\end{proof}

The following result gives sufficient conditions for on-shell nontriviality; it is not an optimality statement for an on-shell bound. It shows that the Jacobiator can genuinely prevent the Euler--Lagrange equations from vanishing identically: when the conditions hold, there is a connection that is not a critical point, so a non-trivial off-shell theory is then not trivial on-shell.

\begin{theorem}[Non-triviality of the Euler--Lagrange equations from a Jacobiator-generating image]\label{thm:jacobiator_image_EL_nontrivial}
Let $(P\to M,A,\rho,\eta)$ define a tensorial, invariant, fiberwise non-degenerate A-YMT theory over a closed manifold $M$ without boundary. Let $V\subset A$ be a linear subspace such that
\[
\mathrm{Jac}_{[\cdot,\cdot]_*}\big|_{V\times V\times V}\not\equiv0
\qquad\text{and}\qquad \dim V\le n=\dim M.
\]
Then there exists an admissible connection $D\in\mathrm{Conn}_{\rho,\eta}(P;A)$ which is not a solution of the Euler--Lagrange equations. In particular, the Euler--Lagrange equations do not vanish identically on admissible connections; hence, whenever the theory is not trivial off-shell, it is not trivial on-shell.
\end{theorem}

\begin{proof}
Fix $x_0\in M$ and a local section $s_0$ over a coordinate chart centered at $x_0$. Choose a linear injection $a_0:T_{x_0}^*M\to A$ with image $V$; write $a_0=\sum_i a_i\,dx^i$. Since $\mathrm{Jac}|_{V\times V\times V}\not\equiv0$, we may choose dual tangent vectors such that for some $u=a_0(\partial_1)$, $w=a_0(\partial_2)$ and $z\in V$ one has $\mathrm{Jac}_{[\cdot,\cdot]_*}(u,w,z)\neq0$.

Let $\Phi_0\in\Lambda^2T_{x_0}^*M\otimes A$ (and extend it as a section locally) be chosen so that the fiberwise pairing of $2$-forms satisfies
\[
\big\langle \Phi_0,\; \Phi^J_z\big\rangle_{A,x_0,\mathrm{sym}}\neq0,
\]
where $\Phi^J_z$ is the $A$-valued $2$-form at $x_0$ defined on $\partial_i\wedge\partial_j$ by
\[
\Phi^J_z(\partial_i,\partial_j)
:=\mathrm{Jac}_{[\cdot,\cdot]_*}(a_0(\partial_i),a_0(\partial_j),z).
\]
This is possible because $\Phi^J_z\neq0$ and the pairing on $\Lambda^2T_{x_0}^*M\otimes E_A$ is fiberwise non-degenerate. By the local realization lemma (for a basepoint connection $D_0=\eta\circ\omega_0$ with $s_0^*D_0=0$ at $x_0$), there exists $D\in\mathrm{Conn}_{\rho,\eta}(P;A)$ such that
\[
(s_0^*D)_{x_0}=a_0,\qquad (s_0^*F_D)_{x_0}=\Phi_0.
\]
Choose a smooth section $\epsilon$ of $E_A$ with $\epsilon(x_0)=z$ and a nonnegative bump function $f$ supported in a sufficiently small neighborhood of $x_0$ with $f(x_0)>0$. For such a small support, the integrand in
\[
\delta_{f\epsilon}S^A[D]
=-\frac14\int_M f(x)\Big\langle j(F_D),\,j\big(\mathrm{Jac}_{[\cdot,\cdot]_*}(D,D,\epsilon)\big)\Big\rangle_{A,\mathrm{sym}}
\]
is nonzero at $x_0$ by construction and does not change sign near $x_0$. Hence $\delta_{f\epsilon}S^A[D]\neq0$, so $D$ is not on-shell. Thus the Euler--Lagrange equations are not satisfied by all admissible connections. If the action is not identically zero, this is precisely nontrivial on-shell behavior in the sense of Definition \ref{def:triviality}.
\end{proof}

The next result gives a genuinely on-shell constraint for non-Lie algebras and links the failure of the Jacobi identity to the geometry of the curvature and to the topology of the principal bundle.

\begin{theorem}[On-shell curvature--Jacobiator orthogonality]\label{thm:on_shell_jacobiator_orthogonality}
Let $(P\to M,A,\rho,\eta)$ define a tensorial, invariant, and fiberwise non-degenerate A-YMT theory over a closed oriented manifold $M$, and let $D$ be an admissible connection that is a critical point of the action functional. Then for every smooth local section $z$ of $E_A$ (equivalently, every local choice of value $z(x)\in E_{A,x}$), the smooth density
\[
\Big\langle j(F_D)(x),\,j\big(\mathrm{Jac}_{[\cdot,\cdot]_*}(D,D,z)\big)(x)\Big\rangle_{A,x,\mathrm{sym}}=0
\qquad (x\in M)
\]
vanishes identically. Equivalently, in a local trivialization the full scalar contraction of the $A$-valued $2$-form $F_D$ with the $A$-valued $2$-form $\mathrm{Jac}_{[\cdot,\cdot]_*}(D,D,z)$ is zero; this is weaker than requiring the pairing to vanish separately on each individual tangent bivector.
\end{theorem}

\begin{proof}
For every $\epsilon\in\Omega^0_{\mathrm{heq},\rho}(P;A)\simeq\Gamma(E_A)$, the gauge variation $\delta_\epsilon D$ is a tangent variation of $D$ in $\mathrm{Conn}_{\rho,\eta}(P;A)$ by Theorem \ref{thm:gauge_anomaly}. Since $D$ is on-shell, the derivative of the action in every tangent direction vanishes; hence $\delta_\epsilon S^A[D]=0$. The gauge-variation formula \eqref{eq:gauge_var_action_Jac} gives
\[
\int_M\Big\langle j(F_D),\,j\big(\mathrm{Jac}_{[\cdot,\cdot]_*}(D,D,\epsilon)\big)\Big\rangle_{A,\mathrm{sym}}=0
\]
for every smooth section $\epsilon$ of $E_A$. Taking $\epsilon=fz$, where $f\in C^\infty(M)$ is arbitrary and $z$ is supported near a fixed point $x_0$ with prescribed local value $z(x_0)\in E_{A,x_0}$, and using $C^\infty(M)$-bilinearity of the pairing, we obtain
\[
\int_M f(x)\,
\Big\langle j(F_D)(x),\,j(\mathrm{Jac}_{[\cdot,\cdot]_*}(D,D,z))(x)\Big\rangle_{A,x,\mathrm{sym}}=0
\]
for every $f$. Since $f$ and the local value $z(x_0)$ are arbitrary, the density vanishes pointwise, proving the assertion.
\end{proof}

\begin{corollary}[Non-triviality of the Euler--Lagrange equations under strong orthogonality]\label{cor:on_shell_flatness}
Let $A$ be non-Lie-admissible with $\mathrm{Jac}_{[\cdot,\cdot]_*}(A,A,A)=A$, and let $(P\to M,A,\rho,\eta)$ define a tensorial, invariant, fiberwise non-degenerate A-YMT theory over a closed oriented manifold $M$. Suppose that there exists an admissible connection $D$ and a fiberwise bilinear form $\kappa_p$ on $E_{A,p}$ (compatible with the induced pairing on $\Lambda^2T_p^*M\otimes E_{A,p}$) that is nondegenerate at each $p$ and such that the strong pointwise orthogonality
\[
\kappa_p\Big(F_D(p)(v,w),\,\mathrm{Jac}_{[\cdot,\cdot]_*}\big(D_p(v_1),D_p(v_2),z\big)\Big)=0
\]
holds for every $p\in P$, every $v,w,v_1,v_2\in T_pP$, and every $z\in A$. If $D_p:T_pP\to A$ is surjective at some $p\in P$ (or on a nonempty open subset), then $D$ is not a solution of the Euler--Lagrange equations. Consequently, if the action is not identically zero, the A-YMT theory over $A$ is not trivial on-shell.
\end{corollary}

\begin{proof}
If $D$ were on-shell, the strong orthogonality and spanning would imply that $F_D$ vanishes on a nonempty open subset of $P$ (and descends to an open subset of $M$). Hence $dF_D=0$ there and, since $F_D=0$, also $d_D^{[\cdot,\cdot]_*}F_D=0$. The Bianchi anomaly \eqref{eq:Bianchi_Jacobiator} then gives $\mathrm{Jac}_{[\cdot,\cdot]_*}(D,D,D)=0$ there. Evaluating on three vectors with prescribed $D_p$-values at a spanning point and using that $\mathrm{Jac}(A,A,A)$ spans $A$ forces $\mathrm{Jac}_{[\cdot,\cdot]_*}\equiv0$ on $A$, contrary to the hypothesis. Therefore $D$ is not on-shell, so the Euler--Lagrange equations do not vanish identically for all admissible connections; if the action is not identically zero, the theory is not trivial on-shell.
\end{proof}

\appendix
\section{Computations}\label{app:computations}

The normalization conventions and curvature identities used in the $G_2$ and holonomy computations are collected in this appendix.

\subsection{Topological identities}

The manifold statements collected in Corollary \ref{prop:special_holonomy_topology} are standard consequences of the Berger classification, Hodge theory and Chern--Weil theory \cite{Besse,Joyce}. For a compact simply connected Calabi--Yau threefold with Ricci-flat Kähler metric in a class $[\omega]$, the standard curvature identity has the form
\[
c_2(N)\wedge\omega
=C_2\,\bigl(|R|^2\bigr)\,\mathrm{vol}_\omega
\]
for a positive constant $C_2$ depending on the normalizations of the Kähler form and of the curvature (see the standard Chern--Weil/Kähler identities in \cite{Besse,Joyce}); in particular $c_2\smile[\omega]>0$. Hence $p_1(N)=-2c_2$ and $p_1/2=-c_2$ are nonzero in real cohomology. For a compact simply connected $G_2$-holonomy manifold $N^7$ with parallel associative form $\varphi$ and the Chern--Weil convention $p_1(TN)=-\frac{1}{8\pi^2}\operatorname{tr}(R\wedge R)$, the standard $G_2$ curvature identity gives
\[
\int_N p_1(TN)\wedge\varphi
=-\frac{C}{8\pi^2}\int_N |R|^2\,\mathrm{vol}_\varphi<0
\]
for a positive constant $C$ \cite{Joyce}. Thus $p_1$ is a nonzero real cohomology class, so $p_1/2$ is nonzero on any spin structure and the manifold is not string. The Betti-number identities quoted in items (a) to (d) follow from Hodge duality, Serre duality and the parallel-form/Bochner arguments as in \cite{Besse,Joyce}. In particular, for a compact simply connected $G_2$-holonomy seven-manifold Poincare duality gives $b_1=b_6=0$, $b_2=b_5$, $b_3=b_4\ge1$, and $\chi=0$; there is no Bochner vanishing of harmonic $2$-forms, and $b_2>0$ is possible (Joyce's Example~3 has $b_2=12$ \cite{JoyceII}).

\end{document}